\documentclass[11pt,reqno]{amsart}
\usepackage[letterpaper,textwidth=152mm,textheight=228mm,centering]{geometry}
\usepackage{amssymb}
\usepackage{microtype}
\usepackage[hidelinks,pdfencoding=auto]{hyperref}
\hypersetup{pdftitle={Finite representation type and the exchange property over Artin algebras},
 pdfauthor={Katsunori Takahashi},
 pdfsubject={Exchange properties and the third Brauer--Thrall conjecture},
 pdfkeywords={Artin algebras, finite representation type, exchange property, third Brauer--Thrall conjecture, indecomposable modules}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{question}[theorem]{Question}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\numberwithin{equation}{section}
\DeclareMathOperator{\End}{End}
\DeclareMathOperator{\Hom}{Hom}
\DeclareMathOperator{\rad}{rad}
\newcommand{\op}{\mathrm{op}}
\newcommand{\Cat}{\mathcal{C}}
\newcommand{\ModA}{\mathsf{Mod}\text{-}A}
\newcommand{\Add}{\mathsf{Add}}
\newcommand{\kk}{\mathbb{F}}
\newcommand{\kp}{\mathbb{F}'}
\newcommand{\ks}{\mathbb{F}_{\mathrm{s}}}
\newcommand{\KK}{\mathbb{K}}
\newcommand{\LL}{\mathbb{L}}
\newcommand{\wt}{\operatorname{deg}}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{\texttt{doi:#1}}}
\DeclareMathOperator{\Ext}{Ext}
\DeclareMathOperator{\soc}{soc}
\DeclareMathOperator{\im}{im}

\theoremstyle{plain}
\newtheorem{mainthm}{Theorem}

\DeclareMathOperator{\gen}{gen}
\title[Finite representation type and exchange]{Finite representation type and\\
the exchange property over Artin algebras}
\author{Katsunori Takahashi}
\email{takahashi.1997.jp@gmail.com}
\date{January 3, 2027}
\begin{document}

\begin{abstract}
An Artin algebra $A$ has finite representation type if and only if
every countably generated $A$-module with finite exchange has
countable exchange.

For $A$ of infinite representation type we strengthen the third
Brauer--Thrall conjecture. For each infinite cardinal $\kappa$ we construct a family of
pairwise nonisomorphic indecomposables, each requiring exactly
$\kappa$ generators and having a local endomorphism ring. Its size equals
the number of isomorphism classes of all modules with this
generator number.
Over a local base with residue field $\kk$ the number is
$|\kk|^\kappa$, even in mixed characteristic or for imperfect
$\kk$ with $\kappa<|\kk|$. Arbitrary direct sums from this
family have full exchange. The radicals of their endomorphism
rings have uniformly bounded nilpotence index.
For $\kappa\ge |A|$ we obtain $2^\kappa$ isomorphism classes of indecomposable modules
of cardinality $\kappa$, establishing Simson's conjectures
$1_\infty$ and $2_\infty$ for Artin algebras.

For each infinite $\kappa$ we construct a second family of the
same size and generator number. Every nonempty subsum has finite
exchange but fails countable exchange.
\end{abstract}
\maketitle

\section{Introduction}

A module $M$ has \emph{exchange for $I$} if, given
\[
               L=M'\oplus C=\bigoplus_{i\in I}L_i,\qquad M'\simeq M,
\]
one can choose $K_i\subseteq L_i$ with $L=M'\oplus\bigoplus_{i\in I}K_i$.
Finite, countable and full exchange require this for all finite,
at most countable and arbitrary index sets, respectively.

Tang \cite[Theorems~A--C]{Tang} answered Crawley and J\'onsson's
question \cite[p.~854]{CJ} by separating finite from countable exchange.
For commutative Artinian rings, (1)--(4) of Theorem~\ref{thm:main}
are equivalent by \cite[Theorem~7.5]{FE}. The counterexample there
has cardinality at most $\max(\aleph_0,|\kk|)$ for a suitable residue
field $\kk$. For uncountable $\kk$ this bound alone does not give
countable generation.

An \emph{Artin algebra} $A$ is module-finite over a commutative
Artinian ring $O$ acting centrally. Rings and modules are unital. Modules are right modules by
default and \emph{finite} means finitely generated. Finite
representation type means that there are only finitely many
finite indecomposables up to isomorphism.

\begin{mainthm}\label{thm:main}
For an Artin algebra $A$ the following are equivalent on either side.
\begin{enumerate}
\item $A$ has finite representation type.
\item Every $A$-module has full exchange.
\item Every $A$-module with finite exchange has full exchange.
\item Every $A$-module with finite exchange has countable exchange.
\item Every countably generated $A$-module with finite exchange
has countable exchange.
\end{enumerate}
\end{mainthm}

The proofs of Theorems~\ref{thm:main}--\ref{thm:good} use Tang's
bounded-length criterion \cite[Theorem~1.4]{Tang313} only in
Proposition~\ref{prop:input}. This supplies infinitely many
indecomposables of one length after extension to a local base with
separably closed residue field. Theorem~\ref{thm:moving} assumes
the existence of this family.

For a countably generated module, countable exchange implies full
exchange. Indeed $M'$ lies in a countable subsum in which it is still
a summand. After exchanging there we keep the remaining $L_i$ intact.
Thus the smallest infinite generator number suffices in Theorem~\ref{thm:main}.
In fact, at every infinite generator number we obtain as many
counterexamples as there are modules up to isomorphism.

Write $\gen M$ for the least cardinality of a generating set.
For an Artin algebra $A$ of infinite representation type, decompose
$O=\prod_i O_i$ into local factors with residue fields $\kk_i$ and put
$A_i=A\otimes_O O_i$. For an infinite cardinal $\kappa$ set
\[
 \mu_A(\kappa)=\max\{|\kk_i|^\kappa:
                         A_i\text{ has infinite representation type}\}.
\]
Over a local base this is just $|\kk|^\kappa$ for $\kk=O/\rad O$.
As we show \hyperref[par:classes]{near the end of Section~\ref*{sec:bad}}, $\mu_A(\kappa)$ counts the
isomorphism classes of all modules generated by at most $\kappa$ elements.

\begin{mainthm}\label{thm:bad}
Suppose $A$ has infinite representation type and $\kappa$ is infinite.
There is a family $(M_\alpha)_{\alpha\in I}$ with
$|I|=\mu_A(\kappa)$ and $\gen M_\alpha=\kappa$ such that
\begin{enumerate}
\item every nonempty subsum has finite exchange and fails countable
exchange,
\item distinct members have no common nonzero summand,
\item every nonzero direct summand of any one $M_\alpha$ needs
exactly $\kappa$ generators and its endomorphism ring is not
semiprimary.
\end{enumerate}
Every direct sum decomposition of $\bigoplus_I M_\alpha$ can be
carried by a single automorphism to the direct sum of decompositions
of the individual $M_\alpha$.
\end{mainthm}

Recall that a ring is \emph{semiprimary} if its radical is
nilpotent and the quotient by the radical is semisimple Artinian.
In particular (3) excludes all nonzero finite summands.
The modules in Theorem~\ref{thm:bad} must be decomposable. Indeed, an
indecomposable module with finite exchange has a local endomorphism
ring and hence full exchange (Lemma~\ref{lem:local}). What happens
if we require local endomorphism rings from the outset?

\begin{mainthm}\label{thm:good}
Under the same hypotheses there is a family $(P_\alpha)_{\alpha\in I}$
of pairwise nonisomorphic indecomposable modules with $|I|=\mu_A(\kappa)$ and
$\gen P_\alpha=\kappa$ such that the following hold.
\begin{enumerate}
\item Each $\End_A P_\alpha$ is local, with residue division algebra
finite-dimensional over the residue field of the supporting local factor.
\item For arbitrary sets $J_\alpha$, the module
$\bigoplus_{\alpha\in I}P_\alpha^{(J_\alpha)}$ has full exchange.
The radical of its endomorphism ring has nilpotence index bounded
independently of the multiplicities.
\end{enumerate}
\end{mainthm}

Even the sum of the entire family in Theorem~\ref{thm:bad} and
a sum with arbitrary multiplicities in Theorem~\ref{thm:good}
have no common nonzero summand (Corollary~\ref{cor:disjoint}).

For example, over any finite ring of infinite representation type
there are continuum many countably generated modules of each kind.
For a finite-dimensional algebra over a field $\kk$, infinite generator
number equals vector space dimension. Theorem~\ref{thm:good} therefore
includes imperfect fields and all infinite dimensions below the
cardinality of the field. In this range replacing a space by its
scalar extension to $\kk(t)$ and then forgetting the scalars can
already introduce too many generators.

\subsection{The third Brauer--Thrall conjecture}
In Iovanov's formulation \cite[Conjecture~6.1]{Iovanov}, the
third Brauer--Thrall conjecture asks whether a finite-dimensional
algebra of infinite representation type admits indecomposable
modules of arbitrarily large dimension. For an Artin algebra the
least number of generators provides a substitute for dimension.
Theorem~\ref{thm:good} prescribes this number exactly and gives
as many indecomposables with local endomorphism rings as there
are modules with that generator number, up to isomorphism.

Over an algebraically closed field, Enomoto
\cite[Corollary~5.7]{Eno313} obtained $2^\kappa$
indecomposables in each infinite dimension $\kappa$, with local
endomorphism rings and a uniform bound on the nilpotence indices
of their radicals. His argument uses representation embeddings and
the Kronecker modules of G\"obel and Simson \cite{GS313}.
Over an arbitrary field $\kk$, the authors of
\cite[Theorems~A and D]{BTmoving313} obtain the full count $|\kk|^\kappa$ in every infinite dimension
and achieve it with local endomorphism rings for $\kappa\ge|\kk|$.
The local rings constructed in \cite[Theorem~D]{BTmoving313} have nonnilpotent
radicals. For perfect fields \cite[Theorem~9.1]{BTmoving313} gives
local rings in every infinite dimension and a uniform radical bound
for finite sums. Such a bound passes to arbitrary sums by the
matrix argument in Lemma~\ref{lem:localmat}.

Theorem~\ref{thm:good} gives the full count with local endomorphism
rings also for imperfect $\kk$ and $\kappa<|\kk|$, answering
\cite[Question~11.5]{BTmoving313}. Its nilpotence bound applies to
arbitrary sums of the family members over every Artin algebra of
infinite representation type, including those in mixed characteristic.

\subsection{Large indecomposables and pure semisimplicity}
A ring is \emph{right pure semisimple} if every right module is a
direct sum of finitely generated modules. For right Artinian rings
(and also for right Noetherian rings) that fail this condition,
Simson \cite[pp.~96--97]{Simson} asks for indecomposables of unbounded
cardinality ($1_\infty$) and for a strictly increasing sequence of
infinite cardinals $\kappa_n$ with more than $\kappa_n$
indecomposable types of cardinality $\kappa_n$ ($2_\infty$).
Both conclusions are known for finite-dimensional algebras over
any field \cite[Corollary~5.1]{BTmoving313}.
Corollary~\ref{cor:simson} gives $2^\kappa$ types for every infinite
$\kappa\ge |A|$ over Artin algebras of infinite representation type.
This answers the Artin algebra part of \cite[Question~11.6]{BTmoving313}.

The pure semisimplicity conjecture asks whether right pure
semisimplicity implies finite representation type. For Artin
algebras the two conditions are equivalent by Auslander's
theorem \cite{Aus}. For general right Artinian rings the examples
of Ren \cite[Theorem~1.2]{Ren} and Generalov and Tursunbaev
\cite[Theorem~1.1]{GT} separate them. Both examples have infinite
representation type, yet every right module over either ring
has full exchange (Remark~\ref{rem:pss}).

This suggests replacing finite representation type by right pure
semisimplicity in the exchange characterization.
In Section~\ref{sec:right} we ask whether each of the exchange tests in
Theorem~\ref{thm:main}(5) and~(4) characterizes right pure
semisimplicity for all right Artinian rings (Question~\ref{q:right}).

\subsection{Scope of the results and order of proof}
Three questions require different hypotheses. First, how can
one recognize exchange from the endomorphism ring? The tests
and transfer arguments in Section~\ref{sec:tests} work over any
ring. Lemma~\ref{lem:escape} gives an obstruction to countable
exchange in terms of the action on individual vectors. We apply
this ring-independent test in Section~\ref{sec:inject}.

Second, what does exchange of \emph{all} modules tell us about
the ring? Over a right Artinian ring it detects right pure
semisimplicity, even if we test only finite exchange on countable
sums of finite indecomposables (Proposition~\ref{prop:ps}).
The hard part of Theorem~\ref{thm:main} is the extra premise
in~(5). Failure of finite exchange on such a sum does not supply
a module to which~(5) applies.

Third, how can one construct modules that distinguish the two
exchange properties, and how many are there? For Artin algebras
we solve this problem and the corresponding problem for large
indecomposables together. The construction has two independent
inputs. One uses the Artinian base to realize prescribed
endomorphisms. The other is a construction over an arbitrary
field, independent of representation type.

\subsection{How the two families arise}
The common step is Theorem~\ref{thm:moving}. Up to a finite
\'etale extension when the residue field is finite, it realizes
the centralizer $S$ of a triple of linear maps in a quotient
\[
                \End N'\twoheadrightarrow D\otimes S
\]
with nilpotent kernel. The division algebra $D$ is finite-dimensional
and independent of the triple. The quotient respects the finite
topology and lifts summable families. Taking triples with scalar
centralizer gives Theorem~\ref{thm:good}. For Theorem~\ref{thm:bad}
we prescribe instead a centralizer that admits all finite
refinements but obstructs one countable refinement.

Sections~\ref{sec:tests}--\ref{sec:bad} deduce the results from
two constructions, proved in Sections~\ref{sec:mvstart}--\ref{sec:kernel}
and~\ref{sec:small}--\ref{sec:inject}.
In \cite[Theorem~B]{BTmoving313} maps between certain sums are controlled
modulo maps through sums of a fixed finite module, with coefficients
in an order over a localization of $\kk[t]$.
Sections~\ref{sec:mvstart} and~\ref{sec:mvtransfer} adapt the rational
parameter method of \cite[Sections~2--4]{BTmoving313} to extensions
over Artinian bases. A degree
bound at infinity cuts the coefficient algebra down to finite
dimension. It creates errors at finitely many places. In Section~\ref{sec:kernel}
we factor these through sums of one finite module. Removing summands then
controls both the kernel and the number of generators.
Sections~\ref{sec:small}--\ref{sec:inject} construct the required
centralizer over every field. We impose whole families of binary
refinements using finitely many new operators at each stage.
The support bound of Section~\ref{sec:support} replaces the count
of forbidden words in \cite{FE}. It lets us test elementary
operators on a single sequence of endomorphisms. The one-term
and two-term tests give the results on corners used in descent.

\section{Exchange and the finite topology}\label{sec:tests}

\subsection{The endomorphism criterion}
We begin over an arbitrary unital ring $A$. The results through
Proposition~\ref{prop:diagonal} need no chain condition on $A$.
We write $\ModA$ for the category of right $A$-modules.
Rings, modules and vector spaces have uppercase names. We use
lowercase letters for elements and maps, including endomorphisms,
and bold lowercase letters for coefficient matrices. We write
$a_{hi}$ for the $(h,i)$-entry of $\mathbf{a}$. We use
blackboard bold for fields such as $\kk$, $\KK$ and $\LL$,
which need not be finite. Products of maps act from right to left.

For $M\in\ModA$ put $E=\End_A M$. In the finite topology on $E$,
a basic neighborhood of zero consists of maps
annihilating a prescribed finite set of vectors. A family $(x_i)$ in $E$
is \emph{summable} if all but finitely many $x_i$ vanish on each
given vector. Its sum is the limit of the finite partial sums, directed by
inclusion of finite index sets. Indeed, on any finite list of
vectors those sums stabilize once the union of their supports is
included. Conversely, comparing a sufficiently large finite partial
sum with the sum obtained by adding one term gives pointwise
finiteness. In particular a continuous additive map between
endomorphism rings preserves summable families and their sums.

We use the following criterion
\cite[Proposition~3]{ZZ}, \cite[Proposition~1.1]{Nielsen},
\cite[Proposition~2.1 and Lemma~2.2]{FE}. Exchange for $I$ is
equivalent to the existence for every summable $(x_i)_{i\in I}$
with sum $1$ of an \emph{orthogonal refinement}
\[
             e_i\in E x_i,\qquad e_i e_j=\delta_{ij}e_j,
                       \qquad \sum_i e_i=1.
\]
Indeed, the map $b:M\to M^{(I)}$ with coordinates $x_i$ is
split by addition. Exchange gives a complement $\bigoplus_i K_i$
to $bM$ with $K_i$ in the respective copies of $M$. Thus the map
$w:M\to\bigoplus_i M/K_i$ induced by $b$ is an isomorphism.
Conjugating the coordinate projections by $w$ gives the required
idempotents, each factoring through its $x_i$. Conversely, for a
split map with components $b_i$ and retraction with components
$a_i$, write a refinement of $(a_i b_i)$ as $e_i=u_i a_i b_i$.
The maps $e_i u_i a_i$ have images in the independent submodules
$e_iM$ and their composites with the $b_i$ sum to $1$. Together
they define a retraction whose kernel is the sum of their individual
kernels.

Finite exchange is equivalent to this test for two terms, or to $E$
being an exchange ring \cite{War,Nich}. Finite, countable and full
exchange pass to direct summands and finite direct sums. For the
former assertion, add the complementary summand as an extra
coordinate, which must contribute zero when exchanging the larger
module. For the latter, exchange one module and then exchange the
other in the quotient by the first, lifting inside the complement
just obtained. All three properties are unchanged under restriction
along a ring surjection, by the endomorphism criterion.

\subsection{Transfer through a nilpotent kernel}
\begin{lemma}\label{lem:transfer}
Let $\rho:E'\to E$ be a continuous unital surjection of endomorphism
rings with nilpotent kernel. For a given index set, exchange for the
module with ring $E$ implies exchange for the module with ring $E'$.
The converse holds if summable families in $E$ lift to summable
families in $E'$.
\end{lemma}
\begin{proof}
Write $E'=\End M'$ and $N=\ker\rho$, with $N^h=0$.
Given a summable family $(x_i)$ with sum $1$ in $E'$, refine its
image. Lift the left coefficients to get elements of $E'x_i$
idempotent modulo $N$. Iterating $z\mapsto 3z^2-2z^3$ squares the
ideal containing the error and keeps the element in $E'x_i$.
We obtain idempotents $p_i$ lifting the refinement. They are
summable since $p_i\in E'x_i$. Their sum $v$
is a unit since $v-1\in N$.

We claim that the images of the $p_i$ are independent. Consider
a finite relation $\sum_i y_i=0$ with $p_i y_i=y_i$. If
$N^{d+1} y_i=0$ for every $i$, apply $a p_j$ to this relation
for $a\in N^d$. For $i\ne j$ we have $a p_j p_i\in N^{d+1}$,
so only $a y_j$ remains. Descending from $N^h=0$ to $N^0=E'$
proves the claim. The images span $M'$ since $v$ is a unit.
Thus the maps $v^{-1}p_i$ have independent images and sum to $1$.
By uniqueness of components they are orthogonal idempotents,
and they still lie in the prescribed left ideals.

Conversely, lift a summable family with sum $1$ and correct one
lift by the difference between $1$ and the lifted sum. Applying
$\rho$ to a refinement upstairs gives the desired refinement.
If the index set is empty, the given sum forces $1=0$ in $E$.
Thus $E'=N$ is unital and nilpotent, so it too is zero.
\end{proof}

\begin{proposition}\label{prop:add}
Let $G$ be a finitely generated right $A$-module with semiprimary
endomorphism ring. Every direct summand of a direct sum of copies
of $G$ has full exchange.
\end{proposition}
\begin{proof}
Let $\Gamma=\End_A G$ and $J=\rad\Gamma$.
Let $\Add(G)$ be the full subcategory of $\ModA$ consisting of
direct summands of direct sums of copies of $G$. For $M\in\Add(G)$ the module
$P=\Hom_A(G,M)$ is projective over $\Gamma$.
Evaluation $P\otimes_\Gamma G\to M$ is an isomorphism. Both facts
follow first for sums of copies of $G$ and then for summands.
The induced isomorphism of endomorphism rings preserves summable
families and their sums in both directions, by finite generation of
$G$ and evaluation. The map
\[
  \End_\Gamma P\longrightarrow
                         \End_{\Gamma/J}(P/PJ)
\]
is continuous and onto by projectivity. Products of $r$ elements
of its kernel map $P$ into $PJ^r$. Semisimple modules have full
exchange. Indeed in a semisimple ambient module one can select
simple summands of the competing factors whose images in the
quotient by $M'$ form a direct sum spanning the quotient. For a
general ambient module it suffices to test split maps into sums
of copies of the given module, as proved above.
Since $J$ is nilpotent, Lemma~\ref{lem:transfer} gives full
exchange for $P$ and hence for $M$.
\end{proof}

\subsection{Local endomorphism rings and the radical}
\begin{lemma}\label{lem:local}
An indecomposable module with finite exchange has a local
endomorphism ring. Any module with local endomorphism ring has
full exchange.
\end{lemma}
\begin{proof}
In the first case the binary test makes one of $a,1-a$ left
invertible for every endomorphism $a$. A split self-embedding of an
indecomposable module is invertible. This proves locality.
In the second case, if a summable family adds to $1$, a finite
partial sum fixes a prescribed nonzero vector. It cannot lie in
the radical, so some term is a unit and we can refine using that
term alone.
\end{proof}

Say that two modules have a \emph{common nonzero summand} if
some nonzero direct summand of one is isomorphic to a direct
summand of the other.

\begin{lemma}\label{lem:desrad}
Let $X$ have finite exchange and put $E=\End X$, $J=\rad E$.
\begin{enumerate}
\item If $X,Y$ have no common nonzero summand, every endomorphism
of $X$ factoring through $Y$ belongs to $J$.
\item $J$ is closed in the finite topology.
\item Suppose $(r_i)$ is summable with sum $1$ and its images in
$E/J$ are pairwise orthogonal idempotents. There are summable
orthogonal idempotents $q_i\in Er_i$ adding to $1$ with
$q_i\equiv r_i\bmod J$.
\end{enumerate}
\end{lemma}
\begin{proof}
For $a\notin J$ there is a nonzero idempotent in $Ea$. Otherwise
the binary test on $ca$ would give a left inverse to $1-ca$ for
every $c\in E$. If $a=vu$ with $u:X\to Y$ and $e=bvu$ is such an
idempotent, $u|_{eX}$ has left inverse $ebv$. This proves (1).
For arbitrary $a\notin J$ take $0\ne e=e^2\in Ea$ as above.
If $a$ were in the closure of $J$, so would $e$. An element of $J$
would then fix a nonzero vector of $eX$, proving (2) by contradiction.

For (3) take idempotents $t_i\in Er_i$ with $1-t_i\in E(1-r_i)$.
Modulo $J$ we have $t_i r_i=t_i$ and $(1-t_i)r_i=0$, so
$t_i\equiv r_i$. The family is summable and $v=\sum_i t_i$ is
$1$ modulo $J$ by (2). We show that the images of the $t_i$
are independent by separating any one of them from finitely many
others. For a finite set $F$ and $i\notin F$, construct $a_i$ with
\[
 a_i t_i=t_i,\qquad a_i t_j=0\quad(j\in F),\qquad
 a_i t_j\in J\quad(j\ne i).
\]
Start with $a_i=t_i$ for $F=\varnothing$. To adjoin $k\notin F$,
use the maps for $F$ and, for $i\notin F\cup\{k\}$, replace $a_i$ by
\[
              (1-a_i a_k t_i)^{-1}a_i(1-a_k).
\]
The inverse exists since $a_k t_i\in J$. Right multiplication
by $t_i$ gives $t_i$, multiplication by $t_k$ gives zero and the
other conditions persist. Applying these maps to a finite
relation proves independence. As in Lemma~\ref{lem:transfer},
the maps $q_i=v^{-1}t_i$ are the required refinement.
They agree with the $r_i$ modulo $J$ since $v\equiv1$.
\end{proof}

\subsection{Simultaneous diagonalization}
\begin{proposition}\label{prop:diagonal}
Let $X=\bigoplus_{\alpha\in I} X_\alpha$ have finite exchange.
Assume that distinct $X_\alpha$ have no common nonzero summand.
For every decomposition $X=\bigoplus_{i\in L}U_i$ there are
decompositions $X_\alpha=\bigoplus_{i\in L} U_{i\alpha}$
and a single $u\in\operatorname{Aut}X$ with
$uU_i=\bigoplus_\alpha U_{i\alpha}$ for all $i$. One may take
$u-1\in\rad\End X$.
If all $X_\alpha$ are nonzero, then for $I',I''\subseteq I$
the subsum over $I'$ is isomorphic to a summand of the subsum over
$I''$ exactly when $I'\subseteq I''$.
\end{proposition}
\begin{proof}
Let $p_\alpha$ and $e_i$ be the projections onto $X_\alpha$
and $U_i$, respectively. Put $E=\End X$ and $J=\rad E$.
For $\alpha\ne\beta$ and $f\in E$ we have $p_\alpha f p_\beta\in J$.
Otherwise its principal left ideal would contain a nonzero
idempotent. This idempotent would factor through both $X_\alpha$
and $X_\beta$, so its image would be a summand of both, up to
isomorphism. Since $J$ is closed by Lemma~\ref{lem:desrad}(2),
the two sums
\[
 p_\alpha f=\sum_\beta p_\alpha f p_\beta,\qquad
 f p_\alpha=\sum_\beta p_\beta f p_\alpha
\]
agree modulo $J$. Thus the $p_\alpha$ are central modulo $J$.

Apply Lemma~\ref{lem:desrad}(3) once to the family
$(e_i p_\alpha)_{(i,\alpha)\in L\times I}$. It is summable with
sum $1$, since a vector has only finitely many nonzero
$p_\alpha$-components, each with finite $e_i$-support.
Centrality modulo $J$ gives the required orthogonality and
idempotence there. Write $t_{i\alpha}\in E e_i p_\alpha$ for
the resulting projections and put $q_i=\sum_\alpha t_{i\alpha}$.
The $q_i$ are orthogonal idempotents summing to $1$, with
$q_i-e_i\in J$ by closedness. The left ideal condition gives
$q_i p_\alpha=t_{i\alpha}$. Summing over $i$ gives
$p_\alpha=\sum_i t_{i\alpha}$, so $p_\alpha q_i=t_{i\alpha}$ as well.

Now
\[
             u=\sum_i q_i e_i=1+\sum_i(q_i-e_i)e_i
\]
is a unit congruent to $1$ modulo $J$ and $ue_i=q_i u$.
Hence $U_{i\alpha}=t_{i\alpha}X$ works simultaneously for all $i$.

For $I_0\subseteq I$ put $p_{I_0}=\sum_{\alpha\in I_0}p_\alpha$.
A splitting of the subsum over $I'$ through the one over $I''$
gives $p_{I'}=a p_{I''} b$ for some $a,b\in E$. If
$\alpha\in I'\setminus I''$, multiplication on the left by
$p_\alpha$ gives $p_\alpha\in J$ by centrality modulo $J$.
This is impossible for $X_\alpha\ne0$. The converse is immediate.
\end{proof}

One also obtains $\End X/\rad\End X\simeq
\prod_\alpha\End X_\alpha/\rad\End X_\alpha$ by diagonal compression.
Indeed, deleting the off-diagonal entries changes an endomorphism
by a summable family of radical maps, with sum in $J$. Diagonal
maps realize every tuple, and $p_\alpha Jp_\alpha$ is the radical
of $p_\alpha Ep_\alpha$. The proof uses finite exchange on the
entire sum to obtain closedness of its radical. In the application we will verify finite exchange
on that sum by a single homomorphism of endomorphism rings.

\subsection{The finite type implication over right Artinian rings}
\begin{proposition}\label{prop:finite}
Let $A$ be right Artinian with only finitely many isomorphism
classes of finitely generated indecomposable right modules. Every
right module is a direct sum of such modules and has full exchange.
\end{proposition}
\begin{proof}
Take $G$ to be the sum of one representative of each class.
The zero ring is immediate. Each finite module has finite length
and hence is a finite sum of summands of $G$. We explain why
$\Gamma=\End_A G$ is semiprimary, since over a one-sided Artinian
ring one cannot simply invoke finiteness over an Artinian base.

The summands of $G$ have local endomorphism rings by Fitting's
lemma. Reducing their diagonal entries modulo the radicals gives
a surjection from $\Gamma$ to a product of division rings. It
respects products since a map through a distinct indecomposable
cannot be invertible. Its kernel consists of matrices of
nonisomorphisms. We recall the Harada--Sai argument for nilpotence \cite{HS}.
Let $\ell$ bound the lengths of the summands. A composite of $2^k-1$
nonisomorphisms between them has image of length at most $\ell-k$
for $0\le k\le \ell$. The case $k=0$ is clear. Write the next
composite as $gtf$ with $f,g$ of the preceding length and $t$
a single arrow. Equality at the preceding positive bound would
make $gt$ induce an isomorphism from $\im f$ onto $\im g$.
Its inverse splits $\im f$ off the source of $t$ and $t(\im f)$
off the target. Both objects are indecomposable, so $t$ would
be invertible. This proves the bound and hence nilpotence.

For a general module $M$ put $P=\Hom_A(G,M)$. The directed union
of the finite submodules of $M$ expresses $P$ as a direct limit
of finite projective $\Gamma$-modules, since $G$ is finitely
generated. Thus $P$ is flat. The evaluation isomorphisms on
the finite submodules give $P\otimes_\Gamma G\simeq M$.
Write $J=\rad\Gamma$. Lift the simple summands of $P/PJ$ to
finite indecomposable projectives using idempotent lifting
modulo $J$. Their sum maps to $P$ by projectivity, inducing an
isomorphism on tops. The cokernel vanishes by nilpotence of $J$.
By flatness of $P$, tensoring the resulting short exact sequence
with $\Gamma/J$ shows that the kernel also has zero top, so
it vanishes as well. Evaluation now writes $M$ as a sum of
finite summands of finite sums of $G$. Decomposing these and
applying Proposition~\ref{prop:add} proves both assertions.
\end{proof}

\subsection{Counting modules over an Artin algebra}
We now return to Artin algebras. The base ring enters the
upper bound through the sizes of its residue fields.

\begin{lemma}\label{lem:upper}
For $A$ of infinite representation type and $\kappa$ infinite,
there are at most $\mu_A(\kappa)$ isomorphism classes of modules
generated by at most $\kappa$ elements.
\end{lemma}
\begin{proof}
Write $M=\bigoplus_i M_i$ using the central idempotents of $O$.
Projection gives at most $\kappa$ generators of each $M_i$ over
$A_i$. Isomorphisms of corresponding components assemble to an
$A$-isomorphism.

First let $A_i$ have infinite representation type and put
$\kk=\kk_i$. The radical filtration of $O_i$ has finitely many
finite-dimensional $\kk$-layers. Choosing representatives of each
layer and adding them gives a surjection of sets from a finite
power of $\kk$ onto $O_i$, and likewise onto $A_i$ by module
finiteness. No coefficient field is needed.
Thus $F=A_i^{(\kappa)}$ has size at most
$\max(|\kk|,\kappa)$. Each $M_i$ is a quotient of $F$.
For a submodule $N\subseteq F$ and each finite subset $U$ of the
basis, record a finite generating set of $N\cap F_U$, where $F_U$
is the span of $U$. This is possible by right Noetherianity.
These records determine $N$ since every element has finite support.
There are $\kappa$ choices of $U$ and at most $\max(|\kk|,\kappa)$ records
per $U$. Hence there are at most
$\max(|\kk|,\kappa)^\kappa=|\kk|^\kappa$ kernels, using $\kappa\le 2^\kappa$.

If $A_i$ has finite representation type, choose a decomposition
of $M_i$ into finite indecomposables by Proposition~\ref{prop:finite}.
The supports of the generators cover the summands, so at most
$\kappa$ summands occur. Each multiplicity is a cardinal at most
$\kappa$, with at most $\kappa$ possible values. Equal multiplicities
give isomorphic modules by matching summands of each type. We need
no uniqueness theorem for infinite decompositions. There are only
finitely many types, giving at most $\kappa$ possibilities.

The product of the finitely many bounds is at most $\mu_A(\kappa)$,
since an infinite-type factor exists and $\kappa\le 2^\kappa
\le\mu_A(\kappa)$.
\end{proof}

\section{Realizing centralizers over an Artin algebra}\label{sec:real}

We separate the existence of a family of finite modules from the
problem of prescribing endomorphisms of an infinite module.

Let $(O,\mathfrak{M},\kk)$ be a commutative Artinian local ring and let
$A$ be a finite $O$-algebra. Write $X_{O'}=X\otimes_O O'$ for scalar
extension. For a finite separable extension $\kp/\kk$ let $O_{\kp}$ denote
the corresponding finite \'etale local extension of $O$. One can lift
the monic minimal polynomial of a primitive element and take the
quotient by that lift. The derivative is a unit at the root, so
embeddings lift uniquely through the nilpotent maximal ideal
\cite[Tag~04DY]{Stacks313}. Fix a separable closure $\ks$ of $\kk$ and take
$O_{\ks}$ to
be the directed union of these extensions inside a fixed system of
lifts. For a finite tuple of indeterminates $\mathbf t$ put
\[
              O(\mathbf t)=O[\mathbf t]_{\mathfrak{M} O[\mathbf t]}.
\]
All these extensions are faithfully flat and local, and carry a
composition series of $O$ to a composition series. In particular the
new rings are Artinian and lengths over the coefficient rings are
preserved. Base change for $\Hom$ and $\Ext^1$ between finite modules
follows by using resolutions by finitely generated projectives.

For a chosen finite stage and for the limit write
\[
                 A'=A_{O_{\kp}},\qquad A_{\mathrm{s}}=A_{O_{\ks}}.
\]
In both cases the scalar extension is to the lifted local ring.
Reduction to the residue field would in general change the algebra.
Consider the condition
\begin{equation}\label{eq:mvlayer}
 \begin{gathered}
  \text{for some $n$, infinitely many pairwise nonisomorphic
  indecomposable}\\
  \text{$A_{\mathrm{s}}$-modules have $O_{\ks}$-length $n$.}
 \end{gathered}
\end{equation}
The role of the extension to $\ks$ is particularly visible over a
finite residue field, where each fixed length over $O$ gives only
finitely many isomorphism classes.

\begin{proposition}\label{prop:input}
If $A$ has infinite representation type then \eqref{eq:mvlayer} holds.
\end{proposition}
\begin{proof}
We first check that $A_{\mathrm{s}}$ is of infinite representation type, using
the descent argument of \cite[Proposition~7.4]{Tang313}.
Otherwise a finite additive generator for its finite modules
descends to a finite module $G$ over $A'$ at some finite
separable stage $\kp/\kk$, by descending a finite presentation.
For any finite $A$-module $X$ put $Y=X_{O_{\kp}}$. Consider the
composition map over $A'$,
\[
             \Hom(G,Y)\otimes_{O_{\kp}}\Hom(Y,G)\longrightarrow\End Y.
\]
The identity of $Y$ belongs to its image after extending to $O_{\ks}$.
Formation of the map commutes with this extension by finite
presentation and flatness. Faithful flatness detects the vanishing
of the identity class in its cokernel. Thus $Y$ is a summand of a
finite sum of copies of $G$. Since $1$ extends to an $O$-basis of
$O_{\kp}$, $X$ is a summand of the restriction of $Y$. Krull--Schmidt
applied to the restriction of $G$ contradicts infinite representation
type of $A$.

We now use the following result in Tang's
preprint \cite[Theorem~1.4]{Tang313}. Let $B$ be a finite algebra over a commutative Artinian
local ring with separably closed residue field. Assume that the
base acts centrally. Finiteness of the number of indecomposable
$B$-modules
up to isomorphism in every bounded base length implies finite
representation type. Since Tang uses left modules, apply this
result to $O_{\ks}$ and $(A_{\mathrm{s}})^{\op}$.
The contrapositive gives infinitely many indecomposables in some
bounded length, hence in one length. This is exactly
\eqref{eq:mvlayer}.
\end{proof}

This proposition is the only step using Tang's bounded-length
criterion. When $O$ is a field one may also use
\cite[Appendix~A, Theorem~A.1]{BTmoving313} at the separably
closed stage. For a specified algebra one can instead verify
\eqref{eq:mvlayer} directly. The realization theorem below takes
that condition as its hypothesis.

\subsection{The realization theorem}
For a triple on a vector space, its centralizer is the ring of
linear maps commuting with the three operators, with the topology
of pointwise agreement on finite sets.

\begin{mainthm}\label{thm:moving}
Assume \eqref{eq:mvlayer}. There exist a finite Galois extension
$\kp/\kk$, trivial if $\kk$ is infinite, and a finite-dimensional division
algebra $D$ over $\kp$ with the following property. Let $H_0$ be an
$\kp$-space of infinite dimension $\kappa$ with three linear
endomorphisms, and let $S$ be their common centralizer in
$\End_{\kp} H_0$. There is a right $A'$-module $N'$ with least
number of generators $\kappa$ and a continuous surjective unital
$O_{\kp}$-algebra map
\[
                \End_{A'} N'\longrightarrow D\otimes_{\kp} S
\]
with nilpotent kernel. Every summable family in the target lifts to
a summable family in the source. Here $O_{\kp}$ acts on the target
through $\kp$, and the topology is the product of the finite topologies
on the finitely many $S$-coordinates in an $\kp$-basis of $D$.
If the image of an endomorphism $e$ has a coordinate of infinite
rank $\nu$ on $H_0$, then $\gen(eN')\ge\nu$.

For a family of triples on spaces $H_j$ of possibly different
infinite dimensions, choose the modules simultaneously. For every
nonempty subset of the index set the corresponding direct sums of
modules and triples satisfy the same conclusion. The map carries the
coordinate projections to $1$ tensored with the corresponding
projections. The nilpotence bound can be chosen before the family
of triples.
\end{mainthm}

The proof is in Sections~\ref{sec:mvstart}--\ref{sec:kernel}.
The assertion about direct sums is needed because the kernel for
an infinite sum cannot in general be controlled by inspecting
individual endomorphism rings.

\subsection{Labeling copies of a centralizer}
We use the same device for both families. In one application the
space $V$ below will be one-dimensional. In the other it will
be countably infinite-dimensional. The field $\kp$ is as in
Theorem~\ref{thm:moving}.

\begin{lemma}\label{lem:deslabels}
Let $V$ be a nonzero $\kp$-space of at most countable dimension
equipped with a sequence of operators of common centralizer $S$. For
every infinite $\kappa$ there are $|\kk|^\kappa$ triples of
operators over $\kp$ in dimension $\kappa$, each with centralizer
topologically isomorphic to $S$ as an $\kp$-algebra. Every
nonzero map in each resulting centralizer has rank $\kappa$.
Between distinct triples all intertwining maps are zero.
\end{lemma}
\begin{proof}
Take an $\kp$-space $P$ of dimension $\kappa$ with three operators
whose centralizer consists of scalars. For $\kappa=\aleph_0$ take
the forward shift on a basis indexed by the nonnegative integers
and the projection onto the first basis line, with zero as the
third operator. Any commuting map acts by a scalar on the first
vector and hence by the same scalar on the whole basis. For
uncountable $\kappa$ use one Kronecker representation of dimension
$\kappa$ with endomorphism algebra $\kp$, by G\"obel and Simson
\cite[Theorem~1.2]{GS313}. See also the explicit formulation
in \cite[Theorem~5.6]{Eno313}. On the sum of its two spaces use the
projection onto the first and the two arrows extended by zero.

Fix a basis $(e_\alpha)_{\alpha<\kappa}$ of $P$. For each function
$a:\kappa\to \kk$ add the operator $e_\alpha\mapsto a(\alpha)e_\alpha$.
This use of function labels is related to the construction of
\cite[Theorem~B]{BTmoving313}. On $V\otimes_{\kp} P$ use the given
operators on the first factor and these four on the second.
For an intertwiner between the systems for $a,b$, each entry with
respect to a basis of $V$ is a scalar map on $P$ and is zero if
$a\ne b$. If $a=b$, evaluating on a fixed nonzero vector of $P$
shows that the scalar matrix is column-finite. The intertwiner
is exactly $f\otimes 1$ for $f\in S$. For $f\ne0$ the image
contains $f(v)\otimes P$ for some $f(v)\ne0$, giving rank $\kappa$.
This identification preserves
the finite topology in both directions, by testing on finite sums
of tensors and on tensors with a fixed nonzero second factor.

Finally any sequence of operators $c_0,c_1,\ldots$ on a space $H$
can be replaced by three operators on $\bigoplus_{n\ge0}H$.
Use the forward shift, the backward shift annihilating the first copy
and the diagonal operator with entries $c_n$. Intertwiners preserve
the kernel of the backward shift and then act identically on all
copies by the forward shift. The third condition is precisely
intertwining the original sequences. The resulting identification preserves the topology, the
infinite dimension and the asserted rank of nonzero commuting maps.
\end{proof}

\section{Maximal families with local endomorphism rings}\label{sec:local}

We first give a matrix argument valid over any ring. The Artin
algebra enters when we construct the family to which we apply it.
For a module $P$ with local endomorphism ring write
$D_P=\End P/\rad\End P$. A map between nonzero modules with local
endomorphism rings will be called radical if it is not an
isomorphism. For isomorphic modules the radical maps are identified
with the Jacobson radical by any isomorphism. Composing a radical
map on either side with a map between such modules gives a radical
map. Indeed a split injection or split surjection between nonzero
indecomposables is an isomorphism.

\begin{lemma}\label{lem:localmat}
Let $Z=\bigoplus_\alpha P_\alpha^{(J_\alpha)}$, where the
$P_\alpha$ are pairwise nonisomorphic with local endomorphism
rings. Entrywise reduction induces a continuous surjection
\begin{equation}\label{eq:localred}
 \End Z\longrightarrow
       \prod_{\alpha:J_\alpha\ne\varnothing}
          \End_{D_{P_\alpha}}\bigl(D_{P_\alpha}^{(J_\alpha)}\bigr)
\end{equation}
with kernel the matrices of radical maps. If this kernel is
nilpotent then it is the radical and $Z$ has full exchange.
\end{lemma}
\begin{proof}
Entries of a column vanish pointwise off finite subsets. Every
isomorphism is nonzero on a fixed nonzero vector in the source.
Thus only finitely many entries of the column can survive reduction,
and prescribing vanishing on this vector forces the reduced column
to be zero. This proves well-definedness and continuity.
For multiplicativity, fix a nonzero $v$ in a source summand and
a column $f$ with values in $Z$. Retain only the coordinates of
$f$ in the support of $f(v)$, obtaining a finite column $f_0$.
Each entry of $f-f_0$ annihilates $v$ and hence is a nonisomorphism.
The same holds for the entries of $u(f-f_0)$ for every $u\in\End Z$.
Thus both reduced columns are unchanged by truncation, before
and after applying $u$. This reduces the calculation to a finite
sum of composites. Column-finite matrices lift entry by entry.
The target is semiprimitive and is the topological endomorphism
ring of a semisimple module over the product of the division rings,
each acting in its own coordinate. Now use Lemma~\ref{lem:transfer}.
\end{proof}

If all composites of $h$ radical maps between the individual
types vanish, the kernel has $h$th power zero. Evaluate a product
on a single vector and expand one stage at a time. There are only
finitely many nonzero contributions at each stage. In particular
a common bound $h$ on the radical exponent for all finite sums
suffices. Place the $h$ factors of any radical composite between
successive coordinates of the sum of its $h+1$ objects. Each
single entry belongs to the radical of this finite sum,
since composing with a reverse map gives a nonunit in a local
endomorphism ring. More explicitly, for an entry $t$ with source
$P$ and any endomorphism $f$ of the finite sum, $1-ft$ is block
triangular relative to $P$ and its complement. The diagonal
blocks are a unit of $\End P$ and the identity.

\medskip
\noindent\emph{A direct splitting argument.}
Both assertions of Proposition~\ref{prop:finite} admit a proof
without flat modules. This is the proof
used in the formalization. Let $A$ be as in
Proposition~\ref{prop:finite}, let $G=\bigoplus_i P_i$ be the sum
of one representative of each finite indecomposable type and let
$M$ be an arbitrary right $A$-module.
Let $Z$ contain one copy of $P_i$ for each map $P_i\to M$,
with evaluation $q:Z\to M$. Every map from a finite module to
$M$ lifts through $q$ by finite decomposition. In particular
$q$ is onto. For each $z\in\ker q$ there is an endomorphism $p$
of $Z$ with $qp=0$ and $p(z)=z$. Indeed take a finite subsum
$F$ supporting $z$, lift the inclusion $q(F)\to M$ to $s:q(F)\to Z$
and extend $1_F-sq|_F$ by zero, viewing $1_F$ as the inclusion.

Use the reduction of Lemma~\ref{lem:localmat} on $Z$.
Its kernel $I$ has $I^n=0$ for a fixed $n$, by the bound
on compositions in the proof of Proposition~\ref{prop:finite} and finite generation of all $P_i$.
In the $i$th multiplicity space take the subspace of reduced
columns represented by maps $P_i\to\ker q$. Choose a projection
onto it and lift its values on the coordinate basis by these
very maps. Assembling the columns gives $r\in\End Z$ with
$qr=0$ and $(1-r)p\in I$ whenever $qp=0$. Put $a=1-r$.
For $z\in\ker q$ choose $p_j$ as above fixing $a^jz$ for
$0\le j<n$, which is possible since $qa=q$. Then
\[
       a^nz=(ap_{n-1})\cdots(ap_0)z=0.
\]
Thus $a^n$ factors through $q$ and gives a section of $q$.
Proposition~\ref{prop:add} now gives full exchange for $M$.

One can also recover a decomposition of $M$ directly. Let $e$ be
the projection onto the image of the section in $Z$. In each
multiplicity space choose bases of the image and kernel of the
reduction of $e$. The resulting changes of basis lift to a unit
of $\End Z$ since $I$ is nilpotent. After conjugation, $e$ agrees
modulo $I$ with a coordinate projection $d$ on $Z$. Then
$u=ed+(1-e)(1-d)$ lies in $1+I$ and satisfies $ud=eu$.
Thus $M$ is isomorphic to a subsum of $Z$.

\begin{proof}[Proof of Theorem~\ref{thm:good}]
Work first over a local base. Proposition~\ref{prop:input} gives
\eqref{eq:mvlayer}, so we may use the field $\kp$ and algebra $D$
of Theorem~\ref{thm:moving}. Take $V=\kp$ with zero operators
in Lemma~\ref{lem:deslabels}. By Theorem~\ref{thm:moving} the
resulting modules $L_\alpha$ over $A'$ have local endomorphism
rings with residue division algebra $D$. The maps between distinct
members lie in the kernel for their two-term sum, since no
intertwiner survives. In particular the members are pairwise
nonisomorphic. There is an integer $h$ such that every composite
of $h$ radical maps among them is zero. Indeed, use the map for
the sum of the distinct members. Its quotient is $\prod_\alpha D$,
since the common centralizer on the sum is $\prod_\alpha \kp$ and
$D$ is finite-dimensional. By the assertion about projections
each radical map, placed in its one matrix position, belongs to
the kernel. The uniform bound now applies. Thus if $\kp=\kk$,
Lemma~\ref{lem:localmat} gives all assertions, including arbitrary
multiplicities.

\smallskip
\noindent\emph{Restriction when the residue field is finite.}
Write $G=\operatorname{Gal}(\kp/\kk)$. For an $A'$-module $L$
let $ {}^g L$ have the same $A$-action with $u\in O_{\kp}$ acting
by the original action of $g^{-1}(u)$. For the restriction $R$ of $L$
to $A$ there is an isomorphism
\begin{equation}\label{eq:twists}
 R_{O_{\kp}}\simeq \bigoplus_{g\in G}{}^g L,\qquad
                     v\otimes u\longmapsto (v g^{-1}(u))_{g\in G}.
\end{equation}
Indeed the corresponding map on $O_{\kp}\otimes_O O_{\kp}$ is an
isomorphism modulo $\mathfrak M O_{\kp}$ and both sides are free of the same finite
rank over $O_{\kp}$.

Among all twists of all $L_\alpha$, any composite of $h|G|$
radical maps vanishes. Among the $h|G|+1$ objects in the chain at least $h+1$ have
the same twisting element $g$, though their labels may differ. The segments between
successive occurrences are radical, so the assertion follows by
untwisting. In particular the endomorphism ring of
$(R_\alpha)_{O_{\kp}}$, where $R_\alpha$ is the restriction of
$L_\alpha$, has a nilpotent radical and finite semisimple quotient
by Lemma~\ref{lem:localmat}. By faithful flatness
$E_\alpha=\End_A R_\alpha$ embeds in this endomorphism ring.
Its intersection $I_\alpha$ with the radical upstairs is nilpotent,
and $E_\alpha/I_\alpha$ embeds in the finite quotient upstairs.
Hence $\rad E_\alpha$ is nilpotent, since its image is the radical
of the finite ring $E_\alpha/I_\alpha$. Lift a primitive idempotent
of $E_\alpha/\rad E_\alpha$ to $E_\alpha$ and let $P_\alpha$ be
its image on $R_\alpha$.
This is a nonzero module with local endomorphism ring and finite
residue division ring. The central action of $\mathfrak{M}$ is
nilpotent, so its residue division ring is an $\kk$-algebra.

By Krull--Schmidt for finite sums of modules with local endomorphism
rings, $(P_\alpha)_{O_{\kp}}$ is a nonempty sum of some of the
terms in \eqref{eq:twists}. Equivalently one can diagonalize its
projection in the semisimple quotient and lift the conjugating
unit. Idempotents $e,f$ equal modulo the radical are conjugate by
the unit $fe+(1-f)(1-e)$. Each twist needs $\kappa$ generators.
Restriction multiplies a generating bound by at most $[\kp:\kk]$,
and scalar extension preserves a generating bound. Hence
$\gen P_\alpha=\kappa$.

Discard labels so that no twists from two remaining labels are
isomorphic. Each orbit meets at most $|G|$ of the original labels,
so we retain $|\kk|^\kappa$ of them. Their $P_\alpha$ are pairwise
nonisomorphic. After scalar extension every radical map between
these $P_\alpha$ has only radical entries between their twist
summands. For distinct labels this follows from the choice just made.
For equal labels use
\[
 \End_A P_\alpha\otimes_O O_{\kp}
             \simeq\End_{A'}((P_\alpha)_{O_{\kp}}).
\]
This holds without finite generation by adjunction and finite
freeness of $O_{\kp}$ over $O$. The extended radical is a nilpotent
ideal, hence is contained in the radical on the right, described
by Lemma~\ref{lem:localmat}. Thus every composite of $h|G|$
radical maps between the $P_\alpha$ is zero after extension and
therefore already over $A$. Lemma~\ref{lem:localmat} finishes
the local case. For several base factors use a factor attaining
$\mu_A(\kappa)$ and restrict along the projection.
\end{proof}

\begin{corollary}\label{cor:simson}
Let $A$ be an Artin algebra of infinite representation type.
For each infinite cardinal $\kappa\ge |A|$ there are $2^\kappa$
isomorphism classes of indecomposable modules of cardinality
$\kappa$ with local endomorphism rings. In particular, Simson's
conjectures $1_\infty$ and $2_\infty$ hold for all Artin algebras.
\end{corollary}
\begin{proof}
Each relevant $\kk_i$ embeds as scalars in a nonzero
semisimple quotient of $A_i$, so $2\le |\kk_i|\le\kappa$.
Consequently $\mu_A(\kappa)=2^\kappa$. A module needing exactly
$\kappa$ generators has cardinality $\kappa$ in this range, by
comparison with the free module. Use Theorem~\ref{thm:good} and
the upper bound in Lemma~\ref{lem:upper}.
If $A$ is not right pure semisimple, it has infinite representation
type by Proposition~\ref{prop:finite}. Starting with
$\kappa_0=\max(\aleph_0,|A|)$, take
$\kappa_{n+1}=2^{\kappa_n}$. This sequence is strictly
increasing by Cantor's theorem and gives $2_\infty$.
The unbounded range of $\kappa$ gives $1_\infty$.
\end{proof}

This also gives Conjecture~3 of \cite[p.~97]{Simson} for Artin
algebras. If every indecomposable right module is pure-injective,
the algebra has finite representation type. Indeed, for a fixed
ring the indecomposable pure-injectives have bounded cardinality,
as noted there. To recall why, inside a nonzero indecomposable
pure-injective take a nonzero pure submodule of cardinality at
most $\max(\aleph_0,|A|)$. Starting with one nonzero element,
adjoin witnesses for all solvable finite systems with parameters
in the current submodule and repeat countably often. The
pure-injective envelope of the resulting union splits off the
original module and hence equals it up to isomorphism. There is
only a set of possibilities for the union up to isomorphism.

\section{Exchange over a prescribed algebra}\label{sec:bad}

The scalar centralizer in Section~\ref{sec:local} gave a local
endomorphism ring. To separate finite from countable exchange we
need a centralizer with more idempotents.

\begin{theorem}\label{thm:small}
For each field $\LL$ there exist a unital $\LL$-algebra $B$ of at
most countable dimension and a faithful right $B$-module $V$ of countably
infinite dimension with finite exchange and without countable
exchange. Put $S=\End_B V$. Every nonzero tensor in
$S\otimes_{\LL} S^{\op}$ acts on $S$ by an operator of infinite
$\LL$-rank, where $b\otimes a^{\op}$ acts by $r\mapsto bra$.
In particular $S$ is prime. For every integer $m\ge1$ and
every nonzero idempotent $p$ in $R=\mathrm{M}_m(S)$,
\[
                         \mathrm{Z}(pRp)=\LL p.
\]
Each such corner is prime with zero left and right socles.
In particular it is not semiprimary.
\end{theorem}

Sections~\ref{sec:small}--\ref{sec:inject} prove this result.
The assertion on corners will exclude semiprimary endomorphism
rings for nonzero summands. Over a finite residue field we also
use their centers to distinguish conjugates in the descent argument.

\subsection{The two-arrow example}
For the Kronecker algebra over $\LL$ there is a short route from
Theorem~\ref{thm:small} to the countably generated counterexample.
Let $b_i$ act on $V$ by the right multiplications from a basis
of $B$. In $V\oplus V$ take the two axes, the diagonal and all
graphs of the $b_i$, writing these subspaces as $D_j$. Assign them
distinct monic irreducibles $p_j\in \LL[t]$. In $\LL(t)\otimes_{\LL}(V\oplus V)$
put
\[
 U=\sum_{j,\,h\ge1,\,0\le r<\deg p_j}
             \frac{t^r}{p_j^h}D_j,\qquad W=(V\oplus V)\oplus U.
\]
Here $j$ ranges over the whole list. The two arrows
$U\rightrightarrows W$ are inclusion and multiplication by $t$.
Both spaces have countably infinite dimension. By the pole
construction of \cite[Lemma~7.1]{FE} the topological endomorphism
ring is $S$. Here are the details. Write $(f_U,f_W)$ for a map
commuting with both arrows, identifying $f_U$ with $f_W|_U$.
For $v\in D_j$ and $h\ge1$ we have
\[
             f_W(v)=p_j^h f_U(v/p_j^h).
\]
Indeed the intermediate multiples $t^r v/p_j^h$ for
$0\le r<h\deg p_j$ lie in $U$ by polynomial division.
Modulo the rational span of $D_j$, all vectors of $W$ are regular
at $p_j$. Hence the image of $f_W(v)$ in that quotient is divisible
locally by every power of $p_j$ and is zero. The axes and diagonal
now give the same rational action on both copies of $V$. A pole of
this action would require both $(w,0)$ and $(0,w)$ in
$D_j\otimes_{\LL}\LL[t]/(p_j)$ for a nonzero leading coefficient
$w$. No prescribed subspace permits this. The action is therefore
constant, since elements of $W$ have degree at most zero at infinity.
The graphs force this action to commute with every $b_i$, and the
displayed equality and commutation with $t$ determine it on $U$.
Conversely each element of $S$ acts coefficientwise. Restriction
to constants and coefficientwise extension are continuous because
each rational vector uses only finitely many vectors of $V$.
Thus this representation has finite exchange and fails countable
exchange over every field, with no change in dimension for an
uncountable field.

Over the prescribed $A$ we must deal with the extra factor $D$ of
Theorem~\ref{thm:moving} and possibly descend from $\kp$ to $\kk$.
The following lemma handles the descent.

\subsection{Exchange under restriction}
Use the notation of \eqref{eq:twists}. For an $\kp$-algebra we
use the same twist convention, precomposing its scalar map with
$g^{-1}$.

\begin{lemma}\label{lem:desrestr}
Suppose $M'$ has finite exchange over $A'$ and has no common
nonzero summand with $ {}^g M'$ for $1\ne g\in G$. Then its
restriction $M$ to $A$ has finite exchange. If $M$ has exchange
for an index set, then so does $M'$.
\end{lemma}
\begin{proof}
Set $E'=\End_{A'} M'$, $E=\End_A M$ and
$\widehat E=\End_{A'}(M\otimes_O O_{\kp})$.
Use \eqref{eq:twists} to write $\widehat E$ as a matrix ring.
For $d\in E$ let $\alpha(d)$ be the
diagonal component at the identity of $d\otimes1$ in this decomposition.
The remaining diagonal components are its conjugates,
since $1\otimes g$ permutes the summands transitively as $g$ varies
and commutes with $d\otimes1$. Write
$\iota:E'\to E$ for inclusion. Then $\iota(b)\otimes1$ is diagonal and
\[
       \alpha(\iota(b))=b,\qquad
       \alpha(\iota(b)d \iota(c))=b\alpha(d)c.
\]
Both maps are additive and preserve summable families and their
sums, since evaluating after extension and projection tests finitely
many vectors at a time.

All matrices in $\widehat E$ with a single off-diagonal entry belong to its
radical. For such a matrix $f$ and any $h\in \widehat E$, the product $hf$
has only one possibly nonzero column and its diagonal entry belongs
to the radical by Lemma~\ref{lem:desrad} applied to two distinct
conjugates. Hence $1-hf$ is invertible by block triangularity.
The same holds for a single radical diagonal entry. It follows that
\[
 \alpha(dd')-\alpha(d)\alpha(d')\in\rad E',\qquad
        \alpha(d)\in\rad E'\ \Longrightarrow\ d\in\rad E.
\]
For the second assertion the conjugate diagonal entries are
all radical, hence $d\otimes1\in\rad \widehat E$. Thus each $1-ad$
is invertible after extending scalars and hence before extension
by faithful flatness.

Choose $p^2=p=b\alpha(d)$ with $1-p=c(1-\alpha(d))$ in $E'$.
For $q=\iota(p)$ put
\[
                   u=q \iota(b)d+(1-q)\iota(c)(1-d).
\]
Then $\alpha(u)=p^2+(1-p)^2=1$. Applying the radical
implication to $1-u$ shows that $u$ is a unit. The idempotent $u^{-1}qu$
and its complement lie in $Ed$ and $E(1-d)$ respectively.
This proves finite exchange for $M$.

Suppose a summable family $(x_j)$ adding to $1$ in $E'$ admits an
orthogonal refinement $e_j=b_j \iota(x_j)$ in $E$. Then
$r_j=\alpha(e_j)=\alpha(b_j)x_j$ sum to $1$ and are pairwise
orthogonal idempotents modulo $J=\rad E'$.
Lemma~\ref{lem:desrad}(3) gives a refinement in $E'$,
since $E'r_j\subseteq E'x_j$.
\end{proof}

\subsection{Separating the conjugates}
\begin{proof}[Proof of Theorem~\ref{thm:bad}]
As in Theorem~\ref{thm:good} it is enough to work over one local
factor attaining the maximum. Take $\kp$ and $D$ from
Theorem~\ref{thm:moving} using Proposition~\ref{prop:input}.

We first select a field $\LL$ containing $\kp$ such that
\begin{equation}\label{eq:dessplit}
 D\otimes_{\kp} \LL\longrightarrow\prod_{i=1}^b\mathrm{M}_{a_i}(\LL)
\end{equation}
is a surjection with nilpotent kernel. If $\kk$ is infinite then
$\kp=\kk$ and we take a finite extension $\LL/\kp$. Indeed over an algebraic
closure the quotient by the radical gives such a map. Take a finite
extension containing the entries of the images of a basis.
Surjectivity follows by rank and nilpotence by faithful flatness.
This extension may be inseparable. Apply Theorem~\ref{thm:small}
over $\LL$ to obtain $V_B$.

For finite $\kk$ take $j_0$ with $\kp=\kk(j_0)$
and an elliptic curve $\mathcal X/\kp$ with $j$-invariant $j_0$
\cite[III, Proposition~1.4(c)]{Sil313}. Use $\LL=\overline{\kk}(\mathcal X)$,
a countable field. Then \eqref{eq:dessplit} follows by scalar
extension from $\overline{\kk}$. Crucially, $\LL$ and $ {}^g \LL$ are
nonisomorphic as $\kp$-algebras for $1\ne g\in G$. An isomorphism
would preserve the subfield $\overline{\kk}$ of elements algebraic over $\kp$
and act on it by an extension of $g^{-1}$. Twisting constants
accordingly gives an isomorphism of the function fields over
$\overline{\kk}$, hence of the smooth projective curves
\cite[Tag~0BY1]{Stacks313}. Composing with translation by the negative of
the image of the origin gives a pointed isomorphism, hence a
Weierstrass change of variables
\cite[III, Proposition~3.1(b), Theorem~3.6 and Example~4.7]{Sil313}.
Equality of the $j$-invariants \cite[III, Proposition~1.4(b)]{Sil313}
forces $g^{-1}(j_0)=j_0$, a contradiction. Use $V_B$ from
Theorem~\ref{thm:small} in this case.

In both cases $V$ has countably infinite dimension over $\kp$ and
$B$ has at most countable dimension over $\kp$. Use the right actions
of an $\kp$-basis of $B$ on $V$. Their centralizer in $\End_{\kp} V$ is
$S=\End_B V$, since the actions include the $\LL$-scalars in their
span. Apply Lemma~\ref{lem:deslabels} and then
Theorem~\ref{thm:moving}, giving modules $M'_\beta$ over $A'$
indexed by the labels. Their restrictions $M_\beta$ to $A$ form
the family in the theorem. For any nonempty subfamily $I_0\subseteq I$ the
centralizer of the direct sum of its triples is $\prod_{I_0} S$ with
the product topology, by vanishing of the off-diagonal maps.
Put $M'_{I_0}=\bigoplus_{\beta\in I_0}M'_\beta$. We obtain
\[
 \End_{A'} M'_{I_0}
 \longrightarrow\prod_{\beta\in I_0}(D\otimes_{\kp} S)
 \longrightarrow\prod_{\beta\in I_0}\prod_{i=1}^b\mathrm{M}_{a_i}(S).
\]
Here $D$ is finite-dimensional over $\kp$ and the second map uses
\eqref{eq:dessplit} tensored over $\LL$ with $S$. A linear section
of \eqref{eq:dessplit} over $\LL$ acts by finite matrices on the
$S$-coordinates, lifting summable families. The composite is
continuous and surjective with nilpotent kernel, since both
nilpotence bounds are uniform. It carries coordinate projections
to the corresponding projections.

Every matrix factor on the right is the topological endomorphism
ring of a finite power of $V$. This power has finite exchange
by closure under finite sums and fails countable exchange by
inheritance to summands. The product has the same two properties
by coordinatewise refinement and obstruction in a single
coordinate. Indeed it can be realized by taking the direct sum of
these powers over the corresponding product of copies of $B$, each
acting in its own coordinate. Its finite topology is the product
topology. Lemma~\ref{lem:transfer} gives both conclusions for $M'_{I_0}$.
In the two-member case all maps between distinct members belong
as off-diagonal entries to the nilpotent kernel. A common nonzero
summand would give a nonzero idempotent there, which is impossible.
We verify (3) before restriction. A nonzero idempotent for a
single member survives in the product of matrix rings. Its corner
therefore maps onto a nonzero matrix corner, which is not
semiprimary by Theorem~\ref{thm:small}. Quotients of semiprimary
rings are semiprimary. For the generator bound, its image already
in $D\otimes_{\kp} S$ has a nonzero $S$-coordinate. By
Lemma~\ref{lem:deslabels} this coordinate has rank $\kappa$.
Theorem~\ref{thm:moving} gives the lower bound, and projection of
a generating set gives the upper bound. This proves (1)--(3)
if $\kk$ is infinite.

For finite $\kk$ every nonzero summand of $M'_{I_0}$ has an intrinsic
invariant. In its endomorphism ring, factor out the largest
nilpotent ideal and take the center. This gives a nonempty product
of copies of $\LL$ as an $\kp$-algebra. Indeed compression of the
displayed composite by a nonzero idempotent gives a surjection
onto a product of corners, at least one nonzero. Each nonzero
corner is prime by Theorem~\ref{thm:small}. Hence the product is semiprime, making the compressed
kernel the largest nilpotent ideal. The center assertion follows
from the same theorem and $O_{\kp}$-linearity. In particular the
$\kp$-structure here is intrinsic to the quotient of the endomorphism
ring as an $O_{\kp}$-algebra. For $ {}^g M'_{I_0}$ the
fields become $ {}^g \LL$. An isomorphism of products of fields
matches individual factors by primitive idempotents, so no
nonidentity conjugate can have a common nonzero summand with $M'_{I_0}$.
By Lemma~\ref{lem:desrestr} restriction to $A$ preserves the two
exchange conclusions. It preserves the infinite least number of
generators since $O_{\kp}$ is finite free over $O$.

If the restrictions of $M'_\beta,M'_\gamma$ for $\beta\ne\gamma$
had a common nonzero summand, extending scalars would give one
for the two finite sums of their conjugates. Every endomorphism
of the first sum factoring through the second has radical diagonal
entries by Lemma~\ref{lem:desrad}, applied to each pair of
conjugates. Equal twists have no common nonzero summand by the
two-member argument, and different twists are distinguished by
centers. The off-diagonal entries are radical in the whole matrix
ring as in Lemma~\ref{lem:desrestr}. Since there are only
finitely many entries, the entire endomorphism is radical. This rules out a nonzero
idempotent factoring through the second sum.

In fact every direct summand of a restricted member is
isomorphic to the restriction of a summand upstairs. Write
$E'=\End_{A'}M'_\beta$ and $E=\End_A M_\beta$. In the notation
of Lemma~\ref{lem:desrestr}, compression to the identity conjugate
recovers each element of $E'$ from its restriction. The difference
between an element of $E$ and the restriction of its compression
has zero compression and hence belongs to $\rad E$. Compression
followed by reduction modulo $\rad E'$ is a surjective ring map,
so it annihilates $\rad E$. Conversely, an element of $\rad E'$
has radical compression and hence lies in $\rad E$ by the same
test. This gives $E'\cap\rad E=\rad E'$. Thus restriction induces
\[
                          E'/\rad E'\ \simeq\ E/\rad E.
\]
An idempotent in $E$ can now be lifted modulo the radical to an
idempotent in $E'$ by finite exchange upstairs. The two are
conjugate in $E$ since they agree modulo the radical. This proves
the assertion about summands.

Take a nonzero such summand and let $p\in E'$ be the corresponding
idempotent. Restriction preserves its infinite generator number.
If $pEp$ were semiprimary, the radical of $pE'p$ would be nilpotent
by inclusion in $p(\rad E)p$, and its semisimple quotient would
be Artinian by the displayed isomorphism on corners. This contradicts
(3) upstairs.

This proves (1)--(3) in both cases. Apply
Proposition~\ref{prop:diagonal} to the whole sum for the final
assertion.
\end{proof}

\smallskip
\phantomsection\label{par:classes}\noindent\emph{Cardinality of the two families.}
Write $\operatorname{Iso}_{\le\kappa}(A)$ for the set of isomorphism
classes of modules on at most $\kappa$ generators. One can form
this set by identifying submodules of $A^{(\kappa)}$ whenever
their quotients are isomorphic. Let $\operatorname{Iso}_{=\kappa}(A)$
denote the subset of classes with generator number $\kappa$.
For either family the label map into this subset is injective.
For Theorem~\ref{thm:bad} this follows from (2), since isomorphic
nonzero modules have a common nonzero summand. Thus
Lemma~\ref{lem:upper} gives
\[
 \mu_A(\kappa)=|I|\le|\operatorname{Iso}_{=\kappa}(A)|
 \le|\operatorname{Iso}_{\le\kappa}(A)|\le\mu_A(\kappa).
\]
In particular the formula for $\mu_A(\kappa)$ is independent of
the choice of the commutative Artinian base. Equality of cardinalities
does not require either family to exhaust the classes.

\begin{corollary}\label{cor:disjoint}
The direct sum of the family in Theorem~\ref{thm:bad} has no common
nonzero summand with any sum of members of Theorem~\ref{thm:good},
even allowing repetitions in the latter.
\end{corollary}
\begin{proof}
Write $Z$ for the sum of the local modules and $M$ for the sum
of the family in Theorem~\ref{thm:bad}. A common nonzero summand
would give maps $Z\to M\to Z$ whose composite is a nonzero
idempotent. Its image in \eqref{eq:localred} is nonzero by
nilpotence. Some entry between two copies of a single $P_\alpha$
is therefore invertible. Inverting this entry gives maps
$i:P_\alpha\to M$ and $r:M\to P_\alpha$ with $ri=1$.
For the coordinate projections $e_\beta$ of $M$ we have
$\sum_\beta re_\beta i=1$. Some term is a unit by
Lemma~\ref{lem:local}, since the endomorphism ring is local.
This splits $P_\alpha$ off $M_\beta$, contradicting
Theorem~\ref{thm:bad}(3) because $\End P_\alpha$ is semiprimary.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
Proposition~\ref{prop:finite} gives (1) implies (2), and the next
three implications are immediate. Decompose $O$ as a finite product
of local rings and use the corresponding central idempotents in
$A$. Every indecomposable is supported on a single factor. If (1)
fails, some factor has infinite representation type. Apply
Theorem~\ref{thm:bad} with $\kappa=\aleph_0$ to that factor and
restrict along the projection. This contradicts (5). Here we use only the countable case of
Lemma~\ref{lem:deslabels}, which has an elementary shift construction.
For completeness we construct the finite duality used to pass to
the opposite algebra. Among finite $O$-modules with multiplicity-free
socle choose $I$ of greatest length. Such a maximum exists. Indeed,
for any candidate $I$ a composition series of $X$ gives
$\ell_O\Hom_O(X,I)\le\ell_O X$ by left exactness and the inequality
on simples. Take $X=O$ to bound $\ell_O I$. Every simple occurs
in $I$, since otherwise it could be added as a summand.

Every inclusion of $I$ in a finite $O$-module $Y$ splits. Choose
$L\subseteq Y$ maximal with $L\cap I=0$. The image of $I$ is
essential in $Y/L$, so the socle of $Y/L$ is that of $I$. Maximality
of the length forces $I\simeq Y/L$ by the given map. Taking a
pushout now extends every map into $I$ along an inclusion of finite
modules. The dual $X^*=\Hom_O(X,I)$ separates points, by mapping
a simple submodule of each nonzero cyclic submodule into $I$ and
extending. Hence $X\to X^{**}$ is injective and the length bound
makes it bijective. This duality interchanges finite right and left
$A$-modules and preserves indecomposability. Applying the result
to the opposite algebra completes the proof.
\end{proof}

\section{Passing from finite length to one parameter}\label{sec:mvstart}

We now prove Theorem~\ref{thm:moving}. Return to the
notation of Section~\ref{sec:real} and assume only
\eqref{eq:mvlayer}.

The proof adapts the moving modules, elimination and prescribed
poles of \cite[Sections~2--4]{BTmoving313}. We work with extensions
whose classes are defined over the residue field even in mixed
characteristic. A bound on the degree at infinity will give a
finite-dimensional division algebra in the target. We must then
account for the errors caused by imposing that bound.

\subsection{A varying finite module}
In this section and the next two, $V$ denotes a finite module over
an algebra obtained by scalar extension. The module of
Theorem~\ref{thm:small} reappears in Section~\ref{sec:small}.

Call a finite $A_{O(\mathbf t)}$-module \emph{constant} if it is
isomorphic to $B_{O(\mathbf t)}$ for a finite $A$-module $B$.
For any finite $O$-algebra, its radical extends to its radical over
$O(\mathbf t)$. Indeed the extended ideal is nilpotent, and a
division algebra $D_1$ in the semisimple quotient stays a division
algebra over $\kk(\mathbf t)$. The polynomial ring in central
indeterminates over $D_1$ is a domain, and the localization is
finite-dimensional over $\kk(\mathbf t)$. It follows that every simple
module after this extension is constant and that indecomposable
finite modules remain indecomposable, by applying the radical
assertion to their endomorphism rings.

Recall that maps on the ends of two extensions, written as
$a:U\to U'$ on the quotients and $b:W\to W'$ on the kernels, lift
to a map of extensions with classes $c,c'$ precisely when
\begin{equation}\label{eq:mvext}
                         b_*c=a^*c'.
\end{equation}
If either end is annihilated by $\mathfrak{M}$, the extension group is
an $\kk$-space since the two central actions agree. Thus if both kernels,
or both quotients, are annihilated by $\mathfrak{M}$, the test uses only
the classes of $a,b$ in their $\Hom$ spaces modulo $\mathfrak{M}$.
Invertibility of an endomorphism can likewise be tested modulo
$\mathfrak{M}$ since the ideal being factored out is nilpotent.
Throughout this argument the reduced morphism space is
\[
              \Hom_A(X,Y)/\mathfrak{M}\Hom_A(X,Y).
\]
We do not assume that arbitrary maps between the reductions of
$X$ and $Y$ lift. For our flat local extensions, the reduced
morphism spaces, their compositions and the extension groups
annihilated by $\mathfrak{M}$ extend by the residue field extension.

\begin{lemma}\label{lem:mvexist}
Over $O_{\ks}$ there exists a nonconstant finite module after a purely
transcendental extension in finitely many variables. If $\kk$ is
infinite, there is such a module over $O(\mathbf t)$ itself.
\end{lemma}
\begin{proof}
First replace $(O,\kk,A)$ by $(O_{\ks},\ks,A_{\mathrm{s}})$,
retaining the original letters for the new data.
Take the least length giving infinitely many indecomposable types.
There are only finitely many shorter types, even allowing decomposable
modules, by Krull--Schmidt. The modules under consideration are not
simple. Choose a simple submodule in each of them. Passing to an
infinite subfamily, we can fix both its type $W$ and the quotient
type $U$. Choose a finite free presentation
$0\to L\to P\to U\to0$, where only $P$ is required to be free.
Put $E=\Hom_A(L,W)$, a finite-dimensional $\kk$-space because
$\mathfrak M W=0$. Each middle term has the form
\[
       X_y=(P\oplus W)/\{(z,-y(z)):z\in L\},\qquad y\in E .
\]
Choose one point for each of infinitely many distinct indecomposable
middle terms. Keeping the maps on $L$ will let us specialize
splittings even if they do not preserve the chosen simple submodules.

Choose a minimal closed $\kk$-subvariety $Y\subseteq E$ containing
infinitely many of the chosen points. It is irreducible and every
nonempty open subset contains infinitely many chosen points. Its
function field $\KK_1=\kk(Y)$ is separably generated over $\kk$. Indeed in
characteristic $p>0$ the evaluation embedding of $\kk[Y]$ in the product
of copies of $\kk$ indexed by the chosen points of $Y$ still gives an
embedding into the product of copies of $\kk^{1/p}$ after extending
scalars to $\kk^{1/p}$. Compare coefficients in any finite independent
set occurring in a tensor. Localizing shows that
$\KK_1\otimes_{\kk} \kk^{1/p}$ is reduced, as required by the separability
criterion \cite[Tag~030W]{Stacks313}. Compare the passage to a
separating transcendence basis in
\cite[Proposition~2.3]{BTmoving313}.

Choose such a basis $\mathbf t$ and lift $\KK_1/\kk(\mathbf t)$ to a
finite \'etale local extension $O'/O(\mathbf t)$. Write $y=\sum y_i v_i$
in a basis of $E$. At the generic point lift the coordinates to
$g_i\in O'$ and use the same presentation with $\sum g_i v_i$
over $O'$ to obtain $X$. The choice of lifts has no effect.

Suppose the restriction of $X$ to $A_{O(\mathbf t)}$ were constant,
say $B_{O(\mathbf t)}$. The bimodule section of multiplication for
the finite \'etale extension makes $X$ a summand of $B_{O'}$.
We show that this splitting specializes on a nonempty open subset.
For the finitely many scalars of $O'$ needed in the following
calculation, include their products as they occur. On a nonempty
open set all their residues in $\KK_1$ can be evaluated. At a
chosen point $y$ there, take an $O$-linear map $\operatorname{ev}:O'\to O$
fixing $1$ whose reduction agrees with evaluation on those residues.
Indeed evaluation is linear on their finite-dimensional span
together with $1$. Extend it linearly to $\KK_1$ and lift on a basis
containing $1$ as in Section~\ref{sec:mvtransfer}. Thus $\operatorname{ev}$
respects the specified products modulo $\mathfrak M$.

Put $C=P\oplus W$ and choose a finite free cover $F\to B$.
Represent the split inclusion by $f:C_{O'}\to B_{O'}$ and lift
the retraction to $h:F_{O'}\to C_{O'}$. Apply $\operatorname{ev}$ to their
coefficients, equivalently restrict the arguments to $C,F$ and
project the values by $1\otimes\operatorname{ev}$. The first map kills
$(z,-y(z))$ for $z\in L$. Indeed the dependence on $g_i$ is
multiplied by values annihilated by $\mathfrak M$. More explicitly,
expand $f(0,v_i(z))$ in an $O$-basis of $O'$. Each coefficient
in $B$ is killed by $\mathfrak M$, so replacing a projected
product by the product of the residues is exact here. The second
map sends the relations of $B$ into those of $X_y$ since
projection sends a generic relation
$(z,-\sum g_i v_i(z))$ into a relation at $y$. For this last check
expand $z\in L_{O'}$ as a finite sum of scalar multiples of elements
of $L$. Only finitely many products are needed since we test on
generators of $L$ and of the relation module of $B$.

The induced composite on $X_y$ is the identity modulo $\mathfrak M$.
To see this, lift $f$ to $F_{O'}$ on each generator of $C$.
Projecting these lifts gives preimages under $F\to B$ of the
projected values of $f$. For the finitely many resulting products
of coefficients, projecting before or after applying $h$ gives
the same answer modulo $\mathfrak M$. The original composite
differs from the identity by relations, which project to relations
as above. Writing this composite as $1+u$, we have
$u^r X_y\subseteq\mathfrak M^r X_y$ for all $r$, so it is invertible.
Infinitely many distinct indecomposables $X_y$ would split off
$B$, contradicting Krull--Schmidt.

Return to the original $(O,\kk,A)$. A finite presentation of this
nonconstant module descends to $O_{\kp}(\mathbf t)$ for a finite Galois
extension $\kp/\kk$ since $O_{\ks}(\mathbf t)$ is the directed union of these
rings. Its restriction to $O(\mathbf t)$ is still nonconstant.
Indeed $O_{\kp}(\mathbf t)=O_{\kp}\otimes_O O(\mathbf t)$, as one sees by
reducing modulo the nilpotent maximal ideal of $O$. If the restriction
were constant, the descended module would be a summand of a constant
module by the same \'etale splitting. Over $O_{\kp}(\mathbf t)$ every such summand
is constant by the preservation of indecomposables under purely
transcendental extension. Base change back to $O_{\ks}(\mathbf t)$
contradicts the choice of the module. This restriction argument works
also for finite $\kk$. We will need an infinite field to specialize.
\end{proof}

\begin{lemma}\label{lem:mvone}
Over an infinite residue field admitting a nonconstant module as
above there is a finite $A_{O(t)}$-module $V$ of minimal length among
all nonconstant modules over all finite tuples of indeterminates.
For independent $x,y$ the modules $V(x)$ and $V(y)$ over $O(x,y)$
are nonisomorphic.
\end{lemma}
\begin{proof}
Among the nonconstant modules supplied by the hypothesis of
this lemma (available by Lemma~\ref{lem:mvexist}), choose one of
minimal length over all $O(\mathbf t)$.
Write it as $V(\mathbf t)$. Its two independent copies are
nonisomorphic. Otherwise take a finite presentation and matrices
for an isomorphism and its inverse. Include witnesses that the
relations map to relations and that both composites differ from
the identity on the generators by relations. Only finitely many
denominators occur. Specialize the second tuple at lifts of points
of $\kk$ keeping these denominators nonzero on reduction as
polynomials in the first tuple. This is possible since $\kk$ is
infinite. The two matrices now identify the first copy with a
constant module.

The following argument for choosing the ends, given in detail in
the next subsection, applies without change to a tuple of variables.
It uses only minimality and the nonisomorphism just proved. Write
$W,Q$ for the two constant ends, obtained from $W_0,Q_0$, with
$\mathfrak M Q_0=0$, and write $c(\mathbf t)$ for the extension
class. We retain two linear conditions when passing to one variable.
\begin{enumerate}
\item[(a)] The map $h\mapsto h^*c(\mathbf t)$ on
$\Hom_A(W_0,Q_0)\otimes_\kk\kk(\mathbf t)$ is injective.
Its kernel consists of the maps $W\to Q$ that lift to maps $W\to V(\mathbf t)$,
so this is exactly property~(1) of Section~\ref{sec:ends}. Its image lies in the
subspace of $\Ext^1_A(W_0,W_0)$ annihilated by $\mathfrak M$,
after extension of scalars. This subspace commutes with flat
base change by the kernel description using generators of
$\mathfrak M$.
\item[(b)] For the two independent tuples the equation
$b_*c(\mathbf y)=a^*c(\mathbf x)$ implies $a=0$. Indeed any
solution lifts by \eqref{eq:mvext}, and property~(3) of Section~\ref{sec:ends}
applies. Here $a$ acts on the quotient, so there is no
reduction ambiguity since $\mathfrak M Q_0=0$.
\end{enumerate}
Each condition has the form $\ker \mathbf{l}\subseteq\ker \mathbf{p}$ for two
finite matrices over $\kk(\mathbf x,\mathbf y)$. In (a)
take $\mathbf{p}$ to be the identity and in (b) take the projection
to $a$. In each case choose a matrix $\mathbf{d}$ with $\mathbf{p}=\mathbf{d}\mathbf{l}$ by factoring
through the image of $\mathbf{l}$ and extending linearly.

Choose $u,v$ in the affine space over $\kk$ at which all denominators
in the two identities and the two classes are nonzero, and set
\[
          \mathbf x=u+x(v-u),\qquad \mathbf y=u+y(v-u).
\]
The denominators remain nonzero by evaluation at $(x,y)=(0,1)$.
This serves the purpose of the power substitution in
\cite[Lemma~2.2]{BTmoving313}. The new classes give extensions
directly over $O(x)$ and $O(y)$, with the two linear conditions
preserved. No map out of the full ring $O(\mathbf t)$ is needed.
An isomorphism between their middle terms over $O(x,y)$ would
carry the first kernel into the second by (a).
The inverse does the same, so the induced map on the nonzero
quotient is invertible, contradicting (b).
The new module is therefore nonconstant and has the same length.
\end{proof}

\subsection{Choosing the ends of the extension}\label{sec:ends}
Use the following argument first with the minimal tuple in the
proof of Lemma~\ref{lem:mvone}, then afresh with its one-variable
output. In the former application $t,x,y$ denote tuples throughout.
Lengths here are taken over $O(t)$ and are preserved on extension
to $O(x,y)$. Minimality makes $V$ indecomposable, since otherwise all
its indecomposable summands would be constant. Thus its endomorphism
ring is local. Since simples are constant, $V$ is not semisimple.
Put $J=\rad\End_{A_{O(t)}} V$. Use $W=JV$ when $JV\ne0$, and
$W=\soc V$ otherwise. If $JV\ne0$ then $JV$ is proper by nilpotence of $J$.
Otherwise $\soc V$ is nonzero by finite length and proper since
$V$ is not semisimple. Since $\mathfrak{M}V\subseteq JV$,
the quotient $Q=V/W$ is annihilated by $\mathfrak{M}$. By minimality the
two ends are obtained from finite $A$-modules $W_0,Q_0$.
Faithful flatness gives $\mathfrak{M}Q_0=0$. Write
\begin{equation}\label{eq:mvseq}
 0\longrightarrow (W_0)_{O(t)}\longrightarrow V
          \longrightarrow (Q_0)_{O(t)}\longrightarrow 0.
\end{equation}
The following properties will be used in place of minimality
itself, as in \cite[Lemma~3.1]{BTmoving313}.
\begin{enumerate}
\item Every map $W\to V$ has image in $W$. In the first case
precompose it with the elements of $J$ viewed as maps $V\to W$.
Each composite has image shorter than $V$, so belongs to $J$
by locality. Their images sum to the required image. The socle
case is immediate.
\item The image on $Q$ of $\End_{A_{O(t)}}V$ is a division algebra
$\Delta$. Indeed $J$ acts trivially on $Q\ne0$.
\item Every map $V(y)\to V(x)$ has image in $W(x)$. The image is
shorter by nonisomorphism, so it is constant, even over these two
variables. Identify it with a constant module and interchange
$x,y$ in the epimorphism onto it, keeping its inclusion in $V(x)$
unchanged. More explicitly, write the image as $C_{O(x,y)}$
for a finite $A$-module $C$. Interchanging the variables gives
an epimorphism $V(x)\to C_{O(x,y)}$.

To see why the inclusion has image in $W(x)$, put
$B=O(x)$ and $B'=O(x,y)$. Write $V_B$ for the original module
with $t=x$. No $A_B$-linear map $V_B\to C_B$ is injective.
Indeed extension to $B'$ followed by the inclusion would give
an injective endomorphism of $V(x)$ with proper image, which is
impossible for a module of finite length. Choose a
$B$-basis of $B'$ and restrict the epimorphism and inclusion to
$A_B$. Their composite has entries which, on each input vector,
are finite sums of composites
\[
                      V_B\longrightarrow C_B\longrightarrow V_B.
\]
Each composite is a nonunit and therefore has image in $W_B$.
As the first map onto $C_{B'}$ is surjective, the given image is
contained in $W(x)$. This argument uses only finite support on
individual vectors.
\end{enumerate}

When $\kk$ is infinite use these data over $O$ itself. Otherwise
perform the construction over $O_{\ks}$. The finite ends, the condition
$\mathfrak{M} Q_0=0$ and the finitely many coefficients in the
extension class descend to a finite Galois stage $O_{\kp}$.
First descend presentations for both ends, then use flat base
change for $\Ext^1$ and enlarge the stage to include all coefficients.
Minimality at the finite stage is unnecessary. The
vanishings in (1) and (3) descend by faithful flatness and base
change for $\Hom$. In particular $W$ is invariant already at
the finite stage by (1), so the action on $Q$ is defined there.
The image algebra in (2) embeds in the division
algebra upstairs and is finite-dimensional over $\kp(t)$, hence is a
division algebra. This remains true at any larger finite stage
inside $\ks$.

\section{Prescribing endomorphisms by rational functions}\label{sec:mvtransfer}

In this section and the next, $O,A,\kk$ denote the base ring, the
algebra and the residue field at the chosen stage.
We may enlarge a finite stage twice
before fixing the three operators. All choices can be made over an
infinite original $\kk$ without any enlargement. Put $\KK=\kk(t)$ and
use unmarked tensor products over $\kk$.

\subsection{A criterion for lifting a map of quotients}
For an $\kk$-space $L$ write $\widetilde L$ for a free $O$-module on a
chosen basis, with reduction identified with $L$. We can take
$\widetilde{\KK}=O(t)$. Indeed lifting a basis of the reduction of
a flat $O$-module gives a surjection from a free module by nilpotence
of $\mathfrak{M}$, and its kernel has zero reduction by flatness and
hence vanishes. Any $\kk$-linear map lifts between the corresponding
free modules by lifting matrix entries and keeping zero entries zero.
The assignment sending a map to its lift need not preserve
addition or composition.

Choose bases of the finite-dimensional $\kk$-spaces
\[
 E=\Ext^1_A(Q_0,W_0),\quad \Gamma=\End_A Q_0,\quad
 D_0=\End_A(W_0)/\mathfrak{M}\End_A(W_0).
\]
Let $c(t)\in E\otimes \KK$ be the class of \eqref{eq:mvseq}. The
left action of $D_0$ is by pushout and the right action of $\Gamma$ by
pullback. Write $m=\dim_{\kk} E$. For the chosen basis $(d_i)$
of $D_0$, let $\mathbf{c}(t)$ be the matrix whose $i$th column is the
coordinate vector of $d_i c(t)$ in the basis of $E$.

For an $\kk$-space $H$ and a subspace $U\subseteq \KK\otimes H$,
take $N=N(U,H)$ to be the
preimage of $Q_0\otimes U$ in $V\otimes_O\widetilde H$. Thus
\begin{equation}\label{eq:mvN}
 0\longrightarrow W_0\otimes_O O(t)\otimes_O\widetilde H
    \longrightarrow N\longrightarrow Q_0\otimes U\longrightarrow0.
\end{equation}
The kernel is the sum of images of all $A$-maps $W_0\to N$.
Indeed it is a sum of copies of $W_0$ and every such map has image
in the kernel, by extending each component $W_0\to V$ to $O(t)$
and applying property~(1) of Section~\ref{sec:ends}. In particular every endomorphism induces a
map $s\in \Gamma\otimes\End_{\kk} U$ on the quotient. We use $x$ for the
output variable, $y$ for the input variable, and write $s(u)$
in $\Gamma\otimes U$. The expression $c(x)s(u)$ applies the right
$\Gamma$-action and multiplies the rational functions.

\begin{lemma}\label{lem:mvlift}
An element $s\in\Gamma\otimes\End_{\kk} U$, regarded as an
endomorphism of the quotient, lifts to an endomorphism of $N$ if
and only if
\begin{equation}\label{eq:mvlift}
 w=(w_j)\in U^m,\quad \mathbf{c}(y)^{\mathsf{T}}w=0
 \quad\Longrightarrow\quad
                    \sum_{j=1}^m(c(x)s(w_j))_j=0.
\end{equation}
The subscript on a summand denotes its $j$th $E$-coordinate.
\end{lemma}
\begin{proof}
With a free coefficient module $\widetilde L$ on the kernel side,
the extension group of $Q_0\otimes U$ by $W_0\otimes_O\widetilde L$
identifies with $E\otimes\Hom_{\kk}(U,L)$. Indeed $\Ext^1_A(Q_0,-)$
commutes with direct sums by a resolution by finite projectives,
and sums in the first variable give products. For
$L=\KK\otimes H$ the class of \eqref{eq:mvN} is multiplication by
$c(t)$ restricted to $U$. For a single copy of $V$, pull back at
$1\in \KK$ and use extension of scalars and restriction to obtain
$c(t)$. For any other element of $\KK$ use multiplication by a lift in
$O(t)$ on both ends. Applying this in each summand gives the claim.

The kernel maps reduce modulo $\mathfrak{M}$ to all sums
$\sum_i d_i\otimes\psi_i$, with $\psi_i$ arbitrary linear maps on
$\KK\otimes H$. This follows by lifting column-finite matrices, since
$W_0$ is finite. Test \eqref{eq:mvext} in each coordinate on an
independent input $w_j$ and add. We need
\[
   \sum_i\psi_i\big((\mathbf{c}(y)^{\mathsf{T}}w)_i\big)
                         =\sum_j(c(x)s(w_j))_j
                      \qquad(w\in U^m).
\]
Conversely we recover the separate coordinates by setting the
other inputs to zero. Existence of the $\psi_i$ amounts to defining
the left-hand linear map on the image of $\mathbf{c}(y)^{\mathsf{T}}$ and then
extending linearly, which proves \eqref{eq:mvlift}.
\end{proof}

We will also use the following form with different source and
target extensions. Write their classes as
$\xi:U\to E\otimes L$ and $\xi':U'\to E\otimes L'$ with kernel
coefficient modules $\widetilde L$ and $\widetilde{L'}$.
For $s:U\to\Gamma\otimes U'$ put
$\xi'_s(u)=\sum_r\xi'(u'_r)\gamma_r$ when
$s(u)=\sum_r\gamma_r\otimes u'_r$. Exactly the same linear extension
argument shows that the given map on quotients lifts if and only if
\begin{equation}\label{eq:twolift}
 w\in U^m,\quad
 \left(\sum_j(d_i\xi(w_j))_j\right)_i=0
       \quad\Longrightarrow\quad \sum_j(\xi'_s(w_j))_j=0.
\end{equation}
The left-hand side uses only the source class. The right-hand
side uses only the target class and $s$.

\subsection{Elimination and the choice of poles}
Use an $\kk(y)$-basis of $\ker \mathbf{c}(y)^{\mathsf{T}}$ consisting of polynomial
columns $b(y)$. For $z\in \Gamma\otimes \kk(x,y)$ the equations
\[
                     b(y)^{\mathsf{T}}(c(x)z)=0\quad\text{for all }b
\]
have only the zero solution. Indeed $c(x)z$ lies in the column
space of $\mathbf{c}(y)$, and lifting its coefficients on the kernel gives
a morphism $V(y)\to V(x)$ inducing $z$, by \eqref{eq:mvext}.
Property~(3) of Section~\ref{sec:ends} forces $z=0$. To make the scalar compatibility
in this lift explicit, choose the bases of $\kk(x)$, $\kk(y)$
and $\kk(x,y)$ over $\kk$ to contain $1$ and lift that vector to
$1$. Pull back a free presentation of $Q_0$ along the column
indexed by $1$. Equality of the two classes
on this column gives a correction on the free module. Extend the
corrected lift to each remaining column by multiplying by its
basis element. On the relations the result agrees with the prescribed
kernel map, since that map commutes with the coefficient action.
The resulting map of middle terms commutes with this action on
the kernel and on the chosen generators, hence everywhere.

Choose $n=\dim_{\kk} \Gamma$ independent rows
to form the invertible matrix $\mathbf{m}(x,y)$ of a subsystem. Let $r_i$
be the degree of the column $b_i$ used in row $i$. We can arrange
\[
                       \deg_y\det \mathbf{m}=\sum_i r_i.
\]
Choose $\gamma$ in the residue field with $\det \mathbf{m}(x,\gamma)\ne0$,
enlarging a finite stage if necessary. Replace $x$ and $y$ by
$\gamma+1/x$ and $\gamma+1/y$, respectively, and take the columns
$y^{r_i} b_i(\gamma+1/y)$, doing the same for the other basis
columns with their own degrees. The leading determinant is nonzero
by choice of $\gamma$. The coordinate change lifts to $O(t)$
by lifting $\gamma$. We continue to write $c(t)$ for
the transformed class $c(\gamma+1/t)$ and similarly for its matrix.

Up to a factor in $\kk(x)^\times$ write
\[
    \det \mathbf{m}=q(y)p(x,y),\qquad q\in \kk[y],\quad p\in \kk[x,y],
\]
with every irreducible factor of $p$ involving both variables.
On setting $y=x$, the vector $z=1$ solves the system
because $c(x)$ belongs to the column space of $\mathbf{c}(x)$.
It follows that $p(x,x)=0$ since $q(x)\ne0$. In particular
$\ell=\deg_y p\ge1$. Write $a=\deg q$ and $r=a+\ell$.

Choose seven distinct points $\beta_1,\ldots,\beta_7\in\kk$ away from the
zeros of $q$. For every mixed irreducible factor $p_0$ require
\begin{equation}\label{eq:mvpoints}
 \deg_x p_0(x,\beta_j)>0,\qquad p_0(\beta_i,\beta_j)\ne0\quad(i\ne j).
\end{equation}
As in \cite[Lemma~4.2]{BTmoving313}, choose the points successively.
Preserving the leading coefficient in $x$ excludes only finitely
many values. For each earlier $\beta_i$, the polynomial
$p_0(\beta_i,y)$ is nonzero by primitivity and $p_0(x,\beta_i)$
is nonconstant by construction. Avoiding the roots of both
enforces the second condition in both orders. Thus
$p_0(x,\beta_j)$ has a root in $\overline{\kk}$ and none of its
roots is another marked point. The conditions can also be imposed
on all geometric factors since primitivity in either variable
persists under field extension by B\'ezout's identity.
For a finite base field
make these choices in $\ks$ and enlarge the Galois stage to contain
all seven points. We now fix the stage.

For three operators $u_i$ on a nonzero space $H_0$, set
$H=H_0\oplus H_0$ and let $S$ be their common centralizer.
In $\KK\otimes H$ prescribe seven $\KK$-subspaces generated, respectively,
by the vectors
\[
    (v,0),\quad (0,v),\quad (v,v),\quad
    (v,u_i v)\ (1\le i\le3),\quad (v,tv)
                    \qquad(v\in H_0).
\]
Write $w_j(t,v)$ for these generators, $\pi_j=t-\beta_j$, and put
\[
 U_d=\kk[t]_{\le d}\otimes H+
       \sum_{1\le j\le7,\,h\ge1,\,v\in H_0} \kk\,\pi_j^{-h} w_j(t,v)
          \quad(d\ge1),\qquad U=U_{d_\infty}.
\]
The first three subspaces will force identical actions on the
two axes. The next three encode the prescribed operators. The last
one forces the input and output variables to agree. We retain only
a bounded polynomial part so that the coefficients of the action
will range over a finite-dimensional space.

The degree bound $d_\infty$ will be chosen sufficiently large in
terms of the extension data alone. Always take $d_\infty\ge r+1$. By partial fractions $U_d$
consists of the rational vectors of degree at infinity at most $d$
with finite poles allowed only at the $\beta_j$, regular there
modulo the respective subspaces. To see the last condition, at a
graph subtract the graph applied to the principal part of the first
coordinate. For the variable graph this introduces at most a constant
term. For the two axes subtract the principal part on the chosen
axis.

\subsection{Recovery of the common centralizer}
View the division algebra $\Delta$ of property~(2) in Section~\ref{sec:ends} inside $\Gamma\otimes \KK$.
\begin{lemma}\label{lem:mvsymbol}
For each endomorphism of $N$ there is a unique
\[
 g\in\big(\Delta\cap(\Gamma\otimes q^{-1}\kk[t]_{\le a})\big)\otimes S
 \quad\text{such that}\quad s(u)=g(x)u\quad(u\in qU_{d_\infty-a}).
\]
Products are computed in $\Delta\otimes_{\kk} S$.
Here $S$ acts in the same way on both coordinates of $H$. The
assignment preserves sums, products and the identity, and is
continuous in the finitely many $S$-coordinates.
\end{lemma}
\begin{proof}
Apply \eqref{eq:mvlift} to $b_i(y)u$ whenever $y^h u\in U$ for
$0\le h\le r_i$. In coordinates this gives row $i$ of $\mathbf{m}(x,y)s=0$,
where multiplication by $y$ means precomposition on the input
and $x$ acts on the output. The coefficients of the adjugate
multiplying row $i$ have $y$-degree at most $r-r_i$. Hence
\begin{equation}\label{eq:mvrec}
      p(x,y)s(q(y)u)=0
              \quad\text{if }y^h u\in U\ (0\le h\le r),
\end{equation}
with the same convention for each monomial in $p$.

Put $B=\kk(x)[y]/(p)$. Every nonzero element of $\kk[y]$ becomes
invertible in $B$ by the mixed factor condition. Define the
$\kk(x)$-linear map
\[
 \eta:B\otimes H\longrightarrow \Gamma\otimes \kk(x)\otimes H,\qquad
 \eta(y^h v)=s(qy^h v)\quad(v\in H,\ 0\le h<\ell).
\]
Then $\eta(u)=s(qu)$ on $U_{d_\infty-a}$, using the natural map to
$B\otimes H$ on the left. For $\ell\le h\le d_\infty-a$ apply
\eqref{eq:mvrec} to $y^{h-\ell}v$. The highest input degree is
$h+a\le d_\infty$, so the leading coefficient of $p$ determines the next
value. At a pole apply \eqref{eq:mvrec} to $\pi_j^{-h}w_j$ for
$h\ge1$. The required multiples have degree at infinity at most
$r+1-h\le d_\infty$ and meet the pole conditions. Expand $p$ in powers
of $\pi_j(y)$. Its constant coefficient $p(x,\beta_j)$ is nonzero,
and the other terms reduce to earlier pole orders or polynomials
of degree at most $\ell$. The same recurrences hold for $\eta$
since $p=0$ in $B$, proving the assertion.

Let $\vartheta_j(x):\kk(x)\otimes H\to\kk(x)\otimes H_0$
be a quotient map with kernel the prescribed subspace at $j$, for instance $(v,w)\mapsto w-xv$ for the last
graph. Apply an arbitrary output coordinate in $\Gamma\otimes H_0$
to
\[
                  b\longmapsto\vartheta_j(x)\eta(bw_j(y,v)).
\]
The resulting $\kk(x)$-linear functional $\varphi:B\to \kk(x)$ satisfies
\[
 \varphi(\pi_j(y)^{-h}y^d)\in \mathcal R_j:=\kk[x,1/\pi_i(x):i\ne j]
                   \qquad(h\ge0,\ 0\le d<\ell).
\]
Indeed $\pi_j^{-h}y^d w_j\in U_{d_\infty-a}$ since $d+1-h\le\ell$.
The quotient action has values in $\Gamma\otimes U$, so projection removes
the possible pole at $\beta_j$.

We give the argument of \cite[Lemma~4.3]{BTmoving313} showing that
$\varphi=0$. With $B$ acting on its dual by precomposition, the
$\mathcal R_j$-span of the $\pi_j^{-h}\varphi$ lies in $(\mathcal R_j)^\ell$ in
the dual basis. It is finitely generated, hence some
$\pi_j^{-h-1}\varphi$ is a combination of the preceding terms.
Multiplication by $\pi_j^{h+1}$ gives
\[
                       (1-\pi_j(y)b(x,y))\varphi=0,
                       \qquad b\in \mathcal R_j[y].
\]
The multiplier is a unit in $B$. A common irreducible factor with
$p$ would divide the numerator after clearing denominators, by
Gauss's lemma. At a root $\alpha$ of $p_0(x,\beta_j)$ as in
\eqref{eq:mvpoints}, the denominators are nonzero and the
multiplier has value $1$ at $(\alpha,\beta_j)$, a contradiction.

It follows that $\eta$ preserves all seven subspaces from the
input to the output, even on multiples by arbitrary elements of $B$.
The axes and diagonal give the same map $\eta_0$ on both coordinates.
The variable graph gives
\[
       \eta_0(byv)=x\eta_0(bv)\qquad (b\in B,\ v\in H_0).
\]
Since $p(x,x)=0$, substitution $y=x$ defines a homomorphism on
$B$. The identity above gives $\eta_0(bv)=b(x,x)\eta_0(v)$.
Write $\eta_0(v)=q(x)g(x)v$. This vector occurs in $s(qv)$
on either axis. Its principal part vanishes at each marked point.
At an axis point test the opposite axis, and at a graph point test
the second axis. No other finite poles are allowed.
The input $t^{d_\infty-a}v$ now
bounds the degree of $qg$ by $a$. The three remaining graphs give
commutation with $u_1,u_2,u_3$ in each coefficient.

Take $d_\infty\ge a+\max_b\deg b$. Applying \eqref{eq:mvlift} to
$q(y)b(y)v$ for all basis columns gives
$b(x)^{\mathsf{T}}c(x)g(x)=0$ entrywise. Thus for each input and output
coordinate of $H_0$ the corresponding element of $\Gamma\otimes \KK$
lifts by \eqref{eq:mvext} to an endomorphism of $V$ and lies in
$\Delta$. In the finite space $\Gamma\otimes q^{-1}\kk[t]_{\le a}$ extend a
basis of the intersection with $\Delta$ to a basis. Coefficient
comparison gives the stated tensor product, without any finiteness
assumption on $H_0$.

The values $s(qv)$ give uniqueness and continuity. To recover the
value of each $S$-coordinate on one vector, test the endomorphism
on lifts of the corresponding inputs for a basis of $Q_0$ and read
off the finitely many coefficients. The space $qU_{d_\infty-a}$ need not
be invariant. For multiplicativity use the two axis points separately, with inputs $q^2\pi_j^{-h}v$ on the
corresponding axis. For $h>2a$ they lie in $qU_{d_\infty-a}$ and
the first map, with coefficient $g_1$, sends them to
$q(qg_1)\pi_j^{-h}v$ in $\Gamma\otimes qU_{d_\infty-a}$. This permits the
second formula to be applied and proves the product rule by
cancelling the common rational factor. The additive and identity
assertions follow by uniqueness.
\end{proof}

\section{The image and the nilpotent kernel}\label{sec:kernel}

By Lemma~\ref{lem:mvsymbol} the action on $qU_{d_\infty-a}$ determines
an element $g$ of $\Delta\otimes S$. We first decide which $g$
occur by studying residues modulo $q$. Then we show that all maps
with $g=0$ factor through sums of copies of a fixed finite module.
This will give the nilpotent kernel after removing summands.

\subsection{The finite-dimensional coefficient algebra}
Let $T$ be the localization of $\kk[t]$ inverting all polynomials
prime to $q$. Put $B_q=T/qT$ and let $\rho:T\to B_q$ be reduction.
For constant $q$ use $T=\KK$ and $B_q=0$. The space $U$ lies in
$T\otimes H$, and coefficientwise reduction maps it onto
$B_q\otimes H$ with kernel $qU_{d_\infty-a}$. Indeed low degree
polynomials give representatives, and division by $q$ on the kernel
preserves the required regularity at the chosen points and reduces
the degree at infinity by $a$. We can therefore write
\begin{equation}\label{eq:mverror}
      s(u)=g(x)u+\varepsilon(\rho u),\qquad
      \varepsilon:B_q\otimes H\longrightarrow \Gamma\otimes \KK\otimes H.
\end{equation}
Define
\[
 \begin{aligned}
 R_0&=\rho\big(\ker(\mathbf{c}(t)^{\mathsf{T}}:T^m\longrightarrow \KK^{\dim_{\kk} D_0})\big),\\
 Y_0&=\left\{z\in\Hom_{\kk}(B_q,\Gamma\otimes \KK):
       \sum_j(c(x)z(v_j))_j=0\ \text{for every }(v_j)\in R_0\right\}.
 \end{aligned}
\]
Here $R_0$ is finite-dimensional over $\kk$, and $Y_0$ is
finite-dimensional over $\KK$. A basis of $R_0$ lifts to polynomial
relations. Clear a denominator prime to $q$ and multiply by a
polynomial inverse of that denominator modulo $q$. Take $d_\infty$ at
least as large as the degrees of these lifts.

For each fixed input vector and output functional of $H$, the
corresponding component of $\varepsilon$ lies in $Y_0$. Indeed the $g$-term
already satisfies the vanishing condition \eqref{eq:mvlift} in
the larger target $\Gamma\otimes \KK\otimes H$.
For $\delta\in\Delta$, lift to an endomorphism of $V$, with
kernel action reducing to $\sum_i d_i f_i$ over $\KK$. By
\eqref{eq:mvext}, $c\delta=\sum_i f_i d_i c$. Thus on a relation $w$
we have
\[
       \sum_j(c\delta)_j w_j
           =\sum_i f_i(\mathbf{c}^{\mathsf T}w)_i=0.
\]
Each $S$-operator acts on $H$ alone and preserves this equality.
Applying the condition to our lifted polynomial
relations gives the assertion for $\varepsilon$. Conversely these component
conditions suffice for \eqref{eq:mvlift}, since the reduction of
each relation lies in $R_0\otimes H$ by comparison of the finitely
many input components.

\begin{lemma}\label{lem:mvimage}
The image of the assignment in Lemma~\ref{lem:mvsymbol} is
$D\otimes S$ for a finite-dimensional $\kk$-division algebra
$D\subseteq\Delta$ independent of the triple. Every summable family
in this image lifts to a summable family.
\end{lemma}
\begin{proof}
Take $D$ to be the subspace of
$\Delta\cap(\Gamma\otimes q^{-1}\kk[t]_{\le a})$ consisting of elements
$d$ for which some $z\in Y_0$ satisfies
\begin{equation}\label{eq:mvcorr}
                  d(x)u+z(\rho u)\in \Gamma\otimes T
                                   \qquad(u\in T).
\end{equation}
Each entry of $g$ in \eqref{eq:mverror} satisfies this condition.
Use low-degree polynomial representatives of $B_q$ in the equation
and observe that $dq\in \Gamma\otimes T$ on the remaining multiples
of $q$. Extending a basis of $D$ thus gives containment of the image
in $D\otimes S$.

We can choose corrections with poles only at factors of $q$
and a uniform bound on their degrees at infinity. It suffices
to do so on a $\kk$-basis of $D$. For one such $d$, take $z$ as
in \eqref{eq:mvcorr}. For the finitely many polynomial representatives
$r$ of a basis of $B_q$, the entries of $d r+z(\rho r)$ lie in $T$.
Choose a common polynomial denominator $p$ prime to $q$ and multiply
it by a polynomial inverse modulo $q$ so that $p\equiv1\bmod q$.
Then
\[
        d r+pz(\rho r)=p\bigl(d r+z(\rho r)\bigr)+(1-p)d r
\]
is polynomial, since $qd$ is polynomial. Moreover $pz\in Y_0$
because $Y_0$ is a $\KK$-space. Its entries have poles only at
factors of $q$. The finitely many chosen corrections give the
required uniform bound, which we include in $d_\infty$. For
$B_q=0$ take the zero correction.
All conditions on $d_\infty$ have now been specified independently of
the operators.

Apply the expression in \eqref{eq:mvcorr} coefficientwise to $U$.
There are no poles at factors of $q$, by construction. At the
seven marked points the correction is regular and the action of
$d$ on the $\Gamma$-coordinate preserves the prescribed subspaces.
The degree at infinity is at most $d_\infty$. Thus the expression maps
$U$ into $\Gamma\otimes U$ and satisfies \eqref{eq:mvlift}. It lifts by
Lemma~\ref{lem:mvlift}, giving $d\otimes1$ in the image.
For $1\otimes b$ with $b\in S$, lift the matrix acting by $b$
on both coordinates of $H$ to $\widetilde H$, keeping zero entries
zero. Its action on $V\otimes_O\widetilde H$ preserves $N$ because
the induced quotient map preserves $Q_0\otimes U$. We obtain
the desired equality by composing the two kinds of lifts and adding.
For $d,d'\in D$ the image contains $dd'\otimes 1$ and $1\otimes 1$.
Applying a linear functional on $S$ taking $1$ to $1$ gives
$dd',1\in D$. Thus $D$ is a finite-dimensional unital subalgebra
of the division algebra $\Delta$ and is itself a division algebra.

Fix one lift for each element of a basis of $D$. Compose each on
the right with the lifts of the corresponding $S$-components and
add. In a summable family each fixed column of each $S$-component
is zero for all but finitely many indices. With the indicated
choice of matrix lifts this remains true on $\widetilde H$, proving
summability on $N$.
\end{proof}

\subsection{Factoring the error through a fixed finite module}
\begin{lemma}\label{lem:mvker}
There exists a finite $A$-module $B_0$, independent of the triple,
such that the kernel in Lemma~\ref{lem:mvimage} consists precisely
of the maps factoring through direct sums of copies of $B_0$.
\end{lemma}
\begin{proof}
Let $g=0$. If $q$ is constant then $s=0$, so the map factors through
the kernel of \eqref{eq:mvN}, a sum of copies of $W_0$. In this case
set $B_0=W_0$. Otherwise choose $b$ large enough that the matrix
$\mathbf{c}'=q^b\mathbf{c}$ and the vector $q^b c$ have entries in
$T$. For some $h\ge1$ we have
\begin{equation}\label{eq:mvsmith}
   w\in T^m,\quad (\mathbf{c}')^{\mathsf{T}}w\equiv0\pmod {q^h}
                         \quad\Longrightarrow\quad \rho w\in R_0.
\end{equation}
Let $Z$ be the finite free target of $(\mathbf{c}')^{\mathsf T}$
over $T$. Since $Z$ is Noetherian, the increasing sequence
\[
               Z_i=\{z\in Z:q^i z\in\im (\mathbf{c}')^{\mathsf T}\}
\]
stabilizes, say $Z_n=Z_{n+1}$. Take $h=n+1$.
If $(\mathbf{c}')^{\mathsf T}w=q^{n+1}z$, then $q^nz=(\mathbf{c}')^{\mathsf T}y$ for some $y$. Thus $w-qy$
is in the kernel of $(\mathbf{c}')^{\mathsf T}$ and has the same reduction as $w$.
As $(\mathbf{c}')^{\mathsf T}$ and $\mathbf{c}^{\mathsf T}$ have the same kernel on
$T^m$, this proves \eqref{eq:mvsmith}.

Write $B_{q^h}=T/q^hT$. Let $\widehat B$ be the extension of $Q_0\otimes B_{q^h}$
by $W_0\otimes_O\widetilde{B_{q^h}}$ whose class is multiplication by
$q^bc$ modulo $q^h$. This is a finite module. There is a map
$N\to \widehat B\otimes_O\widetilde H$ given on the quotient by reduction
of $U$ modulo $q^h$. For the map on the kernel use a linear
extension from $q^{-b}T$ to $\KK$ of $v\mapsto q^b v\bmod q^h$,
tensored with the identity of $H$ and lifted to free coefficient
modules. This works by \eqref{eq:mvext} since $cU$ has all its
coefficients in $q^{-b}T$.

For a map in the reverse direction first reduce $B_{q^h}\otimes H$ to
$B_q\otimes H$ and then use the error map $\varepsilon$ in \eqref{eq:mverror}.
Its values lie in $\Gamma\otimes U$ since $g=0$ and reduction of $U$
is onto. Apply \eqref{eq:twolift} with source class given by multiplication
by $q^b c\bmod q^h$, so the matrix on the left is
$(\mathbf{c}')^{\mathsf T}\bmod q^h$. By \eqref{eq:mvsmith} each
source relation reduces into $R_0\otimes H$, and the required
vanishing follows from the component conditions defining $Y_0$.
This gives a lift $\widehat B\otimes_O\widetilde H\to N$. The composite
induces $s$ on the quotient. Its difference from the original
endomorphism factors through a sum of copies of $W_0$, so take
$B_0=\widehat B\oplus W_0$.

Conversely any endomorphism with finite-length image has $g=0$.
If $g\ne0$, choose an input on one of the two axes and a nonzero
output coefficient for its action. Using $q\pi_j^{-h}$ times that
input at the corresponding axis point gives outputs of unbounded
pole order as $h$ grows. A finite-length image in the quotient
is finite-dimensional over $\kk$ and cannot have this property.
A map through a sum of copies of $B_0$ is a pointwise limit of
maps through finite subsums. The kernel is closed by continuity.
\end{proof}

\subsection{Removing summands and bounding the number of generators}
\begin{proof}[Proof of Theorem~\ref{thm:moving}]
In $N$ take a maximal family of submodules isomorphic to
indecomposable summands of $B_0$ such that every finite subfamily
sums directly to a summand of $N$. Such a family exists by Zorn's lemma, since the condition
can be checked on finite subsets of a chain union.
The whole sum is pure, since
each finite system with constants there only involves a finite
subsum of constants. It is pure-injective. Indeed on a sum of copies
of finitely many finite modules the subgroups obtained by projecting
solution sets of finite homogeneous linear systems onto one
coordinate satisfy the descending chain condition. Such projections
commute with direct sums and give $O$-submodules on each finite
type. For any finitely solvable system the possible values of one
variable for its finite subsystems are cosets of these subgroups.
A minimal such coset lies in all the others by directedness. Fixing
a value in it preserves finite solvability, so transfinite recursion
solves the system. Applied to the equations for a retraction of
the pure inclusion, this proves splitting.

Let $N'$ be a complement, $e$ the projection onto it. By
Lemma~\ref{lem:mvker}, $1-e$ maps to zero. Compression by $e$
therefore preserves surjectivity and lifts of summable families.
The resulting map is $O$-linear with target action through $\kk$
by its definition on the quotient in \eqref{eq:mvN}. Each map
between indecomposable summands of $B_0$ factoring through $N'$
lies in the categorical radical. An isomorphism would split off
another summand, violating maximality. Products of these maps
vanish after a uniform number of factors by nilpotence of
$\rad\End_A B_0$. This works also for matrices on direct sums since
each column is finite. Factoring elements of the compressed kernel
as in Lemma~\ref{lem:mvker}, we see that if
$(\rad\End_A B_0)^{h_0}=0$ then a product of $h_0+1$ such elements
contains $h_0$ successive radical matrices and hence vanishes.

For the dimension estimate let $\kappa=\dim_{\kk} H_0$ be infinite.
The coefficient space $U$ has dimension $\kappa$ because only seven
poles are used and the polynomial degree is bounded. The kernel
of \eqref{eq:mvN} may involve more than $\kappa$ copies of $W_0$.
Write this kernel as $W_0^{(I)}$. Lift a generating set of
the quotient to $X\subseteq N$ with $|X|\le\kappa$. For each
finite $F\subseteq X$, the intersection of $\langle F\rangle_A$
with the kernel is finitely generated since $A$ is right Noetherian.
Its support in $I$ is finite. The union $J$ of these supports has
size at most $\kappa$ and contains the support of
$\langle X\rangle_A\cap W_0^{(I)}$. Consequently
\[
      N=N_1\oplus W_0^{(I\setminus J)},\qquad
      N_1=\langle X\rangle_A+W_0^{(J)}.
\]
Indeed the two terms span $N$, and an element in their intersection
has support both inside and outside $J$, hence vanishes.
Thus $\gen N_1\le\kappa$. If $e_0$ projects
onto the second summand then $e_0$ factors through a sum of copies of
$B_0$ since $W_0$ is a summand of $B_0$. Hence $ee_0e$ lies in the
nilpotent compressed kernel. Thus $e(1-e_0)e$ is invertible on $N'$,
exhibiting $N'$
as a summand of $N_1$. For the lower bound the projection $e$
acts as the identity on $Q_0\otimes qU_{d_\infty-a}$, which includes
$Q_0\otimes qH$. Its image on the quotient annihilated by $\mathfrak{M}$
has dimension at least $\kappa$. The algebra acting there is
finite-dimensional over $\kk$, so fewer generators cannot suffice.

More generally, let $f$ be any endomorphism of $N'$ and extend it
by zero to $N$. Let $Y_f$ be its image on the quotient in
\eqref{eq:mvN}. Write its invariant as $\sum_i \delta_i\otimes \sigma_i$
for a basis $(\delta_i)$ of $D$. Evaluating on $Q_0\otimes qH$ gives
the action of $\sum_i(q\delta_i)\otimes \sigma_i$ on the two copies of $H_0$.
The $q\delta_i$ are independent in $\Gamma\otimes \kk[t]_{\le a}$. Evaluations
on a basis of $Q_0$ separate this finite-dimensional space of
operators. Hence each $\sigma_i(v)$ is recovered by a fixed linear map
from a finite tuple of vectors in $Y_f$, obtained by evaluating on
the basis vectors tensored with $q(v,0)$. If $\sigma_i$ has infinite
rank $\nu$, then $\dim_{\kk} Y_f\ge\nu$. Since $Y_f$ is a quotient of
$fN'$ over $A/\mathfrak{M} A$, this gives the required lower bound.
Indeed $Y_f$ is generated by the images of any generating set of
$fN'$, and each image generates a finite-dimensional subspace under
the action of $A/\mathfrak M A$.

Finally choose the coefficient bases by disjoint union for direct
sums of triples. In the notation of this section put
$\kappa_j=\dim_{\kk} H_j$. The generator upper bound is applied to each presentation
separately, with $\kappa_j$ in place of the dimension of the sum.
The rank bound on the corresponding coordinate projection supplies
the reverse inequality. The spaces $U$ and the modules in \eqref{eq:mvN}
then form direct sums, and the formula on $qU_{d_\infty-a}$ recovers the
coordinate projections. The discarded summands together factor
through a sum of copies of the same $B_0$. No indecomposable
summand of $B_0$ can split off the sum of the chosen complements.
A split inclusion from such a finite module would land in a finite
subsum and split in some component by locality of its endomorphism
ring. The same compression and uniform radical bound thus apply.
Both extension by zero and compression are continuous since
each test on a finite set uses only a finite set of inputs. The compressed map on a sum agrees on each
diagonal corner with the map already constructed for that summand,
by the formula on $qU_{d_\infty-a}$. More generally, for any
nonempty set of indices the associated projection is the pointwise
sum of its coordinate projections. Continuity identifies its image.
Extend a summable family on the smaller target by zero, lift it on
the full sum and compress. This gives summable lifts on that corner
and preserves the same bound on the nilpotence index.
Restoring $O_{\kp}$ and $\kp$ for the chosen stage, and $A'$ for its algebra, proves the theorem.
\end{proof}

\section{A countable-dimensional example over any field}\label{sec:small}

We now prove Theorem~\ref{thm:small}. Sections~\ref{sec:small}--\ref{sec:inject}
use only a field $\LL$. Two properties of the free objects will
do different jobs. Compatible solutions of a delayed equation
supply finite exchange. Injectivity after inserting a letter will
obstruct countable exchange and control matrix corners. The latter
property requires uniform bounds as new operations are added.

The construction in \cite[Sections~3--6]{FE} uses a partial operator
for each choice of certain scalars. This affords a countability bound
over a countable field. Over an uncountable field we must allow all
scalar choices while using only countably many independent operators.
In particular, extension of scalars from a countable field would
require a new argument for the endomorphisms that appear after extension.

The aim is to arrange, for each endomorphism $a$ with $a^2\ne a$,
an operator $\tau$ satisfying
\[
                  \tau\big(a+(a^2-a)\tau\big)=(1-a)\tau-1.
\]
This makes $a+\tau(a^2-a)$ the required idempotent. At a finite
stage we know $a$ only on part of a filtered space. We choose $\tau$
there and impose the identity later, when $\tau$ is defined on the
image of the expression in parentheses.

We describe the two changes needed in the proof of \cite{FE}.
First, we impose the relations for a family of operators at once.
The leading parts of these relations may be linearly dependent.
We must arrange that the lower parts obey the same dependencies.
Second, to rule out a countable splitting we need a free object to
embed in another one by appending a suitable initial letter to a given
vector. The argument of \cite[Lemma~5.2]{FE} counts forbidden words.
Here the relations involve subspaces of words. We instead bound how
many of the initial letters a linear functional can detect at a given
degree, for a suitable spanning set of functionals.

\subsection{Families of partial operations}\label{subsec:operations}

We use the conventions of \cite[Section~3]{FE} with the following
changes. We allow $2^d$ initial letters in degree $d$, impose
$b_t+2\le f_t$ in place of $b_t<f_t$ and start the one-dimensional
test object $E_j$ at $\operatorname{lev}(j)=\min\{d\ge1:j\le2^d\}$
instead of the level $\max(1,j)$ in \cite[Section~5.3]{FE}. We write
$V$ for the final direct sum
called $M$ in \cite[Section~6]{FE}.

Our objects are
exhaustively filtered $\LL$-spaces $0=W_0\subseteq W_1\subseteq\cdots$
with specified linear operations. A morphism is
a filtration-preserving linear map commuting with the operations on
their domains. At each finite stage $r$ let $\Cat^{(r)}$ denote the
category with the operations introduced so far. For each $n\ge1$
we construct in $\Cat^{(r)}$ a free object $C_n^{(r)}$ with generator
$x_n$ in level $n$. We suppress the superscript when the stage is
clear. Thus
\begin{equation}\label{eq:smallfree}
 \Hom_{\Cat}(C_n,W)\simeq W_n,\qquad u\longmapsto u(x_n)
\end{equation}
in the current category $\Cat$. Write $u_{n,v}$ for the morphism
corresponding to $v$. Two consequences of uniqueness will be used
throughout. For a morphism $g:W\to W'$ one has
\[
       g u_{n,v}=u_{n,g(v)},\qquad u_{n,x_n}=1_{C_n}.
\]
Both equalities follow by evaluation at $x_n$. If the source belongs
to an earlier stage, these formulas apply after forgetting the later
operations. In particular evaluation at a later stage restricts to
the earlier evaluation on the old free object.

We take the degree of a nonzero vector to be its least
filtration level and assign degree $-\infty$ to $0$. Write $\wt v$ for the degree of $v$.
We choose splittings of the filtration
and denote the degree $e$ piece of $C_n$ by $C_{n,e}$. It is zero
for $e<n$ and finite-dimensional at each finite stage.
We write $(C_n)_e$ for the sum through degree $e$ and $[v]_e$
for the component of $v$ in $C_{n,e}$.

A natural operation $\alpha:W_\ell\to W$ corresponds to $a=\alpha x_\ell\in C_\ell$
by $\alpha v=u_{\ell,v}(a)$. In particular $\alpha(W_b)\subseteq W_f$ on every
object if and only if $\wt(\alpha x_b)\le f$, for $b\le \ell$. Restriction
to $W_b$ is represented by $\pi_{\ell b}a$, where $\pi_{\ell b}:C_\ell\to C_b$
sends $x_\ell$ to $x_b$. We write operations in a word from left to
right in order of application. In formulas for products of operators
we use composition, with the rightmost acting first.

At stage zero take the \emph{initial letters} $\zeta_i$ for $i\ge1$ carrying $W_d$ into
$W_{d+1}$ and annihilating $W_d$ for $i>2^d$. Put $\zeta_0=1-\sum_{i\ge1}\zeta_i$.
Take $C_n^{(0)}$ to have as basis all words starting at $x_n$,
including the empty word of degree $n$. From degree $d$ one may
append any of the $2^d$ letters $\zeta_1,\ldots,\zeta_{2^d}$,
raising the degree by one. All other positive letters act by zero
there. The words of degree at most $e$ span the $e$th level and
form a finite set. Given $v\in W_n$, evaluate each word on $v$
in the order in which its letters were appended. Induction on the
word places its value in the prescribed level, so the excluded
letters annihilate that value as well. This gives a morphism,
unique since the empty word generates. It also commutes with
$\zeta_0$, whose defining sum is finite on each level.

We number the steps from zero. At an active step $t$ we add a
node indexed by $t$, of height $b_t\ge1$, with a nonempty
parameter set $\Lambda_t$. An idle step leaves the category,
columns and operations unchanged. Statements about adding a node
refer to active steps. The indices $b_t$ and $f_t$
give the source and target levels of the new operations, while
$\ell_t$ is the source level of the operation to be refined. If $b_t>1$,
the node $t$ has a parent $a$ of height $b_t-1$ already constructed, and a map
$\Lambda_t\to\Lambda_a$. For an ancestor $h$, write $\lambda|_h$
for the image of $\lambda\in\Lambda_t$ under successive restrictions.
If $g$ is a function on $\Lambda_h$, its pullback $g|_t$ is given by
$(g|_t)(\lambda)=g(\lambda|_h)$. We also use $|_t$ for the pullback
of a space of functions. For each $\lambda\in\Lambda_t$ choose in
the preceding category a natural operation
$\alpha_t=\alpha_t(\lambda):W_{\ell_t}\to W$, represented by
$a_t=\alpha_t x_{\ell_t}$.
The integers $f_t,\ell_t$ and the degree $d_t$ of
$(\alpha_t^2-\alpha_t)x_{f_t}$ are fixed throughout the family
and satisfy
\begin{align*}
 b_t+2&\le f_t\le \ell_t,\quad
 \wt(\alpha_t x_{b_t})<f_t,\quad \wt(\alpha_t x_{f_t})\le \ell_t,\\
 p_t&=\alpha_t^2-\alpha_t\ \text{on } W_{f_t},\qquad
 \wt(p_t x_{f_t})=d_t\ge f_t.
\end{align*}
If there is a parent $a$, require $f_t>\max(\ell_a,d_a)$ and
$\alpha_t|_{W_{\ell_a}}=\alpha_a$. In the degree $d_t$ part of $p_t x_{f_t}$ one
fixed coordinate $c_t(\lambda)$ must be nonzero for all $\lambda$.
Divide this part by $c_t$ and call the result $p_t^+$. The span
$B_t\subseteq \LL^{\Lambda_t}$ of the coordinate functions of $p_t^+$
contains $1$.

Choose a finite-dimensional space $V_t\subseteq \LL^{\Lambda_t}$
as specified below. The new letters form the space $V_t^*$, acting
linearly in the letter by maps $W_{b_t}\to W_{f_t}$. The evaluations
$\varepsilon_\lambda\in V_t^*$ span this space. Denote their actions
by $\tau_t(\lambda)$ and require that $\tau_t$ extend the parent's action.
On $W_{b_t}$ put
\[
  q_t=\alpha_t+p_t\tau_t,\qquad \rho_t=(1-\alpha_t)\tau_t-1.
\]
Then $q_t$ takes values in $W_{d_t}$ and $\rho_t$ in $W_{\ell_t}$.
If $t$ has an ancestor $h$ with $d_h=b_t$, call $h$ its
\emph{predecessor} and impose, pointwise,
\begin{equation}\label{eq:smalldelay}
 \tau_t(\lambda)q_h(\lambda|_h)=\rho_h(\lambda|_h)
      \qquad\text{on }W_{b_h}.
\end{equation}
The degrees $d_t$ strictly increase along a branch, so this predecessor
is unique when it exists. It precedes the parent strictly since
$f_h\ge b_h+2$. Direct sums, with filtrations taken level by level,
respect the requirements by naturality of the old operations.

Table~\ref{tab:node} summarizes the notation at a fixed parameter.

\begin{table}[!htb]
\caption{Notation for the construction at node $t$}\label{tab:node}
\centering
\small
\renewcommand{\arraystretch}{1.16}
\begin{tabular}{@{}lll@{}}
\hline
Symbol & Meaning & Definition\\
\hline
$C_n^{(t)},x_n$ & Free object before step $t$ and its generator & \eqref{eq:smallfree}\\
$(C_n)_e,C_{n,e},[v]_e$ & Level, homogeneous piece and component & Sec.~\ref{subsec:operations}\\
$\Lambda_t,\lambda|_h,g|_t$ & Parameters, restriction and pullback & Sec.~\ref{subsec:operations}\\
$b_t,f_t,\ell_t$ & Levels for $\tau_t$ and $\alpha_t$ & Sec.~\ref{subsec:operations}\\
$\alpha_t:W_{\ell_t}\to W$ & Operation represented by $a_t$ & Sec.~\ref{subsec:operations}\\
$p_t,d_t$ & Defect $\alpha_t^2-\alpha_t$ and degree of $p_t x_{f_t}$ & Sec.~\ref{subsec:operations}\\
$c_t,p_t^+,B_t$ & Pivot, normalized top part and coordinate span & Sec.~\ref{subsec:operations}\\
$V_t,\varepsilon_\lambda$ & Coefficient space and evaluation at $\lambda$ & Sec.~\ref{subsec:operations}\\
$\tau_t:W_{b_t}\to W_{f_t}$ & New operation attached to $\varepsilon_\lambda$ & Sec.~\ref{subsec:operations}\\
$q_h,\rho_h$ & Input and output prescribed for $\tau_t$ & \eqref{eq:smalldelay}\\
$\bar q_{h,n},I_n(\lambda)$ & Normalized graded map and its image & Sec.~\ref{subsec:freefamily}\\
$R_{n,t},L_{n,t}$ & Space of relations and quotient & \eqref{eq:smallrel}\\
$\bar q_h^{(s)}$ & Normalized reading on the full level & Sec.~\ref{subsec:testing}\\
$V,(V)_n$ & Direct sum of the unions and its level $n$ & Sec.~\ref{subsec:testing}\\
$E_j,\operatorname{lev}(j)$ & One-dimensional test and its first level & Sec.~\ref{subsec:testing}\\
\hline
\end{tabular}
\end{table}

\subsection{The free objects after adding one family}\label{subsec:freefamily}

The operation $q_h$ carries levels below $b_h$ to levels below $d_h$, since it
agrees there with the parent operation $q_a$ if $b_h>1$.
Denote the normalized map on graded pieces by
\[
 \bar q_{h,n}:C_{n,b_h}\longrightarrow C_{n,d_h},\qquad
 v\longmapsto c_h^{-1}[q_h v]_{d_h},
\]
where $\lambda$ is understood. This notation applies at every
stage where $h$ is present.

When introducing $t$, write $b=b_t$, $f=f_t$ and use $C_n$
without a superscript for $C_n^{(t)}$. Set
$U_{n,t}=C_{n,b_t}^{(t)}$, abbreviated to $U_n$ at this step,
and put $I_n(\lambda)=\im\bar q_{h,n}(\lambda|_h)$ if there is a
predecessor $h$, and $I_n(\lambda)=0$ otherwise. Define
\begin{align}
 R_{n,t}&=\sum_{\lambda\in\Lambda_t}
                     I_n(\lambda)\otimes \LL\varepsilon_\lambda,
 & L_{n,t}&=(U_n\otimes V_t^*)/R_{n,t},\label{eq:smallrel}\\
 C_n^{(t+1)}&=C_n^{(t)}\oplus(L_{n,t}\otimes C_f^{(t)}).
 \label{eq:smallcut}
\end{align}
The last display is a direct sum in the preceding category.
Its degree $e$ piece is
\[
       C_{n,e}^{(t+1)}=C_{n,e}^{(t)}\oplus(L_{n,t}\otimes C_{f,e}^{(t)}).
\]
Indeed, tensoring the inclusion $C_{f,e}\subseteq C_f$ with
$L_{n,t}$ preserves injectivity. If $\operatorname{pr}^{\mathrm{deg}}_{m,e}$ denotes the old
degree projection, the new one is
$\operatorname{pr}^{\mathrm{deg}}_{n,e}\oplus(1_{L_{n,t}}\otimes\operatorname{pr}^{\mathrm{deg}}_{f,e})$.
These projections separate the displayed pieces, which exhaust the
sum since every tensor is a finite sum of pure tensors. This uses
the quotient $L_{n,t}$ itself and requires no independence of the
evaluation letters. All levels through $b$ are unchanged since $f>b$.
The old homogeneous bases extend at each step. To realize all the
inclusions in a fixed space, reserve a countable set of coordinates
for each pair $(n,r)$ of a starting level and a stage. Use the first
block for the initial words. At each enlargement embed the new
tensor summand in the next block for $n$, keeping the old vectors
fixed. The blocks for different columns are disjoint, so the
entire family of column spaces is independent. Within a column
the fresh block is disjoint from the sum of all earlier blocks.
This is possible since $L_{n,t}$ is finite-dimensional and
$C_f$ has a countable basis. We take the union of the embedded
spaces, omitting all unused coordinates.

Here is how to pass the construction to this span. Choose a linear
retraction from the ambient space onto the span. To restrict an
old map, include its input in the ambient space and apply the
retraction to its output. On the prescribed domain the output
already belongs to the span, so the choice of retraction is
immaterial. The identifications of the old pieces carry the
images $I_n(\lambda)$ to the corresponding images in the span.
Tensoring the identification of $U_n$ with the identity of $V_t^*$
therefore identifies $R_{n,t}$ and induces an isomorphism on
$L_{n,t}$. In particular we may transport a projection onto
$R_{n,t}$ by conjugation. More explicitly, if $j$ identifies
the new copy of $U_n$ in the span with the original one, put
$j_1=j\otimes 1_{V_t^*}$. For a projection $\eta$ onto $R_{n,t}$
and a correction $\gamma$ with values in the old column, use
$j_1^{-1}\eta j_1$ and $k^{-1}\gamma j_1$, where $k$ is the corresponding
identification of the old column. Their composite is
$k^{-1}\gamma\eta j_1$. Thus the projection and the correction can
be transported before any evaluation map is chosen.

\begin{lemma}\label{lem:smallfree}
For any $V_t$ containing a prescribed finite list of functions,
$C_n^{(t+1)}$ admits the structure of a new free object, with
\[
 \bar q_{t,n}(\lambda)v=[v\otimes\varepsilon_\lambda]\otimes p_t^+(\lambda),
 \qquad \ker \bar q_{t,n}(\lambda)=I_n(\lambda).
\]
The kernel formula holds at every subsequent stage, recomputing
the image defining $I_n$ at that stage.
\end{lemma}
\begin{proof}
We proceed by induction. If there is a parent $a$, include the
pullbacks of a basis of $V_a$ to give the prescribed action $\tau_{<}$
on levels below $b$. At a root take $\tau_{<}=0$. For $n\le b$
choose projections of $U_n$ with
kernel $I_n(\lambda)$ pointwise and include all their matrix entries
as functions of $\lambda$. For any family of maps $\gamma_\lambda$
between fixed finite-dimensional spaces $U,Z$, including its entries
gives a linear map
\[
 U\otimes V_t^*\longrightarrow Z,\qquad
            v\otimes\varepsilon_\lambda\longmapsto \gamma_\lambda v.
\]
Indeed each entry is in $V_t$, so it can be evaluated on any
$\xi\in V_t^*$. No independence of the listed functions is needed.
For the projections this map factors through $L_{n,t}$. Thus
$v\mapsto[v\otimes\varepsilon_\lambda]$ has kernel exactly
$I_n(\lambda)$.

Suppose $h$ is the predecessor. Fix $\lambda$ temporarily. Let
$\sigma$ project onto the levels below $b$ on $(C_n)_b$ and define
on $(C_n)_{b_h}$ the map
\[
 \delta(v)=(1-\alpha_h)\tau_h v-v-\tau_{<}\sigma q_h v.
\]
It vanishes below $b_h$. Indeed if $b_h>1$, let $j$ be the parent of
$h$ and use the relation at the ancestor of $t$ of height $d_j<b$.
The resulting map in degree $b_h$ annihilates $\ker \bar q_{h,n}$. To see this
when $h$ itself has predecessor $g$, it suffices by induction to test
$v=q_g u$, since the degree-$b_h$ components of such vectors span that kernel.
Writing $\alpha=\alpha_h$, $p=p_h$, $z=\tau_h u=\tau_g u$, we have
\[
 v=\alpha u+pz,\qquad \tau_h v=(1-\alpha)z-u.
\]
Here $z$ is in level $f_g$, $\alpha z$ in level $\ell_g<f_h$
and $v$ in level $b_h$. Apply $\alpha$ first to the known value
of $\tau_h v$. This gives
\[
 \alpha\tau_h v=\alpha z-\alpha^2 z-\alpha u=-v,\qquad
 p\tau_h v=(\alpha-1)\alpha\tau_h v=(1-\alpha)v.
\]
Both applications are defined since $\tau_h v$ lies in level
$f_h$ and $\alpha\tau_h v=-v$ lies in level $b_h$. Hence
$q_h v=v$ and $(1-\alpha)\tau_h v-v=\tau_h v$.
Now $\sigma q_h v=v$ and $\tau_{<}v=\tau_h v$, proving the assertion.

If $a$ is the parent of $t$, then $\ell_h<f_a$. Hence we can choose
$\gamma_\lambda:U_n\to (C_n)_{f_a}$ satisfying
\[
 \gamma_\lambda\bar q_{h,n}v=c_h^{-1}\delta(v)
            \qquad (v\in C_{n,b_h}).
\]
Indeed, the kernel calculation defines this map on $I_n(\lambda)$,
and we extend it linearly to $U_n$. Take $\gamma_\lambda=0$ if there
is no predecessor. Add the entries of these maps to the list for
all $n\le b$. This is a finite union of finite lists, and $U_n=0$
for $n>b$. A single $V_t$ therefore works for every $n$. Write
$\gamma$ for the induced map on $U_n\otimes V_t^*$.
Choose a projection $\eta$ onto $R_{n,t}$. On degree $b$ define
\[
         \tau_t(\lambda)v=\gamma\eta(v\otimes\varepsilon_\lambda)
              +[v\otimes\varepsilon_\lambda]\otimes x_f.
\]
If $h$ exists, take $v\in C_{n,b_h}$ and write $q_hv=y+c_h\bar q_{h,n}v$, where
$y=\sigma q_hv$. On the second term the tensor class vanishes and
$\eta$ fixes the relation. Hence
\[
 \tau_t q_hv=\tau_{<} y+c_h\gamma_\lambda\bar q_{h,n}v
             =\tau_{<}y+\delta(v)=(1-\alpha_h)\tau_hv-v.
\]
Together with the equation below $b_h$ this gives
\eqref{eq:smalldelay}. The correction term has degree at most $f_a$
when present, so its image by $p_t$ lies in level $d_a<f$ since
$p_t=p_a$ there. The contribution of $\alpha_t v$ is also below $f$.
On the tensor term $p_t$ acts in the second factor by naturality
in the preceding category. Taking degree $d_t$ and dividing by $c_t$
gives the displayed formula for $\bar q_{t,n}$. Since $p_t^+\ne0$,
tensoring with $p_t^+$ is injective, giving the kernel formula.

The old partial actions on the union can be defined
before computing its endomorphism ring. Extend an earlier action
linearly off its prescribed level in each summand at its introduction.
If the resulting maps are $\widetilde\tau_n$, use
\[
             \widetilde\tau_n\oplus(1_{L_{n,s}}\otimes \widetilde\tau_{f_s})
\]
at the next step $s$. The maps agree on the old summands. On the
prescribed level the tensor inputs have second factor in that
same level, so induction gives independence of the extensions
there. Take the union and restrict to that level.

At each later step $s$, fix $l\in L_{n,s}$. The map
$w\mapsto l\otimes w$ from the preceding $C_{f_s}$ to the enlarged
object is a morphism for all preceding operations. By uniqueness,
\[
           u_{f_s,l\otimes x_{f_s}}(w)=l\otimes w
           \qquad(w\in C_{f_s}).
\]
This identity holds before projection, even for $l=0$. Since the map
respects the grading, any earlier $\bar q_{i,n}$ acts in the splitting
\eqref{eq:smallcut} as
\begin{equation}\label{eq:smallold}
              \bar q_{i,n}\oplus(1_{L_{n,s}}\otimes \bar q_{i,f_s}),
\end{equation}
with the same splitting in the common degree of two consecutive maps.
Apply this formula to both maps. Exactness at the middle term persists
because tensoring over a field and taking direct sums preserve exactness.
For a node without a predecessor take the first map to be zero.
This proves the assertion simultaneously for all starting levels.

For universality let $\phi:C_n\to W$ be the old evaluation at a
specified vector of $W_n$ in a new object. The linear map
$\theta(v\otimes\varepsilon_\lambda)=\tau_t(\lambda)\phi(v)$ satisfies
$\theta=\phi\gamma$ on $R_{n,t}$. Indeed, evaluate on
$c_h \bar q_{h,n} v\otimes\varepsilon_\lambda$ and apply
\eqref{eq:smalldelay} to $\phi(v)$, subtracting the contribution from
$\sigma q_h v$. Since $\im\eta=R_{n,t}$, we have
\[
            \theta-\phi\gamma\eta=\theta(1-\eta).
\]
The right-hand side takes values in $W_f$ and vanishes on $R_{n,t}$.
Write $\beta:L_{n,t}\to W_f$ for the induced map. The required extension
agrees with $\phi$ on $C_n$ and sends
\[
              w\otimes z\longmapsto u_{f,\beta(w)}(z).
\]
The old universal property makes $w\mapsto u_{f,\beta(w)}$ linear by
uniqueness. The extension respects the parent on the lower levels
and commutes with each new letter on $U_n$ by the formula for $\beta$.
Conversely, commutation forces its values on $[v\otimes
\varepsilon_\lambda]\otimes x_f$. These classes span $L_{n,t}$
in the first factor, so old freeness on each copy of $C_f$
gives uniqueness.
\end{proof}

The generator $x_n$ still generates the enlarged object under
linear combinations and defined operations. Indeed the old summand
is already generated. Subtracting the old correction from
$\tau_t(\lambda)v$ gives $[v\otimes\varepsilon_\lambda]\otimes x_f$.
The classes span $L_{n,t}$, so we obtain $l\otimes x_f$ for every
$l\in L_{n,t}$. Applying the old operations in this copy of $C_f$
gives $l\otimes w$ for every $w\in C_f$. Linear combinations are
allowed before each domain test.

\subsection{Testing evaluation at the introduction of a node}\label{subsec:testing}

There is a useful local converse to the extension calculation.
It separates the construction of the operators on the span from
the proof that evaluation maps exist. Consider a candidate sequence
with the initial words, graded splittings and extensions
\eqref{eq:smallcut} above. Assume the displayed formula for the
new letters on $U_n$, the inherited action below $b$, the kernel
formula for the evaluation letters and the stated bounds and
linearity in $V_t^*$. In a candidate sequence $\bar q_{h,n}$
denotes the supplied graded map defining $I_n(\lambda)$. Its
agreement with the normalized reading of $q_h$ will be specified
separately. At every later enlargement
each old letter acts on both summands, on the second by acting on
the last factor. Use $x_f$ in the formula for the new letters.
We do not assume the universal property or \eqref{eq:smalldelay}
on the union.

Write $V=\bigoplus_{i\ge1}\bigcup_r C_i^{(r)}$, filtered by degree,
and use $(V)_n$ for its $n$th level. Thus $V_t$ is a space of
coefficient functions, whereas $(V)_t$ is a filtration level.
Let $\mathcal E_t$ assert that each $z\in (V)_n$ occurs as the value
of $x_n$ under a morphism $C_n^{(t)}\to V$ for the operations
strictly before $t$, for every $n\ge1$. Such a morphism is unique
by generation. Write it as $u_{n,z}$ at this stage. When
$z\in C_i^{(t)}$, its image lies in that column, since each old
operation preserves it on its domain.

\begin{proposition}\label{prop:birth}
Assume $\mathcal E_t$. If $t$ has no predecessor, then
$\mathcal E_{t+1}$ holds. Otherwise let $h$ be its predecessor.
For $\lambda\in\Lambda_t$ and $v\in C_{n,b_h}^{(t)}$ put
\[
  x=\bar q_{h,n}(\lambda|_h)v,\qquad
  y=\gamma\eta(x\otimes\varepsilon_\lambda).
\]
Then $\mathcal E_{t+1}$ holds if and only if
\begin{equation}\label{eq:birth}
          u_{n,z}(y)=\tau_t(\lambda)u_{n,z}(x)
\end{equation}
for every $\lambda$, $1\le i\le e\le n\le b$, and basis vectors
$v\in C_{n,b_h}^{(t)}$ and $z\in C_{i,e}^{(t)}$. For each fixed
parameter this is a finite list. Both evaluations use stage $t$
alone. Only the last application of $\tau_t(\lambda)$ uses the
new action.

There is an equivalent test using only old actions. For this
parameter write $s_n(v)=x$ and $r_n(v)=y$, and put
$x^{(z)}=u_{n,z}(x)$ and $y^{(z)}=u_{n,z}(y)$. It suffices, and is necessary,
that some $w\in C_{i,b_h}^{(t)}$ satisfy
\begin{equation}\label{eq:prior}
 x^{(z)}-s_i(w)\in(C_i^{(t)})_{b-1},\qquad
 y^{(z)}-r_i(w)=\tau_{<}\bigl(x^{(z)}-s_i(w)\bigr).
\end{equation}
\end{proposition}

\begin{proof}
Since $x\in I_n(\lambda)$, its tensor class vanishes and
$\tau_t(\lambda)x=y$ lies in the old column.
Restricting an evaluation at stage $t+1$ gives
\eqref{eq:birth} by uniqueness at stage $t$.

In the old target column put $[x^{(z)}]_{<b}=x^{(z)}-[x^{(z)}]_b$.
Since $y^{(z)}$ and $\tau_{<}[x^{(z)}]_{<b}$ are old, \eqref{eq:birth}
forces $\bigl[[x^{(z)}]_b\otimes\varepsilon_\lambda\bigr]\otimes x_f=0$. The vector
$x_f$ is nonzero. The kernel formula for the evaluation letter
therefore gives $[x^{(z)}]_b\in I_i(\lambda)$. Write $[x^{(z)}]_b=s_i(w)$.
The old component of \eqref{eq:birth} is now exactly the second
equality in \eqref{eq:prior}. Conversely, applying the new action
to the two parts in \eqref{eq:prior} gives \eqref{eq:birth}.

For sufficiency, fix $n$ and $\lambda$. Equation~\eqref{eq:birth} is linear in $v$
and in $z$ separately, since uniqueness makes evaluation linear
in the generator value. Thus it holds on the indicated pieces.
For fixed $v$ the admissible values of $z$ satisfying the equation
form a subspace of $(V)_n$. No new vectors of level $n\le b$ appear
at the current enlargement, since $f>b$. At a subsequent step
$r>t$ the additional vectors of level $n$ are spanned by
$w\otimes z$ in the copies of $C_{f_r}^{(r)}$, with $z$ in
level $n$. The evaluation at $z$ stays in that column, by
generation. The map $z'\mapsto w\otimes z'$ commutes both with
the letters before $t$ and with $\tau_t(\lambda)$ on their
domains. Composing with this map gives the evaluation at
$w\otimes z$ by uniqueness. Hence \eqref{eq:birth} passes to
every new copy. Induction and linearity give it on all of $(V)_n$.

For $\phi=u_{n,z}$ the equation says precisely that
$\theta-\phi\gamma\eta$ vanishes on the generators of $R_{n,t}$
in \eqref{eq:smallrel}, with $\theta$ as in the preceding proof.
This is automatic if there is no predecessor or $n>b$.
The induced map into $(V)_f$ therefore supplies the values on
$L_{n,t}\otimes C_f$ by $\mathcal E_t$ at $f$. The old evaluation
already commutes with the inherited action below $b$. This proves
$\mathcal E_{t+1}$.
\end{proof}

The next criterion avoids testing pairs of vectors. It also checks
the delayed equation. Fix the predecessor $h$ and a parameter
$\lambda$ at $t$. Read the recorded vector
$a_h=\alpha_h x_{\ell_h}$ at $\lambda|_h$ in the old columns,
so that $\alpha_h z=u_{\ell_h,z}(a_h)$. Retain the bounds
$f_h\le\ell_h$ and $\wt(\alpha_h x_{f_h})\le\ell_h$.
On level $b_h$ of a candidate column, we use the same expressions
as in Section~\ref{subsec:operations},
\[
 q_h=\alpha_h+(\alpha_h^2-\alpha_h)\tau_h,\qquad
 \rho_h=(1-\alpha_h)\tau_h-1,
\]
with $\alpha_h$ read by evaluation at the current stage. These
expressions are defined as soon as $\mathcal E_t$ holds with the
stated bounds. The delayed equation and agreement of the supplied
graded map with the normalized component of $q_h$ are separate
conditions.
Use $s_i,r_i$ from Proposition~\ref{prop:birth} and let $\pi_i$
be projection onto degree $b_h$ in $C_i^{(t)}$.

\begin{corollary}\label{cor:oldtests}
Assume $\mathcal E_t$. Suppose that for each $\lambda$ there
is a common $c\ne0$ such that, for every basis vector
$z\in C_{i,e}^{(t)}$ with $1\le i\le e\le b_h$,
\begin{equation}\label{eq:residual}
 \varsigma_i(z):=q_h z-c\,s_i(\pi_i z)\in(C_i^{(t)})_{b-1},\qquad
 \rho_h z-c\,r_i(\pi_i z)=\tau_{<}\varsigma_i(z).
\end{equation}
Then $\mathcal E_{t+1}$ holds, and $\tau_t(\lambda)q_h=\rho_h$
on level $b_h$ in every old column. In \eqref{eq:prior} one
may take $w=\pi_i u_{n,z}(v)$.
\end{corollary}

\begin{proof}
For any morphism $g$ between old columns, uniqueness at stage $t$
gives $g u_{\ell_h,z}=u_{\ell_h,g(z)}$. In particular, applying
this identity to evaluation from $C_{f_h}^{(t)}$ shows that
$\alpha_h$ takes level $f_h$ into level $\ell_h$. Thus both
applications in $\alpha_h^2\tau_h$ are defined. The same identity
shows that $q_h$ and $\rho_h$ commute with $g$ on level $b_h$.
Both are linear there, since evaluation is linear in the generator
value. The two conditions in \eqref{eq:residual} express membership
of a pair in the graph of the inherited action on level $b-1$.
This graph is a subspace, so the conditions hold throughout level
$b_h$. Since $\tau_t(\lambda)s_i=r_i$, applying $\tau_t(\lambda)$
to the decomposition of $q_h z$ gives $\rho_h z$.

Now let $g=u_{n,z}$ be a test in Proposition~\ref{prop:birth}.
Put $w=\pi_i g(v)$. Subtract the image under $g$ of the
decomposition at $v$ from the decomposition at $g(v)$. This gives
\[
 \begin{aligned}
 c\bigl(x^{(z)}-s_i(w)\bigr)&=\varsigma_i(g(v))-g(\varsigma_n(v)),\\
 c\bigl(y^{(z)}-r_i(w)\bigr)&=\tau_{<}\bigl(\varsigma_i(g(v))-g(\varsigma_n(v))\bigr),
 \end{aligned}
\]
since $g$ respects the inherited action on level $b-1$.
Division by $c$ proves \eqref{eq:prior}. The proposition gives
$\mathcal E_{t+1}$.
\end{proof}

The vector $w$ is uniquely specified by requiring $g(v)-w$ to lie
below degree $b_h$. This is a choice of witness in \eqref{eq:prior},
where only $s_i(w)$ and $r_i(w)$ occur. The maps
$\bar g(v)=\pi_i g(v)$ on degree $b_h$ satisfy
$\overline{k g}=\bar k\,\bar g$ for composable old morphisms,
since $k$ preserves the lower levels. No commutation of a degree
projection with $g$ is needed.

There is a further reduction when one checks a sequence in order.
At every node $s$ take $a_s$ in $C_{\ell_s}^{(s)}$ and retain the
bounds on $b_s,f_s,\ell_s,d_s$ above. In particular assume
$\wt(u_{\ell_s,x_{f_s}}(a_s))\le\ell_s$ at insertion. Require
restriction to the parent $j$ only at its generator, namely
$u_{\ell_s,x_{\ell_j}}(a_s)=a_j$, with the indicated parameters.

\begin{corollary}\label{cor:peak}
Under these hypotheses it suffices to check \eqref{eq:residual}
at each insertion with a predecessor $h$ only for $e=b_h$,
for every $1\le i\le b_h$ and each parameter. Then $\mathcal E_t$
holds for all $t$ and the delayed equations hold
on the old columns at every insertion.
\end{corollary}

\begin{proof}
Induct on $t$, starting with word evaluation. If there is no
predecessor, apply Proposition~\ref{prop:birth}. Otherwise it
remains to recover \eqref{eq:residual} below $b_h$. For $b_h=1$
there is nothing to check. Let $j$ be the parent of $h$ and
restrict the parameter of $t$ along the branch throughout.
Since $b_j=b_h-1$, we have
\[
 b_h<d_j<f_h\le d_h=b_t.
\]
There is a unique node $s$ strictly between $h$ and $t$ on this
branch with $b_s=d_j$. Its predecessor is $j$. Write $q_u,\rho_u$
for the two expressions formed from the data at $u$.
At the insertion of $s$ the induction hypothesis gave
\[
 q_j x_{b_j}\in (C_{b_j}^{(s)})_{b_s},\qquad
 \tau_s q_j x_{b_j}=\rho_j x_{b_j}.
\]
These values persist at stage $t$ by uniqueness on restriction.
On level $b_j$ one has $q_h=q_j$ and $\rho_h=\rho_j$. Indeed, the
generator equality for the coefficients extends to level $\ell_j$
by old evaluation. Also $\tau_h=\tau_j$ on level $b_j$ and
$\alpha_j\tau_j$ takes this level into level $\ell_j$, so the
second applications agree as well. Since $\tau_{<}$ extends
$\tau_s$ and $b_s<b_t$, we obtain \eqref{eq:residual} at
$x_{b_j}$ with zero degree-$b_h$ component. For any old vector
$z$ of level $b_j$, apply $u_{b_j,z}$ to these two assertions.
It preserves level $b_t-1$ and the inherited action there, and
commutes with $q_h,\rho_h$. This proves both assertions at $z$.
Corollary~\ref{cor:oldtests} completes the induction.
\end{proof}

We can now determine how much freedom there is in choosing the
correction. Fix $t,h,\lambda$ as in Corollary~\ref{cor:oldtests}.
Write $a$ for the parent of $t$ and $\sigma$ for projection onto
levels below $b=b_t$ in level $b$ of each old column.

\begin{proposition}\label{prop:forced}
Assume the coefficient and parent conditions of
Corollary~\ref{cor:peak} and suppose the tests there have passed
at all earlier steps. Let $c\ne0$ and suppose that on
$C_{i,b_h}^{(t)}$ we have $q_h v\in(C_i^{(t)})_b$ and
$[q_h v]_b=c\,s_i(v)$. Then \eqref{eq:residual} on this piece is
equivalent to
\begin{equation}\label{eq:forced}
 r_i(v)=c^{-1}\delta_i(v),\qquad
 \delta_i(v)=\rho_h v-\tau_{<}\sigma q_h v.
\end{equation}
Suppose in addition that $\ker s_i=0$ if $h$ has no predecessor.
If $h$ has predecessor $g$, suppose instead that $\ker s_i$ is
spanned by $[q_g u]_{b_h}$ for $u\in C_{i,b_g}^{(t)}$, with
parameters restricted along the branch. Then \eqref{eq:forced}
determines a unique linear map
\[
   I_i(\lambda)=\im s_i\longrightarrow (C_i^{(t)})_{f_a},
   \qquad s_i(v)\longmapsto c^{-1}\delta_i(v).
\]
\end{proposition}
\begin{proof}
The induction through step $t-1$ gives $\mathcal E_t$.
The first difference in \eqref{eq:residual} is $\sigma q_h v$,
so the second equality is equivalent to \eqref{eq:forced}.
The calculation below $b_h$ in Corollary~\ref{cor:peak} uses only
earlier equations. It gives $q_h z$ below $b$ and $\rho_h z=\tau_{<}q_h z$
there. Thus $\delta_i$ is defined on all of level $b_h$ and
vanishes below $b_h$. Its values lie in level $f_a$ since
$\ell_h<f_a$ and $\tau_{<}$ is the inherited action of $a$.

For $g$ as in the statement, the earlier equation at $h$ still
holds on the current column. Indeed, restrict to $x_{b_g}$ and
then evaluate at $u$ using $\mathcal E_t$. For $w=q_g u$ this
gives $w$ in level $b_h$ and $\tau_h w=\rho_g u$. The calculation
in Lemma~\ref{lem:smallfree} now gives $q_h w=w$ and $\rho_h w=\tau_h w$.
Since $b_h<b$ and $\tau_{<}$ agrees with $\tau_h$ on level $b_h$,
\[
       \delta_i([w]_{b_h})=\delta_i(w)=0.
\]
Thus $\delta_i$ annihilates $\ker s_i$ in either case, which proves
the assertion by factorization through the image.
\end{proof}

In Lemma~\ref{lem:smallfree} we have $c=c_h(\lambda|_h)$ and
$s_i=\bar q_{h,i}(\lambda|_h)$. The proposition prescribes
$\gamma_\lambda$ only on $I_i(\lambda)$. Any linear extension
to $U_i$ works, provided its entries are included in $V_t$.
Every projection $\eta$ onto $R_{i,t}$ fixes
$s_i(v)\otimes\varepsilon_\lambda$, so all these choices give the
same $r_i(v)$. In particular the required values can be calculated
without an evaluation at stage $t+1$.

\smallskip
\noindent\emph{Compatible normalized maps.}
Fix a candidate sequence with the recorded coefficients and
bounds above. For a fixed parameter at $h$ and any $s>h$ for which
$\mathcal E_s$ holds, define on $\bigoplus_i(C_i^{(s)})_{b_h}$
\[
            \bar q_h^{(s)}z=c_h^{-1}[q_h z]_{d_h}.
\]
Here we read $\alpha_h$ by evaluation at stage $s$. Thus
$\bar q_h^{(s)}$ is defined on the full level in all the columns,
while the supplied $\bar q_{h,i}$ acts on the degree-$b_h$ piece
of column $i$. We will impose agreement on that piece. The bounds
at $x_{b_h}$ and $x_{f_h}$ and naturality give $q_h z$ in level
$d_h$. Evaluation is linear in the generator value, so $\bar q_h^{(s)}$
is linear. If $s'\ge s$ also satisfies $\mathcal E_{s'}$, restriction
and uniqueness give the same values on the old column, including
the intermediate value $\alpha_h\tau_h z$. The graded inclusions
preserve the projection to degree $d_h$. Thus these maps agree
on overlaps. They define one map on the union of the indicated
domains. If there are none, start with the zero subspace. Extend the map linearly
to the ambient space. This argument needs no assumption that
every stage admits evaluation. Once all stages do, the restriction
to level $b_h$ of $V$ is unique, since each vector occurs at a
finite stage.

\begin{corollary}\label{cor:rule}
Consider a candidate sequence as in Proposition~\ref{prop:birth}
with the numerical and coefficient conditions at each node,
including the nonzero coordinates $c_h$ and the normalized
vectors $p_h^+$. It suffices to test restriction to the parent
on its generator as in Corollary~\ref{cor:peak}. Suppose that
at each step $t$ with predecessor $h$ the supplied $s_i$ agrees
on $C_{i,b_h}^{(t)}$ with a common ambient extension as above,
at the parameter restricted to $h$.
Whenever the corrections at earlier steps have the prescribed
values, the prescription \eqref{eq:forced} at $t$ is well defined
with $c=c_h$. If the corrections agree with this prescription
at each such step, all $\mathcal E_t$ and the delayed equations
on the old columns follow.
\end{corollary}
\begin{proof}
Assume the preceding prescriptions have been followed.
Induct on $t$, starting with word evaluation.
An idle step changes nothing. At a step without a predecessor
apply Proposition~\ref{prop:birth}. Otherwise $\mathcal E_t$
identifies $s_i$ with the restriction of $\bar q_h^{(t)}$. We must
justify the kernel hypothesis in Proposition~\ref{prop:forced}
using only the preceding steps.

At the insertion of $h$, the projection $\eta$ has image
$R_{i,h}$. This space is spanned by the tensors on which the
earlier prescription fixes $\gamma$. Hence the whole image of
$\gamma\eta$ lies in the target level of the parent of $h$ if
there is one. Without a predecessor $R_{i,h}=0$ and the
correction vanishes. Thus no bound on $\gamma$ off the relation
space is needed here. For $v$ in degree $b_h$ the term
$\alpha_h v$ lies below $f_h$. The defect applied to the correction
also lies below $f_h$, by restriction to the parent twice as in
Lemma~\ref{lem:smallfree}. On the tensor summand, evaluation of the
recorded coefficient commutes with $w\mapsto l\otimes w$ by
uniqueness at stage $h$. Apply this twice to $x_{f_h}$ and use
the graded splitting. This gives
\[
 \bar q_h^{(h+1)}v=[v\otimes\varepsilon_{\lambda|_h}]\otimes p_h^+.
\]
All pieces through degree $b_h$ were unchanged at this step.
Since $p_h^+$
is nonzero, the kernel formula for the evaluation letter identifies
the kernel with the preceding image, or with zero.

For $h<s<t$ both $\mathcal E_s$ and $\mathcal E_{s+1}$ are
available. The same uniqueness argument on each tensor copy,
now applied to $q_h$, gives \eqref{eq:smallold}. If $h$ has a
predecessor $g$, it gives the same splitting for $q_g$ after
normalization. Exactness therefore persists up to stage $t$.
The image of the normalized map for $g$ is spanned by the
degree-$b_h$ components of $q_g u$ since $c_g\ne0$.
Proposition~\ref{prop:forced} now gives the prescription at $t$.
When it is obeyed, Corollaries~\ref{cor:oldtests}
and~\ref{cor:peak} give the delayed equation and $\mathcal E_{t+1}$.
\end{proof}

The evaluation criterion concerns the target $V$ alone. Lemma~\ref{lem:smallfree}
gives freeness for arbitrary targets satisfying the relations.

\begin{proposition}\label{prop:localheads}
In Corollary~\ref{cor:rule} the common ambient maps can be
chosen after the graded extensions have been made. Fix $h$ and
$\mu\in\Lambda_h$. A \emph{use} of this point is a pair $(t,\lambda)$
with predecessor $h$ and $\lambda|_h=\mu$. At each use prescribe
only the maps $s_i$ on $C_{i,b_h}^{(t)}$. Assume the full readings
$\bar q_h^{(r)}$ above are given at the stages $r>h$ admitting evaluation.

These prescriptions have a simultaneous linear extension if and
only if the following conditions hold.
\begin{enumerate}
\item At two uses, the maps agree on the earlier degree-$b_h$
piece in every column. This includes distinct uses at the same step.
\item At a use at $t$ and a reading at $r$, the maps agree on
$C_{i,b_h}^{(\min(t,r))}$ for every $i$.
\end{enumerate}
In the first test it suffices to compare consecutive stages of use
and all uses at the same stage.

Both tests follow from the following calculation at each use.
For a basis vector $v$ of $C_{i,b_h}^{(t)}$, evaluate the
coefficient $a_h(\mu)$ first at $v$ and then at $\tau_h(\mu)v$,
obtaining $w_1$ and $w_2$. Evaluate the same coefficient at $w_2$
to obtain $w_3$. It suffices that these evaluations exist for
every such $v$ and that
\[
             s_i(v)=c_h(\mu)^{-1}[w_1+w_3-w_2]_{d_h}.
\]
Each evaluation may use a separate linear map on $C_{\ell_h}^{(t)}$
sending $x_{\ell_h}$ to the indicated input and preserving the old
operation graphs on that column.
\end{proposition}

\begin{proof}
Necessity follows by restriction. For sufficiency, first work in
degree $b_h$. In each column the domains at different stages are
nested. Include the restrictions of the readings to this degree.
The tests and compatibility of the readings define one linear map
on the union of these domains, with the empty union interpreted
as the zero space. A comparison between two uses factors through
the finitely many intervening stages of use. In each lower degree
use the full readings alone. The resulting domains are independent
across columns and degrees. Take the direct sum of the maps and
extend it to the ambient space by a choice of complement. This
also handles points that are never used.

For the local calculation, express $a_h$ in terms of $x_{\ell_h}$
and the old letters. Whenever two evaluations have the same input
at possibly different stages, induction on this expression gives
the same value. Indeed each earlier graph is contained in the
corresponding later graph, which is single-valued. The argument
also puts each value in the column of its input. Sums and scalar
multiples of evaluations still preserve the graphs, so the
calculation extends from the basis to its span. Apply uniqueness
successively to the three evaluations. The intermediate input
$w_2$ is then the same at both stages. Projection to degree $d_h$
agrees on the old column by the graded splitting. This proves both
comparisons, since the same calculation gives $\bar q_h^{(r)}$ whenever
$\mathcal E_r$ holds.
\end{proof}

For each fixed use $(t,\lambda)$ there are only finitely many
input vectors to test, since $i\le b_h$ and the pieces are
finite-dimensional. The same point $(h,\mu)$ may be used at
infinitely many steps. In the inductive construction the old
free objects provide the three evaluations. The bound on $\alpha_h x_{f_h}$ makes the third input
admissible.

To see why postponing the extension is harmless, fix the choices
of finite lists, splittings and embeddings as functions of their
local data. At $t$ the spaces $I_i(\lambda)$ are the ranges of
the supplied $s_i$. These maps and the prescribed correction on
their images determine the input to the finite-list construction.
With the same earlier exponents and scalar data, the choice in
Section~\ref{sec:support} gives the same power. Hence the same
quotients, corrections and embeddings can be used in
\eqref{eq:smallcut}. Induction preserves every graded piece and
therefore the span on which the operators act.

More explicitly, let $\iota_n$ identify the old column with its
coordinate image and let $\bar\iota_{n,t}$ be the induced
isomorphism of the quotients in \eqref{eq:smallrel}.
Choose one embedding $j_{n,t}$ of the tensor product of the
two target spaces into the block reserved at $t$. In
\eqref{eq:smallcut} use
\[
 (v,\xi)\longmapsto \iota_n v+
 j_{n,t}\bigl((\bar\iota_{n,t}\otimes\iota_f)\xi\bigr).
\]
The first term carries the correction in the old column.
The second carries the new tensor, as one checks on pure
tensors. Thus both descriptions give the same coordinates for
the subsequent registrations.

\smallskip
\noindent\emph{Evaluation within a finite stage.}
There is a way of maintaining the evaluation hypothesis without
referring to the eventual space $V$. At stage $t$ let $\mathcal F_t$
mean that, for every $n,i\ge1$, evaluation at $x_n$ induces a
bijection
\[
 \Hom_{<t}(C_n^{(t)},C_i^{(t)})
      \longrightarrow (C_i^{(t)})_n.
\]
Here a morphism preserves the filtration and the graphs of the
letters already introduced. In particular it need not preserve
the grading.

\begin{proposition}\label{prop:internal}
For a candidate sequence as above, $\mathcal F_t$ is equivalent
to $\mathcal E_t$. More precisely, $\mathcal F_t$ gives the same
bijection with target $C_i^{(s)}$ for every $s\ge t$, retaining
only the letters before $t$. This assertion requires no evaluation
hypothesis at the intermediate stages.

Suppose $\mathcal F_t$ holds. In the test \eqref{eq:prior} it suffices
at a step with a predecessor to check the morphisms between the
present columns. If the test passes, then $\mathcal F_{t+1}$ holds and the new evaluations
at old generator values restrict to the old evaluations.
\end{proposition}

\begin{proof}
Fix the source at stage $t$. At a later enlargement write the
target as $B\oplus(L\otimes F)$ as in \eqref{eq:smallcut}.
Suppose the assertion has been proved for $B$ and $F$. To lift
a generator value in the first summand, compose with the inclusion.
To lift $0\oplus(l\otimes z)$, compose the evaluation at $z$ with
$w\mapsto 0\oplus(l\otimes w)$. These maps preserve every old
graph. Such values span the required level. For uniqueness, apply
the first projection and all contractions of the second projection
by elements of $L^*$. Each composite preserves the old graphs,
and the contractions separate the tensors. This proves the
assertion by induction, including the case $L=0$.

Taking finite sums of these maps gives existence in $V$, since
each vector has finite support and occurs in a finite stage.
Uniqueness follows from generation of the source. Conversely an
evaluation in $V$ whose generator value is in $C_i^{(t)}$ stays
there by generation. This proves the equivalence.

For the last assertion let $B=C_i^{(t)}$ and use the enlarged
target at the current step. A morphism $\phi$ from an old column
into this target, for the old letters, has zero second component
on every level below $f$. On those levels we have $\phi(v)=(g(v),0)$, where
$g=\operatorname{pr}_1\phi$ is a morphism of old columns.
Both the input and the prescribed output in \eqref{eq:prior}
lie below $f$. The inherited graph is preserved by $g$.
Adding its pair from \eqref{eq:prior} to the prescribed pair
$(s_i(w),r_i(w))$ gives \eqref{eq:birth} in the enlarged target.
The factorization through $L_{n,t}$ in the proof of
Proposition~\ref{prop:birth} now applies with this target.
The two evaluations it uses, with sources $C_n^{(t)}$ and
$C_f^{(t)}$, were obtained in the first paragraph. When there is no predecessor the relation space is zero and the
same argument needs no test. This gives $\mathcal F_{t+1}$. Restriction to the old source and uniqueness
in the enlarged target give the claimed agreement.
\end{proof}

In particular one can register the family at $t$ using only the
current columns, retain the graphs on the lower levels and compute
\eqref{eq:forced} before adjoining the tensor summands. The new
graph on level $b$ is the sum of its inherited graph on level
$b-1$ and the graph prescribed on $U_i$. Their domains are
complementary and no vector of level $b$ is added at this step.
The agreement just proved keeps all earlier readings unchanged,
including the second reading in the defect test. 

For the simultaneous construction it is useful to separate the
existence of the correction from any particular proof of the
kernel formula. We give the precise test. Fix a parameter with
predecessor $h$ and put $b=b_t$, $c=c_h(\lambda|_h)$.
Suppose $\mathcal F_t$ holds and retain the coefficient and
degree bounds used in Corollary~\ref{cor:oldtests}. In particular
$q_h$ takes level $b_h$ into level $b$, and $\rho_h$ takes it into the
target level of the parent of $t$. Use the normalized head
$s_i(v)=c^{-1}[q_h v]_b$ in degree $b_h$. In column $i$ put
\[
 N_i=\{z\in(C_i^{(t)})_{b_h}:
     q_h z\in(C_i^{(t)})_{b-1},\quad \rho_h z=\tau_{<}q_h z\}.
\]
The condition defining $N_i$ means that $(q_h z,\rho_h z)$ belongs to
the inherited graph. Thus $N_i$ is a subspace.

\begin{corollary}\label{cor:internalcorrection}
There are linear corrections on the images of the $s_i$ making
\eqref{eq:residual} hold on level $b_h$ in every column if and only
if the following two tests pass.
\begin{enumerate}
\item If $b_h>1$, then $x_{b_h-1}\in N_{b_h-1}$.
\item For $1\le i\le b_h$, the kernel of $s_i$ is contained in $N_i$.
\end{enumerate}
Each correction on the image is unique. For fixed $\lambda$ the
second test can be made on a finite collection of basis vectors.
\end{corollary}
\begin{proof}
Write $\pi_i$ for projection to degree $b_h$. The first test is
equivalent to containment of level $b_h-1$ in $N_i$ for every $i$.
Indeed, for any $z$ of that level the old morphism with
$x_{b_h-1}\mapsto z$ takes the tested pair into the inherited
graph and commutes with $q_h,\rho_h$. The case $b_h=1$ uses the zero
level. If a correction exists, \eqref{eq:residual} places $z$
in $N_i$ whenever $s_i\pi_i z=0$, giving both tests.

Conversely the first test gives $[q_h z]_b=c\,s_i\pi_i z$
on level $b_h$. On degree $b_h$ put
\[
          v\longmapsto c^{-1}(\rho_h v-\tau_{<}\sigma q_h v),
\]
where $\sigma$ removes the degree-$b$ component.
This map vanishes on $\ker s_i$ by the second test. For $i>b_h$
the source is zero. Thus the map factors uniquely through
$\im s_i$, with values in the target level of the parent.
Taking $r_i$ to be the composite with $s_i$ gives
\eqref{eq:residual} on the top piece. Adding the lower pair gives
the same identity on all of level $b_h$.
\end{proof}

The two tests can now be incorporated in the induction. We give a
proof using only evaluations between the columns already constructed.
In particular, the kernel calculation used to choose a correction
will always concern an earlier letter.

\begin{proposition}\label{prop:allstages}
Start with the word columns and use the registration rule in the
proof of Theorem~\ref{thm:small}. At each active step use the
normalized readings in the current columns to form
\eqref{eq:smallrel}. Then both tests of
Corollary~\ref{cor:internalcorrection} hold at every step with a
predecessor. The construction continues with any finite additions
to the prescribed list of coefficient functions and any positive
power of the resulting span, with $1$ included in the list.

More precisely, at stage $s$ take any earlier node $h$, any of its
parameters and any column $i$. If $h$ has predecessor $g$, then
\[
             \ker\bar q_{h,i}=\im\bar q_{g,i}
             \quad\text{in }C_{i,b_h}^{(s)}.
\]
If there is no such $g$, then $\bar q_{h,i}$ is injective.
All parameters on ancestors are obtained by restriction.
\end{proposition}

\begin{proof}
Keep the registration records, the graded columns with
$\mathcal F_s$ and the old letters with their prescribed domains
and inclusions of parent graphs. Write $q_h,\rho_h$ for the readings
in these columns. Retain each earlier equation
\eqref{eq:smalldelay} at the generator of its source column.
It holds on the entire source level in every current column.
Indeed, the value at the generator persists by restriction, and
evaluation at an arbitrary vector of that level preserves the two
graphs and commutes with the readings. This last evaluation also
covers vectors added after the equation was imposed.

\smallskip
\noindent\emph{The kernel bound.}
In addition retain the implication
\begin{equation}\label{eq:storedcover}
 x\in (C_i^{(s)})_{b_h},\quad q_h x\in (C_i^{(s)})_{d_h-1}
 \quad\Longrightarrow\quad
 x\in (C_i^{(s)})_{b_h-1}+q_g\big((C_i^{(s)})_{b_g}\big),
\end{equation}
omitting the last summand when $g$ is absent. Since $q_h$ takes
lower levels below $d_h$, projection to degree $b_h$ identifies
this assertion with the upper bound on the kernel in the
proposition. Indeed, $d_g=b_h$ and the top component of $q_g$
is $c_g\bar q_{g,i}$ on degree $b_g$, with $c_g\ne0$, and zero
below it. Conversely, a preimage under $\bar q_{g,i}$ of the top
component of $x$, divided by $c_g$, gives the required representative.

The reverse inclusion follows from the stored equation at $h$.
For $w=q_g v$ with $v$ of level $b_g$ we have
$\tau_h w=\rho_g v$. The calculation in Lemma~\ref{lem:smallfree}
gives
\[
       \alpha_h\tau_h w=-w,\qquad q_h w=w,\qquad \rho_h w=\tau_h w.
\]
Since $w$ has level at most $b_h<d_h$, its degree-$b_h$ component
lies in $\ker\bar q_{h,i}$. This proves the claimed equality
from the retained data.

\smallskip
\noindent\emph{The tests before the extension.}
The initial data come from word evaluation, with no earlier nodes.
Suppose the assertions hold at stage $t$ and the next node has
predecessor $h$. Put $b=b_t=d_h$. For $b_h>1$ let $j$
be the parent of $h$. The inequalities
\[
                b_h<d_j<f_h\le b
\]
place the node of height $d_j$ strictly between $h$ and $t$ on
the same branch. Its predecessor is $j$, with the same parameter
as obtained by restriction through $h$. Its stored equation at
$x_{b_h-1}$ gives the first test, since $q_h,\rho_h$ agree there with
$q_j,\rho_j$ and the inherited graph contains that node's graph.
The agreement of the second readings uses
$\alpha_j\tau_j x_{b_h-1}$ in level $\ell_j$, as in
Corollary~\ref{cor:peak}. Thus level $b_h-1$ lies in $N_i$ for
every $i$, also when $b_h=1$.

Now take $x\in\ker s_i$ in degree $b_h$. By \eqref{eq:storedcover},
$x-w$ has level at most $b_h-1$ for some $w=q_g v$ as above, or
$w=0$ if there is no $g$. Since $q_h w=w$ and
$\rho_h w=\tau_h w=\tau_{<}w$, we have $w\in N_i$. This gives
$x\in N_i$ and proves the second test.

\smallskip
\noindent\emph{The extension and the new kernel.}
Choose the correction by Corollary~\ref{cor:internalcorrection}
and extend it linearly. Include its entries, the inherited
coefficients and the entries of the projections with kernel
$I_i(\lambda)$ as in Lemma~\ref{lem:smallfree}. Without a
predecessor use zero correction and $I_i(\lambda)=0$.
The prescribed functions remain in every positive power of
the span once $1$ is included. Adjoin \eqref{eq:smallcut}.
The subtraction in Corollary~\ref{cor:oldtests} gives
\eqref{eq:prior} from \eqref{eq:residual} when required.
Proposition~\ref{prop:internal} now gives $\mathcal F_{t+1}$.
The new graph extends its parent, the delayed equation holds
on the old columns and the earlier readings and records persist.

To prove \eqref{eq:storedcover} for the new node, write $f=f_t$
and fix $\lambda$. Take $x$ of level $b_t$ with $q_t x$ below
$d_t$ in the enlarged column. The vector $x$ is old since
$b_t<f$. Put $u=[x]_{b_t}$ and
$l=[u\otimes\varepsilon_\lambda]\in L_{i,t}$. If $l\ne0$, choose
$\psi\in L_{i,t}^*$ with $\psi(l)=1$. The contraction
\[
 \operatorname{pr}_{\psi}=(\psi\otimes 1)\operatorname{pr}_2:
      C_i^{(t+1)}\longrightarrow C_f^{(t)}
\]
preserves the filtration and all graphs preceding $t$. It sends
$x$ to zero and $\tau_t x$ to $x_f$, since both the inherited
part and the correction belong to the first summand. It commutes
with the reading of $\alpha_t$ by uniqueness for the old source
$C_{\ell_t}^{(t)}$. This applies also at $\alpha_t\tau_t x$,
which has level at most $\ell_t$. Consequently
\[
                    \operatorname{pr}_{\psi}q_t x=(\alpha_t^2-\alpha_t)x_f,
\]
contrary to the degree $d_t$ of the right-hand side. Thus $l=0$.
The projections included in the list give $u\in I_i(\lambda)$.
If $h$ is the predecessor, write $u=\bar q_{h,i}v$ and subtract
$q_h(c_h^{-1}v)$ from $x$. The difference is below $b_t$.
Without $h$ we have $u=0$. This proves the required bound without
estimating the degree of the correction after applying $p_t$.

\smallskip
\noindent\emph{The earlier kernels.}
For an earlier node apply the first projection and the contractions
of the second projection by a dual basis of $L_{i,t}$ to the two
premises of \eqref{eq:storedcover}. These maps preserve the old
graphs and commute with the old readings. The induction hypothesis
gives representatives in $C_i^{(t)}$ and $C_f^{(t)}$ respectively.
Include the first and tensor the others with the corresponding
basis vectors. These inclusions commute with $q_g$ when $g$ is
present. Adding the resulting expressions gives
\eqref{eq:storedcover} in the enlarged column, including when
$L_{i,t}=0$. This proves the implication for new inputs as well
as old ones. Idle steps leave all assertions unchanged.
\end{proof}

The construction also gives the common ambient maps of
Corollary~\ref{cor:rule}. Indeed the finite-stage evaluations
just constructed give all three evaluations in
Proposition~\ref{prop:localheads}. Its two compatibility tests
therefore hold even when a parameter is used infinitely often.
The simultaneous extension leaves the chosen corrections and
graded embeddings unchanged.

The power required for the support argument will be chosen in
\eqref{eq:degreechoice}. The preceding induction places no further
restriction on it.

\smallskip
\noindent\emph{One-dimensional targets.}
We add one further finite list. For $j\ge0$ let
$\operatorname{lev}(j)=\min\{d\ge1:j\le2^d\}$. Take $E_j=\LL$
with first nonzero level $\operatorname{lev}(j)$. On $E_j$
each $\zeta_i$ acts by $\delta_{ij}$, including
$i=0$. For $\operatorname{lev}(j)\le b_t$ put
\[
 \beta_{tj}(\lambda)=\chi_{\ell_t,j}^{(t)}(a_t(\lambda)),\qquad
 \omega_{tj}(\lambda)=s(\beta_{tj}(\lambda)),\qquad
 s(0)=1,\quad s(u)=-u^{-1}\quad(u\ne0),
\]
where $a_t=\alpha_t x_{\ell_t}$ and
$\chi_{n,j}^{(t)}:C_n^{(t)}\to E_j$ is the old morphism sending
$x_n$ to $1$ for $n\ge\operatorname{lev}(j)$. Include the functions
$\omega_{tj}$ for $0\le j\le2^{b_t}$ in $V_t$ and let
$\tau_t(\lambda)$ act on $E_j$ by this scalar. When
$\operatorname{lev}(j)>b_t$ its domain is zero.

Here too one can work by induction on the old columns alone.
Initially evaluate words on $1$. At each step uniqueness by
generation gives
\[
 \chi_{n,j}^{(t)}u_{\ell,z}=\chi_{n,j}^{(t)}(z)\chi_{\ell,j}^{(t)}
 \qquad(n,\ell\ge\operatorname{lev}(j),\ z\in(C_n^{(t)})_\ell).
\]
Thus the readings on a parent and its child agree whenever the
parent acts on a nonzero domain. Indeed, read the child's vector
at the parent's generator and use this identity. Earlier readings
are unchanged under extension by uniqueness. Iteration gives the
same conclusion for every ancestor.

To check the extension, write $\chi=\chi_{n,j}^{(t)}$ and
$\omega=\omega_{tj}(\lambda)$ for $\operatorname{lev}(j)\le n\le b_t$.
When $h$ exists and $\operatorname{lev}(j)\le b_h$, put
$\beta=\beta_{hj}(\lambda|_h)$. On level $b_h$ the identity above
gives
\[
 \chi(q_h z)=(\beta+(\beta^2-\beta)\omega)\chi(z),\qquad
 \chi(\rho_h z)=((1-\beta)\omega-1)\chi(z).
\]
Since $\omega=s(\beta)$, the second expression is $\omega$
times the first. Subtract the terms in \eqref{eq:residual}
coming from the inherited action to get
$\chi(r_n(v))=\omega \chi(s_n(v))$. If $\operatorname{lev}(j)>b_h$ then
$C_{n,b_h}^{(t)}=0$. Hence in all cases the prescription
\[
 v\otimes\varepsilon_\lambda\longmapsto
 \omega_{tj}(\lambda)\chi(v)-\chi\bigl(\gamma\eta(v\otimes\varepsilon_\lambda)\bigr)
\]
is linear on $U_n\otimes V_t^*$ and vanishes on $R_{n,t}$.
Linearity uses the inclusion of $\omega_{tj}$ in $V_t$.
Multiply the induced functional on $L_{n,t}$ by $\chi_{f,j}^{(t)}$
on the second factor to extend $\chi$ across \eqref{eq:smallcut}.
For $n>b_t$ there is no new summand. The extended maps agree on
overlaps by generation, so they define the required maps on the
union. In particular the scalar functions needed at $t$ are
determined before the new letters are added.

\section{Support bounds for the coefficient spaces}\label{sec:support}
The next lemma will allow us to exclude only a small fraction
of the $2^d$ initial letters, even if a node has infinitely many
parameters. We first describe how to measure the contribution
of a letter to a linear functional.

For $z\in C_{n,d}$ and $u\in C_{d,e}$ write $zu$ for the degree
$e$ component of $u_{d,z}(u)$. To justify composition of these
products we first prove a strict degree estimate. In an arbitrary
target $W$ of the current stage,
\[
       v\in W_{i-1},\quad w\in C_{i,e}
       \quad\Longrightarrow\quad u_{i,v}(w)\in W_{e-1}
       \qquad(i,e\ge1).
\]
Initially this follows along each word since a letter raises the
level by at most one. For the induction step forget the last family
in the target. The old summands satisfy the estimate by induction.
On a new summand first take
\[
   y=[x\otimes\varepsilon_\lambda]\otimes x_f,\qquad x\in C_{i,b}.
\]
The image of $x$ is in $W_{b-1}$ by induction. Thus the image of
$\tau_t(\lambda)x$ lies in $W_{f-1}$ by the parent bound, with
zero image at a root. The correction lies below $f$ and evaluation
preserves the filtration. Hence $u_{i,v}(y)\in W_{f-1}$.
On the copy indexed by $[x\otimes\varepsilon_\lambda]$ the composite
with $u_{i,v}$ is the old evaluation at $u_{i,v}(y)$ by uniqueness.
Applying the induction hypothesis to $w'\in C_{f,e}$ now proves the
estimate for $[x\otimes\varepsilon_\lambda]\otimes w'$.
Both applications concern the preceding stage regardless of the
relative sizes of $b$ and $e$. Linearity finishes the proof.

Changing either input of a product by a lower term therefore leaves
the indicated component unchanged. For the first input use the
strict estimate and for the second use filtration preservation.
Consequently the equality
$u_{i,z}u_{d,x}=u_{d,u_{i,z}(x)}$ gives associativity.
More generally, let $\varrho:W_b\to W_f$ be a natural operation
taking $W_{b-1}$ into $W_{f-1}$. Fix $w\in C_{f,e}$ and set
$\bar\varrho(x)=[u_{f,\varrho x}(w)]_e$ on $C_{m,b}$ for every $m$.
Then
\[
 \bar\varrho(zx)=z\bar\varrho(x)
             \qquad(z\in C_{n,i},\ x\in C_{i,b}).
\]
Indeed, in $\bar\varrho(zx)$ we can replace $zx$ by $u_{i,z}(x)$
before applying $\varrho$, by the strict estimate. Commute $\varrho$
with $u_{i,z}$ and use uniqueness to compose the two evaluations.
Taking degree $e$ gives the right-hand side. In particular
$\varrho=\tau_t(\lambda)$ and $w=p_t^+(\lambda)$ give
$\bar\varrho=\bar q_{t,m}(\lambda)$ on $C_{m,b_t}$. Indeed,
$\alpha_t x$ lies below $f_t$ and naturality on level $f_t$ gives
$p_t(\tau_t x)=u_{f_t,\tau_t x}(p_t x_{f_t})$.
The terms below degree $d_t$ disappear after projection.
For the initial letters we use the notation
\[
 y\,\zeta_j\,u=[u_{d+1,\zeta_j y}(u)]_e
       \qquad(y\in C_{n,d},\ u\in C_{d+1,e},\ 1\le j\le2^d).
\]
Thus $y\,\zeta_j\,u=[\zeta_j y]_{d+1}u$ by the strict estimate.

\smallskip
\noindent\emph{Products across a new summand.}
At an active step $t$ write $b=b_t$, $f=f_t$ and suppress $(t)$
on the old pieces. Write
$\operatorname{pr}^{\mathrm{old}}_{m,e}:C_{m,e}^{(t+1)}\to C_{m,e}^{(t)}$
for projection onto the old piece in \eqref{eq:smallcut}.
Identify $L_{m,t}$ with its image in $C_{m,f}^{(t+1)}$ via
$c\mapsto c\otimes x_f$, which is injective since $x_f\ne0$.
For $x\in C_{m,b}$ and $w\in C_{f,e}$ put
\[
   [x,\lambda;w]=[x\otimes\varepsilon_\lambda]\otimes w.
\]
These elements span the new summand. For
$y\in C_{n,d}^{(t+1)}$ and $u\in C_{d+1,e}^{(t+1)}$ we have
\begin{equation}\label{eq:oldprojection}
  \operatorname{pr}^{\mathrm{old}}_{n,e}(y\,\zeta_j\,u)
     =(\operatorname{pr}^{\mathrm{old}}_{n,d}y)\,\zeta_j\,(\operatorname{pr}^{\mathrm{old}}_{d+1,e}u).
\end{equation}
Indeed, products of old vectors are unchanged by uniqueness of
evaluation on the old free object. A new prefix requires $d\ge f$,
whereas a new suffix requires $d+1\le b$. Thus only one factor
can have a new component. The two possible products are
\begin{align*}
 y\,\zeta_j\,[x,\lambda;w]&=[y\,\zeta_j\,x,\lambda;w] &&(d<b),\\
 [x,\lambda;v]\,\zeta_j\,u&=[x,\lambda;v\,\zeta_j\,u] &&(d\ge f).
\end{align*}
For the first formula take $w=x_f$ and apply the morphism
$u_{d+1,\zeta_j y}$ to $\tau_t(\lambda)x$. The correction in the
source stays below $f$ under this morphism. Moreover,
\[
 u_{d+1,\zeta_j y}(\tau_t(\lambda)x)
   =\tau_t(\lambda)u_{d+1,\zeta_j y}(x).
\]
The part of $u_{d+1,\zeta_j y}(x)$ below $b$ contributes only
below $f$ by the parent bound, and the correction in the target
also lies below $f$. Taking degree
$f$ gives the formula. The identity for general $w$
follows by associativity and the formula for evaluation on a tensor
copy. For the second formula apply $\bar\varrho(zv)=z\bar\varrho(v)$ with
$\varrho=\zeta_j$, $w=u$ and $z=[x,\lambda;x_f]$. Both products lie in the new
summand, proving \eqref{eq:oldprojection}.

Define the support at degree $d$ of $\phi\in C_{n,e}^*$ to be
\[
 \{j\in\{1,\ldots,2^d\}:\phi(z\,\zeta_j\,u)\ne0
                   \text{ for some }z\in C_{n,d},\ u\in C_{d+1,e}\}.
\]
It is empty unless $n\le d<e$. The definition also applies to
functionals with values in a vector space. By \eqref{eq:oldprojection}
an old functional extended by zero retains its support. For
$L_{n,t}^*$ use the projection onto the new summand in degree $f$.
For a tensor functional $\theta\otimes\psi$ on a new summand
in any degree, the two formulas show that its support is contained
in that of $\theta$ for $d<b$ and in that of $\psi$ for $d\ge f$.
It is empty for $b\le d<f$.

\smallskip
\noindent\emph{Coordinates on the quotient.}
Identify $L_{n,t}^*$ with the $U_n^*$-valued functions on $\Lambda_t$
whose entries lie in $V_t$ and which annihilate $I_n(\lambda)$
pointwise. Indeed, a functional on $U_n\otimes V_t^*$ amounts to
a linear map $g:U_n\to V_t$ since $V_t$ is finite-dimensional.
Its value at $v\otimes\varepsilon_\lambda$ is $g(v)(\lambda)$.
By \eqref{eq:smallrel} it descends precisely when this value vanishes
for all $v\in I_n(\lambda)$ and all $\lambda$. Thus for
$\theta\in L_{n,t}^*$ we may write
$\theta(\lambda)v=\theta([v\otimes\varepsilon_\lambda])$.
Multiplying $\theta$ pointwise by a scalar function preserves the
annihilator condition, so only membership of the entries in $V_t$
needs checking. Products of function spaces denote spans of products.

The key numerical point is that passing through a new letter
costs at least two degrees. Put
\[
          \operatorname{cap}(n,d)=2^{\lfloor(d-n)/2\rfloor}\qquad(n\le d).
\]
At a step where two supports must be combined, their starting
degree $f$ satisfies $n+2\le f\le d$. Thus
\begin{equation}\label{eq:jump}
                        2\operatorname{cap}(f,d)\le \operatorname{cap}(n,d).
\end{equation}

\begin{lemma}\label{lem:smallcoeff}
Put $\mathcal D_t=C_{f_t,d_t}^{(t)}$. We can choose the
finite-dimensional $V_t$ containing all the prescribed functions
so that
\begin{equation}\label{eq:smallspan}
 L_{n,t}^*=\operatorname{span}_{\LL}
 \{\omega(p_t^+)\theta:\omega\in\mathcal D_t^*,
       \theta\in L_{n,t}^*,\ B_t\theta\subseteq L_{n,t}^*\}.
\end{equation}
For each $d\ge n$, both $L_{n,t}^*$ and all $C_{n,e}^*$ at every
finite stage are spanned by elements whose support at $d$ has size
at most $\operatorname{cap}(n,d)$. The spanning sets may depend on $d$.
\end{lemma}
\begin{proof}
The support assertion on a finite piece $C_{n,e}$
has an equivalent formulation without duals. Fix $n\le d<e$.
For $S\subseteq\{1,\ldots,2^d\}$ put
\[
 D(S)=\sum_{\substack{1\le j\le 2^d\\ j\notin S}}
       \operatorname{span}_{\LL}\{y\,\zeta_j\,u:
            y\in C_{n,d},\ u\in C_{d+1,e}\}.
\]
The assertion at $d$ is equivalent to
$\bigcap_{|S|\le \operatorname{cap}(n,d)}D(S)=0$. Indeed the annihilator of $D(S)$
consists precisely of the functionals supported in $S$, and a
family spans the dual in finite dimension exactly when it separates
points. The set $S$ may depend on the vector to be separated.
In particular, on $C_{f_t,d_t}$ only the degrees
$f_t\le d<d_t$ require a test.

\smallskip
\noindent\emph{The graded modules of coefficients.}
At $t$ let $A_t^\circ$ be the span of $1$, the matrix entries in
Lemma~\ref{lem:smallfree}, the functions $\omega_{tj}$ for
$0\le j\le 2^{b_t}$ and, if there is a parent $a$, a finite
spanning set of $V_a|_t$. Put
\[
 A_t=(H_a|_t)A_t^\circ,\qquad H_t=A_t B_t,
\]
omitting the factor $H_a|_t$ at a root. The two contributions
from $a$ serve different purposes. The pullback of $V_a=H_a^{m_a}$
ensures that the old action is inherited. The factor $H_a|_t$
retains the degree-one generators along the branch.

Choose finite spanning sets for the $A_i^\circ$ and $B_i$.
Their products along the path to $t$, pulled back to $\Lambda_t$,
form a finite spanning set $Z_t$ of $H_t$. If $h$ is the predecessor,
then $A_t=(H_h|_t)G_{h,t}$, where $G_{h,t}$ is the product of
$A_t^\circ$ and the pullbacks of $A_i^\circ B_i$ for the nodes
strictly between $h$ and $t$ on this path. The pullback $H_h|_t$
uses the same parameter $\lambda|_h$ as $\bar q_{h,n}$ in the
definition of $I_n(\lambda)$. Thus each $y\in Z_t$ has the form
$y=(x|_t)c$ with $x\in Z_h$ and $(H_h|_t)c\subseteq H_t$.
The factor $c$ includes the coordinate from $B_t$.

Introduce a variable $u_t$ and set
\[
 R(t)=\bigoplus_{i\ge0} H_t^i u_t^i\subseteq \LL^{\Lambda_t}[u_t],
 \qquad H_t^0=\LL.
\]
Let $K(n,t)\subseteq U_n^*\otimes R(t)$ consist in degree $i$
of the $\theta u_t^i$ with $\theta(\lambda)I_n(\lambda)=0$ for
every $\lambda$. We suppress the degree marker in calculations
within one homogeneous component. By the Hilbert basis theorem
these modules are finitely generated. Choose $g_t\ge0$ so that
\[
 K(n,t)_{i+1}=H_t K(n,t)_i\qquad(i\ge g_t,\ 1\le n\le b_t).
\]
This uses only the old spaces, the relations and $H_t$.
Under passage to the span in \eqref{eq:smallcut}, precomposition
with the identification of $U_n$ identifies these annihilators
degree by degree and commutes with multiplication by $H_t$.
Thus exactly the same integers $g_t$ are admissible.

\smallskip
\noindent\emph{A common exponent.}
Write $m_t$ for the exponent to be chosen at $t$. Define
\[
 s_t=\begin{cases}
  m_h+1&\text{if $t$ has predecessor $h$,}\\
  0&\text{otherwise,}
 \end{cases}
 \qquad k_t=\max\{s_t,g_t\}.
\]
For each $y\in Z_t$ and $1\le n\le b_t$ we prove two assertions
by induction. First there is a matrix $\mathbf{e}$ on $U_n^*$ with
entries in $H_t^{s_t}$ such that, at every $\lambda$,
\[
 \im\mathbf{e}(\lambda)\subseteq I_n(\lambda)^\perp,\qquad
 \mathbf{e}(\lambda)|_{I_n(\lambda)^\perp}=y(\lambda)^{s_t}1.
\]
Thus $\mathbf{e}^2=y^{s_t}\mathbf{e}$. After restoring the degree markers
and localizing at $z=yu_t$, the matrix $z^{-s_t}(\mathbf{e} u_t^{s_t})$
is a projection onto $K(n,t)_z$. Indeed its columns lie in the
localization and it fixes each homogeneous generator there.
Second, for $n\le d<b_t$, let $P(n,t,d)$ be the graded submodule
generated by homogeneous elements of $K(n,t)$ of support size
at most $\operatorname{cap}(n,d)$ at $d$. Then
\begin{equation}\label{eq:uniformclear}
             z^{s_t} K(n,t)\subseteq P(n,t,d).
\end{equation}
In particular the two modules agree after localization. We impose the
support bound on generators of $P(n,t,d)$. Their sums may have
larger support.

At stage zero a functional dual to a word detects at most one
letter at the prescribed position. If there is no predecessor,
$I_n(\lambda)=0$ even when $t$ has a parent. Take $\mathbf{e}=1$ and
multiply the spanning family on the old dual by arbitrary
homogeneous coefficients. This proves \eqref{eq:uniformclear}
in every degree.

\smallskip
\noindent\emph{A criterion in one degree.}
Fix $n\le d<b_t$. Write $K=K(n,t)$ and let $P\subseteq K$ be
generated by the homogeneous elements satisfying the support bound
at $d$. Since multiplication by a homogeneous scalar cannot enlarge
support, $P_i$ is the $\LL$-span of the elements of $K_i$ satisfying
the bound. Choose $g$ such that $K_{i+1}=R(t)_1K_i$ for all $i\ge g$.
Finite generation gives such a $g$. Let $\mathcal F$ be a basis of
$K_g$ and let $Z$ be any finite spanning set of $R(t)_1$, for
example $Z_t u_t$. The following conditions are equivalent.
\begin{enumerate}
\item $P_z=K_z$ for every $z\in Z$.
\item For each $z\in Z$ and $v\in\mathcal F$ there is a $k\ge0$
      with $z^k v\in P_{g+k}$.
\item $P_i=K_i$ for all sufficiently large $i$.
\end{enumerate}
For the first implication, the class of $v$ in $(K/P)_z$ is zero,
so a power of $z$ kills its class in $K/P$. This works even if
$z$ is a zero divisor. For the second, take $r_z\ge1$ at least as
large as the exponents for the finitely many $v$. Then
$z^{r_z}K_g\subseteq P_{g+r_z}$. Whenever
\[
                 i>g+\sum_{z\in Z}(r_z-1),
\]
each monomial of length $i-g$ in $Z$ contains some $z^{r_z}$.
Such monomials times $K_g$ span $K_i$. Conversely, if the third
condition holds, multiplication by a sufficiently high power of
any degree-one element sends every homogeneous element of $K$
into $P$. Thus the localized equality holds for every such element.
In particular the criterion is independent of the chosen spanning
set and basis.

The equivalence only requires that $P$ be graded.
We first deduce the choice at $t$ from the two inductive assertions.
We will then prove those assertions using only earlier choices.

Apply the criterion with $g=g_t$. If $s_t>0$, keep a basis of
$H_t$ chosen from $Z_t$. Each of its elements has clearing
exponent $s_t$ by \eqref{eq:uniformclear}. Consequently $P_i=K_i$
for every
\[
                   i>g_t+(\dim_{\LL}H_t)(s_t-1).
\]
For $s_t=0$ equality holds in every degree. Thus the following
two numerical conditions suffice for the choice of $m=m_t$.
\begin{equation}\label{eq:degreechoice}
        m\ge 2k_t,\qquad
        m-1>g_t+(\dim_{\LL}H_t)\max\{s_t-1,0\}.
\end{equation}
The first inequality will allow us to interchange coefficients twice.
The second gives the support bounds in degrees $m-1$ and $m$
simultaneously for all $n,d$. Both right-hand sides are known
before constructing the new layer. For example, take
\[
 m_t=\max\{2k_t,\ g_t+(\dim_{\LL}H_t)\max\{s_t-1,0\}+2\}.
\]
Only the exponent at the selected predecessor enters $s_t$.
The intermediate nodes enter through the pullbacks defining
$H_t$. The functions $\omega_{tj}$ are already available from the
old one-dimensional targets. Thus this choice can be made in the
same recursion as the correction in Proposition~\ref{prop:allstages}.
Set $V_t=H_t^m$. Since $1\in H_t$,
this space contains all prescribed functions. Removing the degree marker
identifies $K(n,t)_m$ with $L_{n,t}^*$. For $d<b_t$ the support of
a function $\theta$ is measured by a single set of indices for all $\lambda$.
This suffices on the whole quotient since the evaluations span $V_t^*$.
To obtain \eqref{eq:smallspan}, multiply the functions of degree
$m-1$ first by $A_t$ and then by $B_t$. The claim follows since
$1\in B_t$ and the functions $\omega(p_t^+)$ for
$\omega\in\mathcal D_t^*$ fill $B_t$.

To pass to $C_{n,e}^{(t+1)}$, first test a nonzero old projection by an
old functional composed with $\operatorname{pr}^{\mathrm{old}}_{n,e}$. If the old projection is
zero, the given nonzero vector belongs to $L_{n,t}\otimes C_{f_t,e}$
and $n\le b_t$. Contract the first factor by a functional $\theta$
leaving a nonzero vector, then separate that vector by a functional
$\psi$. For $d<b_t$ choose $\theta$ from the spanning family just
obtained. For $d\ge f_t$ choose $\psi$ from the preceding spanning
family, using $\operatorname{cap}(f_t,d)\le \operatorname{cap}(n,d)$. For $b_t\le d<f_t$ every such
tensor functional has empty support. By \eqref{eq:oldprojection}
and the two product formulas these tests separate points.

\smallskip
\noindent\emph{The annihilator of a previous family.}
Suppose now that $t$ has predecessor $h$. We verify both
inductive assertions first at the stage immediately after $h$
was introduced, using the parameters and coefficients of $t$.
There is no constraint for $n>b_h$. For $n\le b_h$ put
\[
 U_{n,h}=C_{n,b_h}^{(h)},\qquad \mathcal D_h=C_{f_h,d_h}^{(h)},\qquad
 Y=L_{n,h}^*=K(n,h)_{m_h},
\]
where $(h)$ denotes the stage just before adjoining $h$. At degree $d_h$ the dual
is the direct sum of the old dual and $Y\otimes \mathcal D_h^*$. The old
summand is unrestricted. On the new summand the image to be
annihilated at $\lambda\in\Lambda_t$ is spanned by
\[
 [v\otimes\varepsilon_{\lambda|_h}]\otimes p_h^+(\lambda|_h)
                                      \qquad(v\in U_{n,h}).
\]
Write $J$ for the full graded annihilator at this stage. For
a functional $\phi$ on the whole piece, let $e_\lambda\phi\in U_{n,h}^*$
be its evaluation on the displayed vector as $v$ varies. Thus
$e_\lambda$ vanishes on the old dual and
\[
 e_\lambda(\theta\otimes\psi)
       =\psi(p_h^+(\lambda|_h))\,\theta(\lambda|_h).
\]

Fix $y=(x|_t)c\in Z_t$ as above. Write $x=x'\omega(p_h^+)$
with $x'\in A_h$ and $\omega\in \mathcal D_h^*$. Set
\[
 a^\natural=(a|_t)c\quad(a\in H_h),\qquad
 \beta_\psi=\bigl(x'\psi(p_h^+)\bigr)^\natural\quad(\psi\in \mathcal D_h^*).
\]
Both lie in $H_t$ and $x^\natural=\beta_\omega=y$.
In the calculation below put $m=m_h$, $k=k_h$ and $K=K(n,h)$.
Consider the two families of degree-one relations
\begin{equation}\label{eq:smallswap}
 \begin{aligned}
   &y\,(av\otimes\psi)-a^\natural\,(xv\otimes\psi),\\
   &\beta_\eta\,(\theta\otimes\psi)-\beta_\psi\,(\theta\otimes\eta),
 \end{aligned}
\end{equation}
where $a\in H_h$, $v\in K_{m-1}$, $\theta\in Y$ and $\psi,\eta\in \mathcal D_h^*$.
Both vanish under $e_\lambda$ pointwise, including at zeros of $y$.

For fixed $n\le d<d_h$, let $N_d\subseteq J$ be generated by
the old summand and the relations \eqref{eq:smallswap} for
\emph{all} $y\in Z_t$, with the following restrictions.
If $d<b_h$, take $v,\theta$ from spanning sets of support size
at most $\operatorname{cap}(n,d)$, available in the two consecutive degrees at $h$.
Multiplication by $a$ or $x$ does not enlarge the support of $v$.
If $b_h\le d<f_h$ the new support is empty. If $d\ge f_h$, take
$\psi,\eta$ from a spanning set of support size at most $\operatorname{cap}(f_h,d)$.
By \eqref{eq:jump} their combined support has size at most
$2\operatorname{cap}(f_h,d)\le \operatorname{cap}(n,d)$.
The old summand is also spanned by elements satisfying the bound.
By multilinearity all relations in \eqref{eq:smallswap} belong
to $N_d$ with unrestricted arguments.

\smallskip
\noindent\emph{Interchanging the coefficients twice.}
Use the matrix at $h$ for $x$, multiplied by $x^{k-s_h}$,
and denote it by $\mathbf{e}$. It has degree $k$ and acts by $x^k$ on
the pointwise annihilators. Since $m\ge 2k$, we have a linear map
\[
 \varpi:U_{n,h}^*\longrightarrow Y,\qquad \varpi(\xi)=x^{m-k}\mathbf{e}\xi.
\]
For every $\theta\in Y$ and $\psi\in \mathcal D_h^*$ we claim
\begin{equation}\label{eq:twoswaps}
 y^m(\theta\otimes\psi)\equiv
 c^m\bigl((\varpi\circ(\theta|_t))\otimes\psi\bigr)\pmod{N_d}.
\end{equation}
The composite on the right takes $\lambda$ to
$\varpi(\theta(\lambda|_h))\in Y$. An expression involving $c$ alone
is interpreted pointwise. Only the whole homogeneous expression
is asserted to have entries in $H_t^m$.

Indeed the first family in \eqref{eq:smallswap} gives
\[
 y^j(uv\otimes\psi)\equiv
 (u|_t)c^j(x^j v\otimes\psi)\pmod{N_d}
 \quad(u\in H_h^j,\ v\in K_{m-j},\ 0\le j\le m).
\]
For a product $u$ interchange one factor at a time with $x$,
leaving a vector in $K_{m-1}$ at each interchange, then use
linearity. Since $k\ge g_h$, it suffices to treat $\theta=ug$
with $u\in H_h^{m-k}$ and $g\in K_k$. First use $j=m-k$.
For a basis $(\xi_i)$ of $U_{n,h}^*$ write $g=\sum_i g_i\xi_i$ with
$g_i\in H_h^k$. The identity $\mathbf{e} g=x^k g$ gives
\[
 x^{m-k}g=\sum_i g_i v_i,\qquad
 v_i=x^{m-2k}\mathbf{e}\xi_i\in K_{m-k},\qquad x^k v_i=\varpi(\xi_i).
\]
Now use $j=k$ on each $g_i v_i$ with the remaining factor $y^k$.
The result is \eqref{eq:twoswaps}. All coefficients moved outside
the tensor are products of elements of $H_t$, so no cancellation
is involved.

\smallskip
\noindent\emph{The new matrix.}
On the whole dual define
\[
 \mathbf{d}(\lambda)\phi=y(\lambda)^{m+1}\phi
  -x'(\lambda|_h)c(\lambda)^{m+1}
             \bigl(\varpi(e_\lambda\phi)\otimes\omega\bigr).
\]
This acts by $y^{m+1}$ on $\ker e_\lambda$. We show that each
column belongs to $(N_d)_{m+1}$, which also proves that its entries
have the asserted degree. On the old summand this is immediate.
For $\theta\otimes\psi$ the result is the sum
\begin{align*}
 &y^m\bigl(y(\theta\otimes\psi)-\beta_\psi(\theta\otimes\omega)\bigr)\\
 &\quad+\beta_\psi\bigl(y^m(\theta\otimes\omega)
              -c^m((\varpi\circ(\theta|_t))\otimes\omega)\bigr).
\end{align*}
The first line uses the second family in \eqref{eq:smallswap}
and the second line uses \eqref{eq:twoswaps}. These tensors
and the old dual span. Thus $\mathbf{d}$ is the required matrix at
this stage. For every $\phi\in J_i$, expand $\phi$ in a constant basis.
Applying $\mathbf{d}$ to this expansion gives
\[
                y^{m+1} \phi=\mathbf{d} \phi\in (N_d)_{i+m+1}.
\]
The same exponent $m_h+1$ works for all admissible $i,n,d$ and
all $y\in Z_t$. This proves all the finite
power inclusions in the one-degree criterion for $N_d\subseteq J$.
Consequently $(N_d)_z=J_z$ for each $z=yu_t$. The calculation also
works with any larger graded submodule of $J$ generated by elements
satisfying the same support bound.

\smallskip
\noindent\emph{Intervening steps.}
Keep $\Lambda_t$ and $R(t)$ fixed while passing from the stage
just after $h$ to the stage just before $t$. For each starting
level $n$, denote the graded annihilator modules immediately before
and after an intervening step $s$ by $J(n)$ and $J^+(n)$.
By \eqref{eq:smallold},
\[
             J^+(n)=J(n)\oplus (L_{n,s}^*\otimes_{\LL}J(f_s)).
\]
The second summand vanishes if $n>b_s$ or $f_s>b_t$, since
$L_{n,s}=0$ in the first case and $C_{f_s,b_t}=0$ in the second.
Indeed projection to the old piece commutes with the earlier map.
On the new piece the earlier map acts only on the second factor.
Restricting a functional to the old piece and to each copy indexed
by a basis of $L_{n,s}$ therefore preserves the annihilator
condition. Conversely the old projection and the dual basis
extend these restrictions and recover the original functional.
All maps in this decomposition preserve coefficient degree and
commute with multiplication by $y^{s_t}$. In each degree use the
previous matrices on the old summand and on each copy of the
second factor. This gives the asserted matrix at the next step
with the same exponent.

For \eqref{eq:uniformclear}, restrict a homogeneous functional
as above and apply the common multiplier before reconstructing it.
The old projection preserves the support bound. In the tensor
summand, if $d<b_s$, expand the first factor in a spanning family
of $L_{n,s}^*$ of support size at most $\operatorname{cap}(n,d)$. The second factor
only needs to belong to the annihilator in the raised degree.
If $d\ge f_s$, use the induction assertion on the second factor,
with $\operatorname{cap}(f_s,d)\le \operatorname{cap}(n,d)$. Between these ranges the support is
empty. The free cases $n>b_h$ at the initial stage use the support
assertion on the whole dual at the stage just after $h$. Thus neither the multiplier
nor the degree shift changes on the way to $t$. This proves
\eqref{eq:uniformclear} and completes the induction.
\end{proof}

\section{Initial letters, exchange and matrix corners}\label{sec:inject}

The obstruction to countable exchange requires a letter that
works on one given nonzero vector. Computing the centers of
corners requires a common letter for two vectors. We prove a
bound that grows with the starting level. By choosing this level
late enough we can test any finite number of coefficients at once.

\begin{lemma}\label{lem:smallinj}
Fix $n\le d$ and a finite stage $r$. There is a spanning set of
functionals $\xi$ on $C_{n,d}^{(r)}$ with the following property.
For each $\xi$ discard at most $\operatorname{cap}(n,d)-1$ indices from
$\{1,\ldots,2^d\}$, leaving a set $J$. At stage $r$ and at every
later stage, put
\[
 X_e=\bigoplus_{j\in J} C_{d+1,e},\qquad
 \mu_e^y:X_e\longrightarrow C_{n,e},\qquad
 (u_j)\longmapsto\sum_{j\in J}y\,\zeta_j\,u_j.
\]
For every $e$ there is a linear map $\nu_e:C_{n,e}\to X_e$ with
\begin{equation}\label{eq:read}
              \nu_e \mu_e^y=\xi(y)1_{X_e}
                      \qquad (y\in C_{n,d}^{(r)}).
\end{equation}
\end{lemma}
\begin{proof}
We induct on the stage, simultaneously for all starting levels.
In the finite-dimensional prefix space it suffices to detect each
nonzero vector by one functional satisfying the required bound.
The detecting functionals then span the dual. For each node $h$
already present we require in addition that a pair of maps as in
\eqref{eq:read} can be chosen with
\begin{equation}\label{eq:smallpair}
 \nu_{d_h}\bar q_{h,n}(\lambda)=\bar q_{h,X}(\lambda)\nu_{b_h}
                                    \qquad(\lambda\in\Lambda_h),
\end{equation}
where $\bar q_{h,X}$ is the sum of copies of $\bar q_{h,d+1}$.
The pair may depend on $h$. In each output coordinate $j\in J$
the required map sends $y\,\zeta_k\,u$ to $\xi(y)u$ for $k=j$
and to zero for every other $k\in J$. Thus one may choose these
maps separately and assemble them into $\nu_e$. Restricting the
inputs and projecting the outputs gives the same assertions for
any subset of $J$. At stage zero every word of degree $e>d$
splits uniquely into its prefix through degree $d$, the next letter
and the suffix. For $e\le d$ the space $X_e$ is zero.
The dual word basis therefore works with no deletions.

\smallskip
\noindent\emph{Extending the old functionals.}
When adding $s$, extend each old $\xi$ by zero on the new
summand in degree $d$. At $b_s$ choose the map $\nu_{b_s}$ from
the pair for the predecessor of $s$ if present, and make an
arbitrary choice otherwise.
For an old $y$ and a predecessor $h$ we have
\[
 \mu^y_{d_h}\bar q_{h,X}(\lambda)
       =\bar q_{h,n}(\lambda)\mu^y_{b_h}.
\]
Apply $\bar\varrho(zx)=z\bar\varrho(x)$ from
Section~\ref{sec:support} in each coordinate with
$\varrho=\tau_h(\lambda)$, $w=p_h^+(\lambda)$ and
$z=[\zeta_j y]_{d+1}$. Since $b_s=d_h$, this identity and
\eqref{eq:smallpair} show that $\mu^y_{b_s}$ and $\nu_{b_s}$,
tensored with $1_{V_s^*}$, preserve the respective relation spaces
in \eqref{eq:smallrel}. Without a predecessor these spaces are zero.
The two maps induce
\[
 \bigoplus_J L_{d+1,s}\xrightarrow{\bar\mu^y} L_{n,s}
      \xrightarrow{\bar\nu}\bigoplus_J L_{d+1,s},
                   \qquad \bar\nu\bar\mu^y=\xi(y)1.
\]
By the two product formulas following \eqref{eq:oldprojection},
for old $y$ the enlarged $\mu_e^y$ is the direct sum of the old
one and $\bar\mu^y\otimes1$. Indeed, on a new suffix in position
$j$ it sends $[v,\lambda;w]$ to $[y\,\zeta_j\,v,\lambda;w]$.
Extend $\nu_e$ by $\bar\nu\otimes1$.
For $h=s$ the compatibility follows from the formula in
Lemma~\ref{lem:smallfree} and the definition of $\bar\nu$.
For older $h$ use their respective pairs on the old summands
and \eqref{eq:smallold} on the new ones.
If degree $d$ has acquired a new summand, then $b_s<f_s\le d$
and $L_{d+1,s}=0$. Thus $X_e$ is unchanged and the extended
$\nu_e$ annihilates the new summand. Every graded continuation of
a new degree $d$ vector stays in that summand, so \eqref{eq:read}
holds on the enlarged degree $d$ space as well. This proves
persistence without further deletions. In particular the original
functional is recovered on the earlier prefix space at every later
stage. No compatibility of the maps $\nu_e$ across stages is needed.

\smallskip
\noindent\emph{Functionals on a new summand.}
Let $t$ be the node just added. At stage $t+1$ a vector with
nonzero old component is detected by an extended old functional.
It remains to consider a nonzero vector $y_0$ in the new summand
in degree $d$, so $n\le b_t<f_t\le d$. Put $L=L_{n,t}$ and
recall $\mathcal D_t=C_{f_t,d_t}^{(t)}$. Let $\pi_e$ project
$C_{n,e}^{(t+1)}$ onto $L\otimes C_{f_t,e}^{(t)}$.

For $\theta\in L^*$ with $B_t\theta\subseteq L^*$ define
$\theta^+:L\to \mathcal D_t$ on the spanning classes by
\[
 \theta^+([v\otimes\varepsilon_\lambda])
      =\theta([v\otimes\varepsilon_\lambda])\,p_t^+(\lambda).
\]
Indeed, applying any $\omega\in \mathcal D_t^*$ gives the functional
$\omega(p_t^+)\theta$ on $L$. Every relation among the classes is
therefore respected, since the functionals on $\mathcal D_t$ separate points.
As $\omega$ varies, the functions $\omega(p_t^+)$ fill $B_t$.
Thus \eqref{eq:smallspan} says that the $\omega \theta^+$ span
$L^*$, so the maps $\theta^+$ separate points of $L$.
Choose a nonzero coefficient of $\pi_d y_0$ in a basis of the second
factor and choose $\theta$ so that $\theta^+$ is nonzero on
this coefficient.
By Lemma~\ref{lem:smallcoeff} we can choose $\varphi\in \mathcal D_t^*$ of
support at $d$ of size at most $\operatorname{cap}(f_t,d)$ which is nonzero on
its image. Hence
\[
           z_0=((\varphi \theta^+)\otimes 1)\pi_d y_0\ne0.
\]
Choose an old detecting functional $\psi$ for $z_0$ and set
$\xi=((\varphi \theta^+)\otimes\psi)\pi_d$. Then $\xi(y_0)\ne0$.
Delete the support of $\varphi$ at $d$ and the indices excluded for
$\psi$. The cost is at most
\[
              \operatorname{cap}(f_t,d)+(\operatorname{cap}(f_t,d)-1)\le \operatorname{cap}(n,d)-1.
\]
Put $\delta_e=((\varphi \theta^+)\otimes1)\pi_e$. Since $X_e$ is unchanged,
$\delta_e \mu_e^y$ is the old map for $\delta_d y$. Composing $\delta_e$ with the
map for $\psi$ proves \eqref{eq:read}. The same construction
with the pairs for older $h$ gives \eqref{eq:smallpair} by
\eqref{eq:smallold}.

For $h=t$ we have $X_{b_t}=0$, so \eqref{eq:smallpair} requires
$\nu_{d_t}$ to vanish on the image of each $\bar q_{t,n}(\lambda)$.
For this pair alone replace $\delta_{d_t}$ by
\[
 \delta'=\big((\varphi \theta^+)\otimes1_{\mathcal D_t}-\theta^+\otimes\varphi\big)\pi_{d_t},
\]
using the natural identifications of $\LL\otimes \mathcal D_t$ and
$\mathcal D_t\otimes\LL$ with $\mathcal D_t$. The two terms agree on
$\bar q_{t,n}(\lambda)v$, so $\delta'\bar q_{t,n}(\lambda)=0$.
On $\mu^y_{d_t}$ the second term vanishes since we excluded
the support of $\varphi$. Thus $\delta'$ retains the reading
identity. Compose it with the map for $\psi$ and take
$\nu_{b_t}=0$. This completes the induction.
\end{proof}

\begin{corollary}\label{cor:joint}
In the union of the free objects let $W\subseteq C_{n,d}$ be a
finite-dimensional subspace with $1\le n\le d$ and
\[
              (\dim W)\big(\operatorname{cap}(n,d)-1\big)<2^{d-1}.
\]
In particular it suffices that $\dim W<2^{n+1}$, independently of $d$. There is an index
$2^{d-1}<j\le 2^d$ such that the map
\[
 W\otimes_{\LL} C_{d+1}\longrightarrow C_n,\qquad
            z\otimes u\longmapsto u_{d+1,\zeta_j z}(u)
\]
is injective. In this formula one may use any linear choice of
representatives of $W$ in $(C_n)_d$.
\end{corollary}
\begin{proof}
Choose a stage containing $W$ and $\dim W$ functionals from
Lemma~\ref{lem:smallinj} restricting to a basis of $W^*$.
Their exclusions total at most $(\dim W)(\operatorname{cap}(n,d)-1)$.
For the uniform assertion put $h_0=\operatorname{cap}(n,d)$. If $h_0=1$ there are
no exclusions. Otherwise use $4(h_0-1)\le h_0^2\le2^{d-n}$ to obtain
\[
     (\dim W)(h_0-1)<2^{n+1}(h_0-1)\le 2^{d-1}.
\]
When $d=n+2$ the counting inequality itself requires
$\dim W<2^{n+1}$. This proves optimality for the counting
inequality alone. The map may still be injective for larger $W$.

There are $2^{d-1}$ indices in the specified interval, so some
$j$ survives all exclusions. The chosen $\zeta_j$ annihilates
levels below $d$, making the map independent of the representatives.
To check injectivity, write a nonzero tensor as a finite sum
$\sum_u w_u\otimes u$ over distinct homogeneous basis vectors of
$C_{d+1}$. Choose $u_0$ of greatest degree $e$ among the terms
with $w_u\ne0$. Pass to one stage containing all terms, where
the same $j$ still works for each chosen functional.
If the image were zero, take its component of degree $e$, apply
\eqref{eq:read} and read the coefficient of $u_0$ in position $j$.
This gives $\xi(w_{u_0})=0$ for every chosen $\xi$, a contradiction.
The maps $\nu_e$ need not agree from stage to stage.
\end{proof}

\subsection{A test for failure of countable exchange}
The following step is independent of the field and the filtration.
It separates the role of the one-dimensional objects from that
of the injections in Corollary~\ref{cor:joint}.

\begin{lemma}\label{lem:escape}
Let $M$ be a right module over any ring and put $S=\End M$. Suppose
$\sum_{i\ge0}\zeta_i=1$ is summable in $S$. Put
\[
               D_j(v)=\sum_{i\ne j} S\zeta_i v \subseteq M.
\]
Suppose $x\notin D_0(x)$. Assume that for every $c\in S$ with
$cx\ne0$ there exist $j>0$ and $y\notin D_j(y)$ such that
\[
           a\zeta_j cx=0\quad\Longrightarrow\quad ay=0
                                      \qquad(a\in S).
\]
Then $M$ does not have countable exchange.
\end{lemma}
\begin{proof}
Suppose $e_i=g_i\zeta_i$ form an orthogonal refinement. Since
$x\notin D_0(x)$, we have $e_0x\ne0$. Choose $j,y$ for $c=e_0$.
Orthogonality gives $g_j\zeta_j e_0x=0$, so $g_jy=0$. But
\[
         y=(1-g_j)y=\sum_{i\ne j}(g_i-g_j)\zeta_i y\in D_j(y),
\]
contradicting the choice of $y$. The sum is finite on $y$.
\end{proof}

\subsection{The construction and its endomorphism ring}
\begin{proof}[Proof of Theorem~\ref{thm:small}]
\emph{Registering the families.}
Only finitely many families need be registered at each stage,
even over an uncountable field. At stage $r$, before selecting an
entry, let $y=\alpha x_\ell$ range over
\[
             \bigoplus_{e\le r} C_{\ell,e}^{(r)}.
\]
For every $1\le j\le\ell$ with $\alpha x_j\in(C_j^{(r)})_\ell$,
require $(\alpha^2-\alpha)x_j$ to lie in level $r$. Use the
least containing level for this test, taking level zero for the
zero vector. Thus the leading component of every nonzero defect
tested is available in the corresponding piece at stage $r$.

Fix $b,f,\ell,d$, a parent node if $b>1$ and one degree $d$
basis coordinate in $C_f^{(r)}$. Take as parameters \emph{all}
pairs of an eligible $y$ and a parameter of that parent satisfying
the node conditions, including nonvanishing of the specified
coordinate. At height one use $y$ alone. Each nonempty family is
one entry. Indeed $y=0$ would give zero defect, so
$b\le f\le\ell\le r$, and testing $j=f$ gives $d\le r$.
There are only finitely many earlier nodes and each indicated
piece is finite-dimensional. Assign distinct nonnegative integer
indices to these entries, independently at each stage.
Choose the coordinates on the embedded piece $C_{f,d}^{(r)}$
itself. Extend each coordinate functional once to the ambient
space. This choice requires no knowledge of the eventual span
of the columns.

Process one pending entry at each step in order of increasing
sum of registration stage and index, breaking ties arbitrarily.
If none is pending, leave the step idle. Equivalently, reserve
an index with $\Lambda_t=\varnothing$ and $V_t=0$. Then $V_t^*=0$
and $L_{n,t}=0$ for every $n$, so \eqref{eq:smallcut} changes
neither the columns nor the operations. No nonempty family can
have this index as a parent. For uniform indexing we may store
$(b_t,f_t,\ell_t,d_t)=(1,3,4,5)$ there, with no coefficient
or defect to test.

Only finitely many steps are idle. Indeed, $\alpha=\zeta_1$ at
height one with $f=3$ and $\ell=4$ has $\wt(\zeta_1 x_1)=2$
and $\wt(\zeta_1 x_3)=4$. The coefficient of
$\zeta_1^2 x_3$ in the defect at $x_3$ is $1$, giving $d=5$.
The coefficient vector and all the defects tested have degree
at most five. Thus at every stage $r\ge5$ there is a fresh entry
with this parameter, since the registration stage is part of
the index.

An entry $(r,k)$ is processed at a time
$t$ satisfying
\[
          r\le t<r+\frac{(r+k+1)(r+k+2)}2.
\]
Indeed, while it is pending, each step processes a distinct pair
of weight at most $r+k$. The triangular number counts all such
pairs, even those not yet registered. The pending set is finite.
Insert the new pairs before taking the minimum and remove only
the chosen pair. With the same rule for ties, induction gives
the same choices as minimizing over the entire registration
history. In particular a pair can be served at its own stage.
For stages $r\le t$ let $\iota_n:C_n^{(r)}\to C_n^{(t)}$ be the
inclusion. Uniqueness at stage $r$ gives, for $i\le\ell$,
\[
 \pi_{\ell i}^{(t)}\iota_\ell=\iota_i\pi_{\ell i}^{(r)},
 \qquad
 u_{\ell,\iota_i v}^{(t)}\iota_\ell=\iota_i u_{\ell,v}^{(r)}
             \quad(v\in(C_i^{(r)})_\ell).
\]
Thus restrictions and
second applications in $p_t$ are unchanged while an entry waits.
The fixed functional has the same value on the old leading
component, so the normalization is unchanged. Apply Lemmas~\ref{lem:smallfree}
and~\ref{lem:smallcoeff} at its turn.

The registration rule can also be expressed entirely in the
columns present at the time of registration. Write $y$ as an
expression in $x_\ell$ using sums, scalar multiples and old
letters on their domains. Read that expression simultaneously
from $x_\ell$ and from $z\in(C_j^{(r)})_\ell$. The second result
is $u_{\ell,z}(y)$, by induction on the expression. In particular
it is independent of the expression. Starting at $z=x_j$ gives
the first value. When this value lies in level $\ell$, use it as
the next starting vector and subtract the first value from the
second to obtain the defect. Each domain test uses the filtration
in the current column. For a nonzero defect of degree $d$, the
leading component is the unique vector in $C_{j,d}^{(r)}$ whose
difference from the defect has level at most $d-1$.

Thus the parent comparison, the pivot and the normalized vector
use only the old columns and the earlier records. With the bases,
indices and the rule for ties fixed, replacing every record from step
$s$ onwards by zero leaves all entries through step $s$ unchanged.
Indeed, a parent considered at $r\le s$ has index strictly below
$r$. Induction on the successive pending sets now gives the same
selection at $s$, including the case of an empty set. This explains
why the whole parameter family can be specified before its node
is constructed.

The same restriction argument identifies the equation to be
imposed at a selected node $t$. Follow the parent maps from
$\lambda$ until an ancestor $h$ of degree $d_h=b_t$ is found,
if one exists. Strict increase of the degrees gives uniqueness,
and the successive restrictions give exactly $\lambda|_h$.
When the search succeeds, $I_i(\lambda)$ is the image of
$\bar q_h^{(t)}$ on degree $b_h$ of column $i$. Otherwise
$I_i(\lambda)=0$ and no delayed equation is imposed.
Only the earlier records and the chosen parent map are needed.
In the first case, reading the stored
coefficient of $h$ in the
current columns gives the same $q_h,\rho_h$ as reading it in the union,
by uniqueness on restriction. Thus \eqref{eq:residual} verifies
the equation selected by the search, including its parameter.
Proposition~\ref{prop:allstages} shows that the two tests needed
to choose the correction already hold when the search ends in
a predecessor.
Proposition~\ref{prop:forced} specifies the correction on the
selected image, and Corollary~\ref{cor:rule} shows that the
preceding steps suffice for this prescription. If the search finds no such ancestor there is
no delayed equation.

We record explicitly why the same normalized operator occurs
in the support calculation. Fix a point at $h$ and suppress its
parameter. For $s>h$ and $v\in(C_i^{(s)})_{b_h}$, the value
$w=\bar q_h^{(s)}v$ is characterized by
\[
 w\in C_{i,d_h}^{(s)},\qquad
 \alpha_h v+(\alpha_h^2-\alpha_h)\tau_h v-c_h w
       \in(C_i^{(s)})_{d_h-1}.
\]
All the operations in this formula are evaluated at $s$.
The three readings persist, as does the displayed congruence.
Uniqueness follows from the direct grading and $c_h\ne0$.
By Proposition~\ref{prop:allstages} we can make this comparison
at every later stage. Consequently the operator used on a
predecessor image is the restriction of a single map, even if
the same point occurs at infinitely many different uses.
Any ambient extension takes the prescribed values into the span
of the columns. Composing it with a linear retraction onto that
span leaves these values unchanged.

The unions $C_n$ are free in the category with all these operators.
Indeed, for a fixed target and a prescribed value of $x_n$, the
unique maps at finite stages agree under restriction by uniqueness
at the earlier stage. Their union is linear and respects every
operation, since the operation and its input occur together at a
finite stage. Restriction to each stage gives uniqueness on the union.
Each $C_n$ has countably infinite dimension by the finite-stage
bounds and the independent powers of $\zeta_1$ on $x_n$.

\smallskip
\noindent\emph{Obtaining finite exchange.}
Let $S$ denote the ring of natural linear operations on the entire
underlying space. By \eqref{eq:smallfree} these are precisely families
$a_n\in C_n$ with $\pi_{mn}a_m=a_n$ for $m\ge n$, acting on $v\in W_n$
by $u_{n,v}(a_n)$. Suppose $a^2\ne a$. We shall choose one
parameter at each height $b=1,2,\ldots$, with the preceding
parameter as parent. We may prescribe in advance any lower bound
$N_b$ on the time of the choice at height $b$.

First, $(a^2-a)x_f\ne0$ for every sufficiently large $f$.
Indeed choose $v\in(C_i)_m$ with $(a^2-a)v\ne0$. For $f\ge m$
the morphism $u_{f,v}$ carries $(a^2-a)x_f$ to this nonzero
vector. Now choose such an $f\ge b+2$ greater than $\wt(ax_b)$
and, when there is a parent, greater than its $\ell$ and $d$.
Choose $\ell\ge f$ with $\wt(ax_f)\le\ell$.

As soon as $y=ax_\ell$ occurs in a column $C_\ell^{(s)}$,
the first readings at $x_b$ and $x_f$ give $ax_b$ and $ax_f$.
Indeed, the old evaluation is the restriction of the evaluation
on the union. The graded inclusions reflect membership in each
level. Thus the second reading at $ax_f$ is already defined
there and gives $a^2x_f$. The same reasoning applies to the
parent comparison and to every other defined second reading.
Only the common registration bound on the degrees may require
a later stage. There are at most $\ell$ defects to bound.
Take the registration stage at least $N_b$, after the parent
has been chosen and large enough to bound all these degrees
and that of $y$. Select a nonzero coordinate of the leading part
of $(a^2-a)x_f$. When this entry is processed, use the parameter
with coefficient $y$ and the specified parent. This proves the
claim about the times of the choices.

Write $\tau$ for the union of the chosen partial operators.
To see that this gives a natural linear operation, take two
pairs in the union of their graphs. Move both to a common stage
after the later choice on the branch. Persistence of the old
graphs and inheritance put both pairs in a single graph.
This proves linearity and single-valuedness. The domains exhaust
each object $W$ since every vector has finite level. A morphism
$W\to W'$ sends a pair in the graph of a chosen operator on $W$
to a pair in the graph of that operator on $W'$. It therefore
commutes with $\tau$. For the node
$h$ chosen at height $b$, the node at height $d_h$ has predecessor
$h$ and restricts to its chosen parameter, since the degrees
strictly increase along the branch. At this step
\eqref{eq:smalldelay} on $x_b$ reads
\[
 z=\tau x_b,\qquad
 \tau\bigl(ax_b+(a^2-a)z\bigr)=z-az-x_b.
\]
In fact the stored coefficient is $ax_{\ell_h}$ and both $z$
and $az$ have level at most $\ell_h$. Thus all three readings
in this identity agree with the given operation. For any
$v\in(C_i)_b$ apply $u_{b,v}$. It respects both partial operators
and commutes with $a$ by naturality. It sends $z$ to $\tau v$.
As $b$ and $i$ vary we obtain
\[
                 \tau(a+(a^2-a)\tau)=(1-a)\tau-1.
\]
As in \cite[Lemma~2.2]{FE}, put $p(a)=a^2-a$ and $e=a+\tau p(a)$.
Then
\begin{gather*}
 e=(1+\tau(a-1))a,\qquad 1-e=(1+\tau a)(1-a),\\
 e^2-e=\big(1+(a-1)\tau+\tau a+\tau p(a)\tau\big)p(a)=0.
\end{gather*}
Thus every $a$ admits a binary splitting, taking $a$ itself
when it is idempotent.

Recall $V=\bigoplus_{n\ge1} C_n$. Let $B$ be the opposite of the
algebra of finite-support matrices of morphisms between these
summands with scalar identity adjoined. This realizes $B^{\op}$
as a subalgebra of $\End_{\LL} V$, so the action is faithful.
Write $e_n\in B$ for
projection onto $C_n$. A morphism $C_n\to C_i$ vanishes for
$i>n$, since $x_n$ must map to $(C_i)_n=0$. Thus any morphism
$C_n\to V$ extended by zero on the other summands has at most
$n$ nonzero matrix entries. Conversely, every matrix entry arises
in this way. By \eqref{eq:smallfree} evaluation $e_nb\mapsto x_nb$
embeds the column $e_nB$ in $V$. Since $B$ is spanned by these
columns and the identity, it has at most countable dimension. Also $x_nB$ is precisely the $n$th filtration
level of $V$, since a vector there is a finite sum of values of
morphisms out of $C_n$ at $x_n$.

There is also a finite test for this last evaluation assertion.
On $V$ use the graphs of the letters on their prescribed domains
and the relations $(V)_j\times0$, where $(V)_j$ denotes level $j$.
Fix $v\in (V)_n$. A morphism $C_n\to V$ sending $x_n$ to $v$ exists
if and only if, for every finite list of triples
$(\Gamma,a,b)$ with $(a,b)\in\Gamma$ in these relations, there is
a linear map $g:V\to V$ with
\[
               g x_n=v,\qquad (g a,g b)\in\Gamma
                   \quad\text{for every listed triple}.
\]
Necessity follows by composing with $e_n$. Conversely, choose one
solution for each finite set of triples, ordered by inclusion.
Its value stabilizes on every word starting at $x_n$. Indeed the
value at $x_n$ is fixed, linear combinations preserve stabilization
and at a letter one adds its input and output pair to the test.
The graph is single-valued, so the stabilized input determines the
output. The words span $C_n$. Taking the eventual values gives a
linear map there, and including any one further triple shows that
the map respects its relation. In particular it preserves levels.

It even suffices to have maps $C_n^{(r)}\to V$ at every stage $r$
with the prescribed generator value, respecting the relations then
present. Project the finitely many pairs by $e_n$, choose a common
stage containing their entries and operations and extend its map
linearly to $C_n$ before composing with $e_n$. No compatibility
between the chosen maps is required.

As in \cite[Section~6]{FE}, restriction identifies $S$ with
$\End_B V$. Indeed, commuting with the $e_n$ and the zero extensions
of the $\pi_{mn}$ makes the values of an endomorphism on the $x_n$
a compatible family. Conversely, given such a family $(a_n)$, set
\[
                       g(x_nb)=a_nb\qquad(b\in B).
\]
This is well defined on $x_nB$ since $x_nb=0$ implies $e_nb=0$
and $a_ne_n=a_n$. Compatibility makes the maps agree on the nested
submodules $x_nB$, whose union is $V$. The resulting endomorphism
is the action on $V$ of the natural operation represented by $(a_n)$,
since this operation commutes with all morphism matrices. This proves
finite exchange.

There is a useful way to check a partial operation in
this description. Suppose a single-valued linear relation on $V$
is stable under $B$, has domain contained in $x_bB$ and contains
$(x_b,w)$. It then contains $(x_b r,wr)$ for every $r\in B$.
These pairs exhaust the relation by single-valuedness. In particular,
once the prescribed pairs on the old degree-$b$ pieces are present,
agreement on the lower level for $b>1$ can be checked at $x_{b-1}$
alone, since that level is $x_{b-1}B$.

\smallskip
\noindent\emph{Obstructing countable exchange.}
The sum $\sum_{i\ge0}\zeta_i=1$ is summable on $V$. For $m\ge1$
and $0\le j\le2^m$, evaluation at $1\in E_j$ gives a morphism
$C_m\to E_j$ carrying $x_m$ to $1$ and annihilating every
$g\zeta_i x_m$ with $g\in S$ and $i\ne j$, by naturality. Thus
$x_m\notin D_j(x_m)$ in the notation of Lemma~\ref{lem:escape}.
Take $x=x_1$. Given $cx\ne0$, with highest degree $d$, apply
Corollary~\ref{cor:joint} to its leading part. The resulting
injection $C_{d+1}\to C_1$ sends $x_{d+1}$ to $\zeta_j cx$ for
some $2^{d-1}<j\le2^d$. By naturality, $a\zeta_j cx=0$ forces
$ax_{d+1}=0$. The lemma applies with $y=x_{d+1}$.

\smallskip
\noindent\emph{Detecting elementary operators.}
A nonzero tensor can be written as $\sum_{i=1}^s b_i\otimes a_i^{\op}$
with $b_1,\ldots,b_s$ linearly independent and some $a_i\ne0$.
We claim that for arbitrarily large $j$,
\begin{equation}\label{eq:elementary}
                    \sum_{i=1}^s b_i\zeta_j a_i\ne0.
\end{equation}
On any finite-dimensional subspace of $S$, the kernels of evaluation
at $x_n$ decrease with $n$ by compatibility and have zero intersection.
They therefore vanish for all sufficiently large $n$.

Choose $n$ arbitrarily large so that evaluation at $x_n$ is
injective on the span of the $b_i$, some $a_i x_n\ne0$ and
$s<2^{n+1}$. Put $d=\max_i\wt(a_i x_n)\ge n$. Write $w_i$ for
the degree $d$ component of $a_i x_n$ and apply
Corollary~\ref{cor:joint} to their span. For the resulting
$j>2^{d-1}$, evaluating the sum in \eqref{eq:elementary} at $x_n$
gives the image of
\[
                   \sum_{i=1}^s w_i\otimes b_i x_{d+1}.
\]
Indeed $\zeta_j$ annihilates lower levels, and each $b_i$ commutes
with the evaluation morphism. The second factors are independent
since $d+1\ge n$, and some $w_i$ is nonzero. Injectivity proves
\eqref{eq:elementary}. The sums there converge pointwise to zero
as $j$ increases. In any fixed finite-dimensional subspace of $S$
this would force eventual vanishing, by evaluation at one $x_n$.
This proves the infinite rank assertion.

With one term this gives, for $0\ne b,c\in S$ and $v\in V$, an index
$j$ with
\begin{equation}\label{eq:separate}
                       b\zeta_j c\ne0,\qquad \zeta_j v=0.
\end{equation}
In particular $S$ is prime. With two terms it shows that if
$a\ne0$ and $bra=arb$ for every $r\in S$, then $b$ is a scalar
multiple of $a$. Otherwise $b,a$ are independent and
\eqref{eq:elementary} applies with right factors $a,-b$.

\smallskip
\noindent\emph{Centers of corners.}
In $R=\mathrm{M}_m(S)$ write the nonzero idempotent $p$ and
an element $z\in\mathrm Z(pRp)$ as matrices
$\mathbf{p}=(p_{hi})$ and $\mathbf{z}=(z_{hi})$.
Fix $a=p_{hi}\ne0$ and put $b=z_{hi}$. For every
$\mathbf{u}\in R$, centrality gives
$\mathbf{z}\mathbf{u}\mathbf{p}=\mathbf{p}\mathbf{u}\mathbf{z}$.
Taking $\mathbf{u}$ with $r\in S$
in position $(\ell,h)$ and zeros elsewhere yields
\[
              z_{k\ell}r a=p_{k\ell}r b\qquad(k,\ell).
\]
At $(k,\ell)=(h,i)$ this gives $bra=arb$. Thus $b=ca$ for
$c\in\LL$. Now $(z_{k\ell}-cp_{k\ell})Sa=0$ for every entry,
so primeness gives $z=cp$. The reverse inclusion is immediate.

\smallskip
\noindent\emph{The two socles.}
We write elements of $T=pRp$ in ordinary type and indicate
their matrix entries by subscripts. This corner is prime, since a
matrix ring over a prime ring is prime and $xRy=xTy$ for $x,y\in T$.
In fact every
$0\ne x\in T$ admits $b\in T$ with
\[
                         0\ne xbx,\qquad Txbx\subsetneq Tx.
\]
Choose $a=x_{ik}\ne0$ and $v\in V$ with $av\ne0$. By
\eqref{eq:separate} choose $j$ with $a\zeta_j a\ne0$ and
$\zeta_j av=0$. Let $\mathbf{u}$ have $\zeta_j$ in position
$(k,i)$ and zeros elsewhere, and take $b\in T$ represented by
$\mathbf{p}\mathbf{u}\mathbf{p}$.
Then $(xbx)_{ik}=a\zeta_j a\ne0$, whereas
$(cxbx)_{ik}v=(cx)_{ik}\zeta_j av=0$ for every $c\in T$.
This proves strict inclusion and rules out minimal left ideals.

If $0\ne x$ belongs to a minimal right ideal $L$, left multiplication
by $xb$ on $L$ is an automorphism since it sends $x$ to $xbx\ne0$.
Choose $c\in T$ with $xbxc=x$. Injectivity applied first to
$xc b x$ and $x$, then to $xc^2 b x$ and $xc$, gives
$xc b x=x$ and $xc^2 b x=xc$. Thus $(xc^2 b)(xbx)=x$,
a contradiction. Both socles vanish. A nonzero prime semiprimary
ring would be simple Artinian and have nonzero socle.
\end{proof}

\section{Right Artinian rings and pure semisimplicity}\label{sec:right}

For a right Artinian ring $R$ consider conditions (2)--(5) of
Theorem~\ref{thm:main} for right modules only. Replace (1) by
\begin{equation}\tag{P}\label{eq:ps}
          R\text{ is right pure semisimple}.
\end{equation}
No left-right symmetry is intended. Remark~\ref{rem:pss} explains
why finite representation type would be too strong.

\subsection{Testing all countably generated modules}
\begin{proposition}\label{prop:ps}
For a right Artinian ring $R$ the following are equivalent.
\begin{enumerate}
\item $R$ is right pure semisimple.
\item Every right module has full exchange.
\item Every countably generated right module has finite exchange.
\item Every countable direct sum of finitely generated indecomposable
right modules has finite exchange.
\end{enumerate}
\end{proposition}
\begin{proof}
Assume (1). The quotient in any pure short exact sequence is
a direct sum of finitely presented modules, since $R$ is right
Noetherian. Each inclusion of a summand lifts, so the sequence
splits. Thus every module is pure-injective and has full exchange
by \cite[Theorem~11]{ZZ}. Clearly (2) implies (3), and (3)
implies (4) since the sum in (4) is countably generated.

For the converse recall the classical radical criterion
\cite[pp.~93--94, (P1) and (P4)]{Simson}. Right pure semisimplicity
is equivalent to eventual vanishing of the composites $f_{n-1}\cdots f_0$
in every chain
\[
 X_0\xrightarrow{f_0}X_1\xrightarrow{f_1}X_2\longrightarrow\cdots
\]
of nonisomorphisms between finitely generated indecomposables.
We include the short argument connecting this criterion with
finite exchange. For exchange in sums of indecomposables see
Harada \cite{Har}.

The following step works over any ring. Consider a chain of
nonisomorphisms $f_n:X_n\to X_{n+1}$ between indecomposables
with $X_0$ finitely generated. Suppose that
$X=\bigoplus_{n\ge0}X_n$ has finite exchange.
Each $X_n$ inherits finite exchange, so its
endomorphism ring is local by Lemma~\ref{lem:local}. Let $s$ be
the shift with entries $f_n$. Each single entry lies in $\rad\End_R X$.
Indeed, $gf_n$ is a nonunit for every $g:X_{n+1}\to X_n$,
since a split monomorphism $f_n$ would be an isomorphism.
If $t$ denotes the single entry and $h\in\End_R X$,
then $1-ht$ is block lower triangular relative to $X_n$ and its
complement, with diagonal $1-gf_n,1$ for the corresponding
component $g$ of $h$. Since $\End_R X_n$ is local,
$1-gf_n$ is a unit. Hence $1-ht$ is invertible.
The finite partial shifts therefore belong to $\rad\End_R X$.
They converge to $s$ in the finite topology since each vector
has finite support. Finite
exchange for $X$ gives $s\in\rad\End_R X$ by
Lemma~\ref{lem:desrad}(2). For $x\in X_0$ the coordinates of
$(1-s)^{-1}x$ are
\[
                  x,\quad f_0x,\quad f_1f_0x,\quad\ldots .
\]
Only finitely many are nonzero. Taking a common bound for a finite
generating set of $X_0$ gives $f_{n-1}\cdots f_0=0$ for all
sufficiently large $n$. Thus (4) implies the chain condition,
and the cited criterion yields (1).
\end{proof}

\subsection{Testing only modules with finite exchange}
Failure of \eqref{eq:ps} always gives a countably generated module
\emph{without finite exchange}. This does not settle condition~(5)
of Theorem~\ref{thm:main}, whose premise requires finite exchange.

\begin{question}\label{q:right}
If $R$ is right Artinian and is not right pure semisimple, must
there exist a countably generated right $R$-module with finite
exchange but without countable exchange? Does such a module exist
if the restriction on the number of generators is dropped?
\end{question}

The two questions ask whether conditions (5) and (4) of
Theorem~\ref{thm:main}, respectively, imply \eqref{eq:ps}.
An affirmative answer to the first would give all the right
module equivalences in that theorem with \eqref{eq:ps} in place
of (1). An affirmative answer to the second would give the
equivalence of \eqref{eq:ps} with (2), (3) and (4). The weaker
question for (3) alone asks for a module with finite exchange
but without full exchange, with no restriction on the number of
generators.

For Artin algebras both answers are affirmative by
Theorem~\ref{thm:main}, since failure of \eqref{eq:ps} implies
infinite representation type by Proposition~\ref{prop:finite}.

Simson's $1_\infty$ and $2_\infty$ concern indecomposables.
An indecomposable with finite exchange has full exchange by
Lemma~\ref{lem:local}. Thus even a large family of such
indecomposables does not by itself give the required example.

\begin{remark}\label{rem:pss}
The examples in \cite[Theorem~1.2]{Ren} and \cite[Theorem~1.1]{GT} are
triangular rings of the form
\[
         \begin{pmatrix}H&T\\0&T\end{pmatrix},
          \qquad H\subseteq T\text{ division rings}.
\]
They are right Artinian since the strictly upper triangular ideal
is simple as a right module and the quotient is $H\times T$.
They are right pure semisimple of infinite representation type.
Thus they lie in the pure semisimple alternative of both of
Simson's conjectures.

By Proposition~\ref{prop:ps} every right module over either
ring has full exchange. Thus both rings satisfy conditions
(2)--(5) of Theorem~\ref{thm:main} on the right and fail (1).
\end{remark}

\section*{Methodology}
The text is primarily AI-generated. OpenAI's ChatGPT was used
to explore constructions, develop proofs, and search the literature.
The precise model versions used in the early conversations could
not be established. ChatGPT (GPT-6.3 Astra Pro) was used for
English drafting and review. The arguments on realization,
descent, and direct sums were checked in separate passes.
The references, notation, and typesetting were also checked.
OpenAI's Codex (GPT-6) assisted with the mathematical arguments,
the English text, and the development of the Lean proofs described below.

\subsection*{Formal verification}
The source archive contains the Lean project in \texttt{anc/}.
The command \texttt{python3 check.py --guide} gives a guide to the declarations,
their hypotheses and the commands for reproducing the checks.
We use Lean~4.19.0 and mathlib at the same release. The basic exchange
arguments use only the standard distribution. Right modules are
written as left modules over the opposite ring in the mathlib part.

The \emph{strict files} are the Lean sources checked by the
\texttt{verified} target of \texttt{check.py}. They contain no
admitted proofs or project axioms. The recursive check of theorem
dependencies found only propositional extensionality, classical
choice and quotient soundness. Results supplied as hypotheses
remain hypotheses even when this check succeeds.
Exchange is defined by unique decompositions
of finitely supported tuples in right modules. The files prove
the endomorphism criterion, the finite and countable tests,
inheritance by summands and the implication from countable to
full exchange for countably generated modules. They also prove
Lemmas~\ref{lem:transfer}, \ref{lem:local} and~\ref{lem:desrad}
and the projection form of Proposition~\ref{prop:diagonal}.
The converse in Lemma~\ref{lem:transfer} assumes summable lifts.

The file \texttt{Theorem20Five.lean} proves
Theorem~\ref{thm:small} for an arbitrary field.
The statement \texttt{Exchange.Five.theorem\_5\_1} quantifies
over the algebra and the module and uses the predicate
\texttt{Exchange.Five.Conclusion} defined in \texttt{TheoremFive.lean}.
The two dimensions, both exchange assertions, the rank bound for
the tensor action and the assertions about matrix corners refer
to the same example. The two vanishing socles are expressed by
the absence of simple left and right ideals. The proof uses no
unproved literature inputs. The file \texttt{Theorem20Test.lean}
also checks failure of the countable test for this $B$. The
passage to a prescribed Artin algebra in Section~\ref{sec:bad}
is a separate step.

The proof starts with the word columns. For
Proposition~\ref{prop:allstages} it propagates the earlier
generator equations by evaluation and proves
\eqref{eq:storedcover} by projection and contraction. These
arguments supply both tests of Corollary~\ref{cor:internalcorrection}
at each step. The recursion also includes the functions
$\omega_{tj}$ and chooses $m_t$ by \eqref{eq:degreechoice},
storing $m_t-1$. Each tensor summand is embedded once. The proof
identifies the resulting graded pieces, the values on the
prescribed images and the parameter maps along the whole path
to the predecessor.

The file \texttt{Theorem20Five.lean} proves the existence of
this joint construction over the given field. At a registered
point the proof identifies the normalized operator on the union
by its value modulo the preceding level. It compares the new
action on the top piece with the embedded tensor formula and
uses inheritance at the preceding generator. The proof of finite
exchange constructs a single natural operation along the
selected branch. The same columns and the same powers give the
support estimates, the induction of Lemma~\ref{lem:smallinj}
and the obstruction to countable exchange. The construction
uses neither a cardinality bound on the field nor a result
about the representation type of the original algebra.

The proof of Theorem~\ref{thm:main} is in \texttt{Main21Families.lean}.
Theorems~\ref{thm:bad} and~\ref{thm:good} are proved in \texttt{Main21Families.lean}. The family statement of
Theorem~\ref{thm:moving} is \texttt{Exchange.Second.D} in
\texttt{Main21Families.lean}.
For Theorems~\ref{thm:main}--\ref{thm:good} the strict files take the following results
from the literature as explicit hypotheses where needed.
\begin{itemize}
\item Theorems~\ref{thm:main}--\ref{thm:good} use the fixed-length criterion of
\cite[Theorem~1.4]{Tang313} in Proposition~\ref{prop:input}.
\item Theorems~\ref{thm:bad} and~\ref{thm:good} use the Kronecker representation in
\cite[Theorem~5.6]{Eno313} for uncountable generator numbers.
The countable versions do not require this input.
\item Theorems~\ref{thm:main} and~\ref{thm:bad} use the curve isomorphism results of
\cite[Tag~0BY1]{Stacks313} and
\cite[III, Proposition~3.1(b), Theorem~3.6 and Example~4.7]{Sil313} in the finite residue field
case. The hypotheses on point bijections induced by curve
isomorphisms are recorded in
\texttt{Stage21Curve.lean}.
\end{itemize}
The optional file \texttt{Literature.lean} marks these three inputs
with \texttt{sorry}. No strict file imports it. The positive implication
of Theorem~\ref{thm:main} over Artin algebras uses the direct splitting argument after
Lemma~\ref{lem:localmat}. The file \texttt{Main21Both.lean} combines the two sides
using finite duality, with the same finite representation type
condition for both.

Theorem~\ref{thm:moving} starts with \eqref{eq:mvlayer} and uses none of these
literature hypotheses. The proof constructs a division algebra
before the family of spaces and triples is specified. It includes
the passage to one variable, descent to a common finite stage,
the pole construction, removal of the error and all nonempty
subsums. The algebra map in \texttt{Main21Both.lean} works
in every basis of the coefficient division algebra. In Theorem~\ref{thm:good} the residue action is checked on the original central
scalars. In Theorem~\ref{thm:bad} the conclusion on decompositions uses one automorphism
for all the projections.

The file \texttt{Simson23Final.lean} derives the cardinality
statement of Corollary~\ref{cor:simson} from Theorem~\ref{thm:good} and proves
the matching upper bound by encoding addition and scalar action
on a fixed set. It also constructs the increasing sequence of
cardinals in $2_\infty$. The file \texttt{Simson23Final.lean}
uses the decomposition proved in \texttt{Simson23Final.lean}
to deduce both conjectures from failure of right pure semisimplicity.

The file \texttt{Count24Upper.lean} proves Lemma~\ref{lem:upper}
without any of the three literature inputs. The file
\texttt{ArticleII.lean} proves cardinal maximality for the
families in Theorems~\ref{thm:bad} and~\ref{thm:good} with their respective hypotheses.
The file \texttt{ArticleII.lean} proves the two class counts
and independence of the base using Theorem~\ref{thm:good} alone for the lower
bound. At $\aleph_0$ this uses only Tang's criterion.

For Proposition~\ref{prop:ps}, \texttt{Pure23Equivalence.lean}
takes the implication from the chain condition to pure semisimplicity
and the exchange theorem for pure-injectives as hypotheses.
The shift argument is proved over arbitrary rings.

\end{document}